\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{needspace,booktabs}
\newcommand{\Nm}{\mathrm{N}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\wt}{\widetilde}\newcommand{\Mp}{\mathrm{Mp}_2}
\newcommand{\one}{\mathbf 1}\newcommand{\vs}{\varpi}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On a conjecture of Patterson},pdfauthor={Daniel Bump and Solomon Friedberg}}
\newcommand{\A}{{\mathbb A}}\newcommand{\OO}{{\mathcal O}}\newcommand{\C}{{\mathbb C}}
\newcommand{\Q}{{\mathbb Q}}\newcommand{\Z}{{\mathbb Z}}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\SL}{\mathrm{SL}}\newcommand{\SO}{\mathrm{SO}}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cB}{{\mathcal B}}\newcommand{\cA}{{\mathcal A}}\newcommand{\cI}{{\mathcal I}}
\newcommand{\cH}{{\mathcal H}}\newcommand{\cX}{{\mathcal X}}
\newcommand{\fm}{{\mathfrak m}}\newcommand{\fp}{{\mathfrak p}}\newcommand{\fh}{{\mathfrak h}}

\newcommand{\tL}{\widetilde L}\newcommand{\tS}{\widetilde S}\newcommand{\tH}{\widetilde H}
\newcommand{\tG}{\widetilde G}\newcommand{\tM}{\widetilde M}\newcommand{\tT}{\widetilde T}
\newcommand{\tn}{\tilde n}\newcommand{\tw}{\tilde w}\newcommand{\hh}{\tilde h}
\newcommand{\ti}{\tilde\iota}\newcommand{\hs}{\hat s}
\newcommand{\Ltor}{L^2_{\mathrm{tor}}}
\newcommand{\sn}{\operatorname{sn}}
\newcommand{\spc}{\mathrm{sp}}\newcommand{\cInd}{\mathrm{c\text{-}Ind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\LARGE\bfseries On a conjecture of Patterson}\\[6pt]
{\large Daniel Bump and Solomon Friedberg}
\end{center}
\vspace{4pt}
\begin{abstract}
\noindent Let \(F\) be a number field containing the \(n\)-th roots of unity. Kubota defined generalized theta series on the \(n\)-fold cover of \(\SL_2\) as residues of Eisenstein series. For \(n>3\) their Fourier coefficients \(\tau(m)\) remain mysterious. In the quartic case, Patterson conjectured that the square of a prime coefficient \(\tau(p)\) is twice a normalized quartic Gauss sum. Over every \(F\supseteq\Q(\zeta_8)\), we prove this prediction for a class of quartic theta functions specified by a condition on their constant terms, at all prime generators congruent to \(1\) modulo a suitable ideal. For \(F=\Q(\zeta_8)\) with the trace character, we also prove the refined conjecture of Eckhardt and Patterson, whose formula applies even to indices with prime divisors outside the specified ray class.

We follow Friedberg and Ginzburg in considering the descent of the residue of an Eisenstein series on the quartic cover of \(\SO_7\) to split \(\SO_4\). We obtain the formula for \(\tau(p)^2\) by comparing Whittaker coefficients of the descent with products of quartic theta coefficients on the two \(\SL_2\) factors of the spin group. We also show that at infinitely many finite places the local descent has a supercuspidal summand that occurs in the global image.
\end{abstract}

\tableofcontents

\section{Introduction}

\subsection{The problem}
Let \(n\geqslant 2\) and let \(F\) be a number field containing the \(n\)-th roots of unity. Kubota~\cite{Ku} defined \emph{generalized theta series} on the \(n\)-fold cover of \(\SL_2\). For \(n=2\) these include the familiar theta functions of Jacobi, which have many applications in number theory and physics. Riemann used Jacobi's theta transformation in his second proof of the functional equation of \(\zeta(s)\). For \(n>2\) the applications have been much rarer. In the cubic case Patterson~\cite{P} expressed the Fourier coefficients over \(\Q(\sqrt{-3})\) in terms of cubic Gauss sums. Heath-Brown and Patterson~\cite{HBP} and Dunn and Radziwi\l\l{}~\cite{DR} used this formula to study the distribution of cubic Gauss sums at primes. But in 2026 OpenAI used the Kubota--Patterson cubic theta function in its proof of the quasi-Riemann hypothesis~\cite{QRH}. This application gives us a fresh reason to study the higher theta series.

Yet for \(n>3\) the Fourier coefficients of these theta series remain mysterious. For \(n=4\), Suzuki~\cite{Su83,Su93} studied the Fourier coefficients of the biquadratic theta series over the Gaussian field. His results include formulas at square indices and relations under multiplication by fourth powers. David, Dunn, Hamieh and Lin~\cite{DDHL} used Suzuki's evaluation at squares to estimate sums of quartic Gauss sums over primes. The coefficient \(\tau(p)\) at a prime modulus remained undetermined by Suzuki's relations. Deligne~\cite{De} explained the role of uniqueness of Whittaker models in the cubic case. For \(n>3\), the work of Kazhdan and Patterson~\cite{KP} traces the difficulty to the nonuniqueness of local Whittaker models for the theta representation on the \(n\)-fold cover of \(\GL_2\).

Patterson conjectured a value for \(\tau(p)^2\), the subject of this paper. We give his Dirichlet-series identity in our normalization, with \(\mu_8\subset F\). Write \(N(m)\) for the absolute norm of \((m)\), \(g(1,m)\) for the quartic Gauss sum, and \(G(1,m)=N(m)^{-1/2}g(1,m)\) for the normalized sum. The index \(m\) runs over representatives modulo units for the relevant ideals and cusp data. With the cusp and congruence conditions suppressed as in Bump and Hoffstein~\cite[(3), p.~5]{BH}, the conjectured identity is
\begin{equation}\label{eq:patrs}
 \sum_m\frac{\tau(m)^2}{N(m)^s}=\zeta_F(4s-1)\,K(s)^2,
 \qquad K(s)=\sum_m\frac{\overline{g(1,m)}}{N(m)^{s+1/2}} .
\end{equation}
The factor \(\zeta_F(4s-1)\) reflects the Periodicity Theorem. In the
quartic case this is the identity \cite[(2)]{BH}
\[
                  \tau(a^4m)=N(a)^{1/2}\tau(m).
\]
Thus replacing \(m\) by \(a^4m\) multiplies the summand on the left
of \eqref{eq:patrs} by \(N(a)^{1-4s}\). In the same classical
normalization, the periodicity identity on the \(n\)-fold cover of
\(\GL_2\) has \(a^n\) in place of \(a^4\) \cite[\S2]{CFH}.
In its coefficientwise form, the conjecture predicts
\[
                 \tau(p)^2=2\overline{G(1,p)},
\]
the two terms corresponding to the ordered factorizations \(p=1\cdot p=p\cdot1\). The ordinary Dirichlet series groups together ideals of the same absolute norm.

To see the analytic motivation for \eqref{eq:patrs}, multiply both sides by \(\zeta_F(4s-1)\). This gives
\[
 \zeta_F(4s-1)\sum_m\tau(m)^2N(m)^{-s}
       =\bigl(\zeta_F(4s-1)K(s)\bigr)^2 .
\]
The left side is the Rankin--Selberg convolution of the quartic theta function with itself, obtained by integrating its square against an Eisenstein series on the double cover. The shifted Kubota series on the right arises from a Whittaker coefficient of a quartic Eisenstein series. Patterson observed that the two sides have the same poles and functional equations, including the gamma factors, and agree at the coefficients that could be computed. Nelson Stephens supplied early numerical evidence, and Carsten Eckhardt obtained more accurate results in his G\"ottingen dissertation. Eckhardt and Patterson~\cite{EP} subsequently formulated a refined conjecture.

Kazhdan and Patterson~\cite{KP} generalized Kubota's theta series to the \(n\)-fold cover of \(\GL_r\). They proved uniqueness of Whittaker models when \(r=n\), and for certain covers when \(r=n-1\). For \(r=2\), the quartic cover is the first degree beyond these uniqueness cases. The case \(r=n\) occurs in several Rankin--Selberg integrals, and the proof of the quasi-Riemann hypothesis suggests that the case \(r=n-1\) could also be important in future work.

Patterson's conjecture was the first of several predicting relations among Whittaker coefficients left undetermined by the local theory when \(r<n-1\). Bump and Hoffstein~\cite{BH} conjectured identities relating Rankin--Selberg convolutions of theta functions to Whittaker coefficients of Eisenstein series. Suzuki~\cite{Su97} proved these identities over function fields in which \(-1\) is an \(n\)-th power, where \(n\) is the degree of the cover (see also \cite[p.~155]{BBL}). Patterson~\cite[\S5]{P87} used a circle-method heuristic to suggest relations between sextic theta coefficients and products of cubic theta coefficients. Chinta, Friedberg and Hoffstein~\cite{CFH} later conjectured a formula for the sextic coefficients at square indices in terms of cubic Gauss sums. Friedberg and Ginzburg~\cite[Theorem~1]{FG} obtained the predicted formula for coefficients of a sextic descent vector at products of suitable prime generators.
Building on Wellhausen's computations~\cite{Wel}, Br\"oker and Hoffstein~\cite{BrH}
conjectured that, for their choice of sextic theta series over \(\Q(\sqrt{-3})\),
the square of a normalized coefficient at a prime is a normalized cubic Gauss
sum times one of a finite set of algebraic factors.

It is surprising that the Whittaker coefficients of higher theta series satisfy algebraic relations that do not follow from the local theory of Kazhdan and Patterson. Such relations are intrinsically global. See Hoffstein~\cite{H93} for a broader discussion of Eisenstein series and metaplectic theta functions.

Over a rational function field, Hoffstein~\cite{H} gave formulas for the
Fourier coefficients of theta series on the \(n\)-fold cover of \(\SL_2\)
and used them in the quartic case to prove the function-field analogue
of the Eckhardt--Patterson conjecture. Patterson~\cite{P07} revisited
Hoffstein's calculation, using the Davenport--Hasse theorem to express
each coefficient of the associated Gauss-sum Dirichlet series as a single sum.
He later proved a transformation law for the theta coefficients under fractional
linear changes of variable in \(\mathbb F_q(t)\)~\cite[Theorem~1]{P14}.

Over number fields, Suzuki's Rankin--Selberg calculation~\cite{Su91} determines the predicted argument for the nonzero coefficients to which it applies, as Eckhardt and Patterson explain in their notation~\cite[p.~226]{EP}. The absolute value remains to be determined. In Suzuki's later treatment~\cite[\S1.7]{Su12}, the quartic absolute-value conclusion of his Main Theorem~II assumes his Conjecture~C. Bump and Hoffstein~\cite[pp.~8--9]{BH} proposed a second comparison involving \(\sum_m|\tau(m)|^2N(m)^{-s}\) and a Whittaker coefficient of an Eisenstein series on the double cover of \(\GL_3\). An evaluation of this series with the predicted coefficients would supply the missing absolute values for the same normalized theta data.

Let \(a\) be a squarefree product of generators of distinct prime ideals, each generator congruent to \(1\) modulo the given modulus. Quartic reciprocity for these generators gives the coefficient of \(K(s)^2\) at \(a\) in the form
\begin{equation}\label{eq:M}
 M(a)=\sum_{de=a}\overline{G(1,d)}\,\overline{G(1,e)}
     =\overline{G(1,a)}\sum_{b\mid a}\Bigl(\frac{b}{a/b}\Bigr)_2 .
\end{equation}
The factorizations here are obtained by partitioning the prime generators of \(a\) into two ordered subsets. Indeed, for \(de=a\) the product of the two normalized Gauss sums is \((d/e)_2\overline{G(1,a)}\), by \eqref{eq:recip} and \eqref{eq:gauss-product} below.

Friedberg and Ginzburg~\cite{FG} approached the Patterson conjecture through a descent. This is the path that we follow in this paper. They start from the theta representation \(\Theta_G\) of a fourfold cover of \(G=\SO_7\), integrate its functions against a character of a unipotent radical, and obtain square-integrable functions on a fourfold cover of the split group \(H=\SO_4\). Write \(C_a(f)\) for the Whittaker coefficient of a descent function \(f\) on this cover, with the normalization of \S\ref{sec:FG}. Friedberg and Ginzburg construct a single reference vector \(f_{\rm ref}\) with \(C_1(f_{\rm ref})\ne0\) such that
\[
               \frac{C_a(f_{\rm ref})}{C_1(f_{\rm ref})}=M(a)
\]
for every squarefree product \(a\) of prime generators congruent to \(1\) modulo a fixed ideal.
The spin isogeny \(\SL_2\times\SL_2\longrightarrow H\) suggests comparing the descent with a product of quartic theta functions, one on each factor.
If we take on both factors the restriction of the same quartic theta function \(\Phi\) on the cover of \(\GL_2\), the normalized Whittaker coefficient of the product is \(\tau_\Phi(a)^2\).
Patterson's conjecture therefore asks us to identify this square with the value \(M(a)\) computed by Friedberg and Ginzburg.

Friedberg and Ginzburg conjecture that the global image of the descent is the exceptional representation, \(\sigma^{(4)}_{\SO_4}=\Theta^{(4)}_{\SO_4}\)~\cite[Conjecture~1]{FG}. At the comparison places of Appendix~\ref{app:descent} we find a second, supercuspidal summand, detected by a global Whittaker coefficient (Proposition~\ref{app:global}). Thus the conjectured equality fails for the full orthogonal descent. The same spin isogeny suggests a period for~\eqref{eq:patrs}. On the diagonal spin subgroup the two quartic covering symbols multiply to the quadratic symbol, and a product of two copies of the same theta function restricts to its square. One can therefore pair it with an Eisenstein series on the double cover. The comparison of the full Eisenstein period, including the ramified and archimedean data, remains open.

Here we transfer the descent coefficient to a product of two theta coefficients. Taking the two functions equal gives \(\tau_\Phi(a)^2=M(a)\) for squarefree products of prime generators congruent to \(1\) modulo an ideal depending on \(\Phi\). We assume that its first Whittaker coefficient is nonzero and that its Borel constant term on the cover of \(\SL_2\) transforms by a single quadratic character after division by the common factor \(|x|_\A^{3/2}\). Corollary~\ref{cor:ray} explains why the modulus must in general depend on the vector. The hypothesis on the generators matters for comparison with~\eqref{eq:patrs}, since two prime ideals in inverse nontrivial ray classes can have product in the identity class. Remark~\ref{rem:restricted-series} extends the calculation to fourth-power multiples and formulates the additional identity for general exponents.

Eckhardt and Patterson~\cite[Conjecture~2.11]{EP} formulate a more precise conjecture over every number field containing the fourth roots of unity. Theorems~\ref{thm:main} and~\ref{thm:other} and Corollary~\ref{cor:ray} give \emph{ray identities}. Each prime generator in the squarefree product \(a\) must be congruent to \(1\) modulo the specified ideal. Eckhardt and Patterson single out a particular combination \(p(r)\) of Fourier coefficients and predict a factorization of \(p(r)^2\) into local factors, together with a compatibility law under multiplication of \(r\) by a square. For \(F=\Q(\zeta_8)\) with the trace character, we prove their conjecture at every admissible index \(r\) (Theorem~\ref{thm:ep-refined}). The proof uses the two terms of the spherical descent calculation at each odd prime and their behavior under translation at the place above \(2\).

\subsection{Statement of results}\label{ss:results}
Throughout, \(F\) is a number field containing the group \(\mu_8\) of eighth roots of unity, \(\A\) is its ring of adeles and \(I=\A^\times\). We write \(L=\GL_2\) and \(S=\SL_2\). Let \(\tL(\A)\) be Kubota's fourfold cover of \(L(\A)\) (\S\ref{ss:kubota}) and \(\tS(\A)\) the inverse image of \(S(\A)\). The \emph{theta space} \(\Theta_L\) is the span of the right translates of the residues at \(s=1/4\) of the Eisenstein series on \(\tL(\A)\) induced from the Borel subgroup with the untwisted inducing character (\S\ref{ss:thetaL}).

Fix a nontrivial unitary character \(\psi\) of \(F\backslash\A\). Write \(W_\Phi\) for the Whittaker function defined in \S\ref{ss:thetaL} and \(r(a)_f\) for the standard lift of the finite part of \(\diag(a,1)\), with \(a\in F^\times\). When \(W_\Phi(1)\ne0\) the \emph{normalized coefficient} is
\[
   \tau_\Phi(a)=|a|_f^{-1/2}\,\frac{W_\Phi(r(a)_f)}{W_\Phi(1)},
   \qquad |a|_f=\prod_{w<\infty}|a|_w .
\]
For a modulus \(\fm\), let \(\cA(\fm)\) consist of squarefree products of generators \(p\equiv1\pmod\fm\) of distinct prime ideals. The conventions for moduli, residue symbols and Gauss sums are given in \S\ref{ss:notation}.

The restriction of a theta function to \(\tS(\A)\) decomposes according to \emph{types}. A type is a class \(d\in F^\times/F^{\times2}\); write \(\chi_d\) for the quadratic character of \(I/F^\times\) attached to \(F(\sqrt d)\). For \(y\in I^2\) the element \(\diag(y,y^{-1})\) has a canonical lift \(\hh(y)\in\tS(\A)\), and a form \(\varphi\) on \(\tS(\A)\) has type \(d\) if it is a theta function for the inducing character \(\hh(x^2)\mapsto\chi_d(x)|x|^{2(1+s)}\) (Definition~\ref{def:type}). Write \(\Theta_L[d]\) for the space of \(\Phi\in\Theta_L\) whose restriction to \(\tS(\A)\) lies in the \(d\)-component \(\Theta_S^{(d)}\). The transformation law in \textup{(T)} below characterizes this component.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:main}
Let \(F\) be a number field containing \(\mu_8\) and let \(\Phi\in\Theta_L\) satisfy:
\begin{itemize}
\item[\textup{(T)}] For some \(d\in F^\times/F^{\times2}\), the Borel constant term \(c_\Phi(g)=\int_{F\backslash\A}\Phi(n(x)g)\,dx\) satisfies
\[c_\Phi(\hh(x^2)s)=\chi_d(x)\,|x|_\A^{3/2}\,c_\Phi(s)\qquad(x\in I,\ s\in\tS(\A)).\]
Equivalently, \(\Phi\in\Theta_L[d]\).
\item[\textup{(N)}] \(W_\Phi(1)\ne0\).
\end{itemize}
Then there is a modulus \(\fm_\Phi\) such that for every \(a\in\cA(\fm_\Phi)\)
\begin{equation}\label{eq:main}
\tau_\Phi(a)^2=M(a)=\overline{G(1,a)}\sum_{b\mid a}\Bigl(\frac{b}{a/b}\Bigr)_2 .
\end{equation}
In particular \(\tau_\Phi(p)^2=2\,\overline{G(1,p)}\) for every generator \(p\equiv1\pmod{\fm_\Phi}\) of a prime ideal. Vectors satisfying \textup{(T)} and \textup{(N)} exist.
\end{theorem}

For \(a=p_1\cdots p_r\in\cA(\fm_\Phi)\), reciprocity gives
\begin{equation}\label{eq:support}
 \sum_{b\mid a}\Bigl(\frac{b}{a/b}\Bigr)_2
     =\prod_{p\mid a}\left(1+\Bigl(\frac{a/p}{p}\Bigr)_2\right).
\end{equation}
Indeed, in the term on the right indexed by the subset of primes dividing \(b\), a pair of selected primes contributes its mutual quadratic symbol twice. The remaining factors give \((b/(a/b))_2\). Thus \(\tau_\Phi(a)=0\) if \(a/p\) is a quadratic nonresidue modulo some \(p\mid a\). Otherwise \(\tau_\Phi(a)^2=2^r\overline{G(1,a)}\) and \(|\tau_\Phi(a)|=2^{r/2}\).

The prime ideals with a generator \(p\equiv1\pmod{\fm_\Phi}\) have positive density, and the same vector \(\Phi\) serves all of them. For other vectors we prove the following. Put \(\ell_a(\Phi)=|a|_f^{-1/2}W_\Phi(r(a)_f)\), so that \(\tau_\Phi(a)=\ell_a(\Phi)/\ell_1(\Phi)\).

\begin{theorem}\label{thm:other}
\begin{itemize}
\item[\textup{(i)}] Let \(V_0\) be a finite-dimensional subspace of \(\Theta_L[d]\). There is a modulus \(\fm\) such that
\[\ell_a(\Psi)\,\ell_a(\Xi)=M(a)\,\ell_1(\Psi)\,\ell_1(\Xi)\qquad(\Psi,\Xi\in V_0,\ a\in\cA(\fm)).\]
\item[\textup{(ii)}] Consequently, for each \(a\in\cA(\fm)\) there is \(\kappa(a)\in\C\) with \(\kappa(a)^2=M(a)\) and \(\ell_a(\Psi)=\kappa(a)\,\ell_1(\Psi)\) for all \(\Psi\in V_0\). In particular \(\tau_\Psi(a)\) is the same for all \(\Psi\in V_0\) with \(\ell_1(\Psi)\ne0\).
\item[\textup{(iii)}] Let \(\Phi\in\Theta_L\) be arbitrary. Its restriction to \(\tS(\A)\) is a finite sum \(\sum_{d\in D}\varphi_d\) of forms of distinct types. Let \(w_d\) be the first Whittaker coefficient of \(\varphi_d\), so that \(W_\Phi(1)=\sum_dw_d\). There is a modulus \(\fm\) such that for every \(a\in\cA(\fm)\) there are numbers \(\kappa_d(a)\) with \(\kappa_d(a)^2=M(a)\) and
\[\ell_a(\Phi)=\sum_{d\in D}\kappa_d(a)\,w_d .\]
In particular \(\ell_a(\Phi)=0\) whenever \(M(a)=0\), and \eqref{eq:main} holds for \(\Phi\) if \(w_d\ne0\) for exactly one \(d\).
\end{itemize}
\end{theorem}

\begin{corollary}\label{cor:ray}
Let \(\Phi\) and \(\fm_\Phi\) be as in Theorem~\ref{thm:main}, let \(q\equiv1\pmod{\fm_\Phi}\) generate a prime ideal, and put \(\Phi^{(q)}=\rho(r(q)_f)\Phi\), where \(\rho\) is right translation. Then \(\Phi^{(q)}\) belongs to \(\Theta_L[dq]\), satisfies \textup{(N)}, and \(\tau_{\Phi^{(q)}}(a)=\tau_\Phi(aq)/\tau_\Phi(q)\). For a generator \(p\equiv1\pmod{\fm_\Phi}\) of a prime ideal different from \((q)\),
\[\tau_{\Phi^{(q)}}(p)^2=\begin{cases}2\,\overline{G(1,p)},&(p/q)_2=1,\\ 0,&(p/q)_2=-1.\end{cases}\]
Consequently \eqref{eq:main} fails for \(\Phi^{(q)}\) on a set of relative density \(1/2\) among the prime ideals in the identity ray class modulo \(\fm_\Phi\). Every modulus valid for \(\Phi^{(q)}\) is divisible by \((q)\). In particular no modulus serves all vectors satisfying \textup{(T)} and \textup{(N)}.
\end{corollary}

The relative signs of the square roots \(\kappa_d(a)\) for different types remain undetermined. There is a local obstruction to the nonvanishing of the first coefficient: at the comparison places one of the four local square classes is excluded (Remark~\ref{rem:localtypes}). A global characterization of the admissible types remains open.

Eckhardt and Patterson~\cite{EP} formulated a more precise version of the
conjecture. For \(F=\Q(\zeta_8)\) with the trace character, we prove it in
Theorem~\ref{thm:ep-refined}. Call \(r\in F^\times\) \emph{admissible} if
the local quadratic Weil index of \(x\mapsto rx^2\) is \(+1\) at every place.

To define their coefficient \(p(r)\), Eckhardt and Patterson take residues
at \(s=1/4\) of quartic Gauss-sum Dirichlet series in which the summation
variable is restricted to prescribed local fourth-power classes. They
combine residues whose classes differ by a square, using quartic Hilbert
symbols as weights. For admissible \(r\), the functional equation
prescribes a factor for each of these sums, up to a common choice of
phase. After fixing the phase, one can use any sum whose factor is
nonzero. Dividing by that factor and normalizing as in \eqref{ep:def-p}
gives the same number \(p(r)\) for every such choice. Periodicity gives
\(p(a^4r)=p(r)\) for
\(a\in F^\times\), so any integral representative of the fourth-power
class of \(r\) gives the same coefficient.

There are nonzero local factors
\(A_v\) such that, for every admissible \(r\),
\[
                         p(r)^2=\prod_v A_v(r).
\]
At an odd place \(v\), the factor is \(1\) when \(r\) is a unit and
is the normalized quartic Gauss sum of \eqref{ep:e1} when \(r\) has
valuation one. The factors satisfy the compatibility law under
multiplication of \(r\) by a square in \cite[Conjecture~2.11(i)]{EP},
including at the place above \(2\).

\subsection{Method}\label{ss:method}
Theorems~\ref{thm:main} and~\ref{thm:other} and Corollary~\ref{cor:ray}
give \emph{ray identities}. For an index \(a\in\cA(\fm_\Phi)\), each
prime generator \(p\) in the squarefree product \(a\) satisfies
\(p\equiv1\pmod{\fm_\Phi}\). Thus all the prime divisors lie in the
identity ray class for the chosen modulus. The Eckhardt--Patterson
factorization of Theorem~\ref{thm:ep-refined} holds across ray classes,
giving \(p(r)^2\) for every admissible \(r\) over \(\Q(\zeta_8)\)
with the trace character.

Let \(f_\theta\) denote the descent of \(\theta\in\Theta_G\), a square-integrable function on the cover \(\tH(\A)\), and let \(C_a\) be the normalized Whittaker coefficient on \(\tH(\A)\) at the torus element \(m(a)=\diag(a,1,1,a^{-1})\). The proof of the ray identity has five steps.

\emph{Step 1. Varying the theta vector} (\S\ref{sec:sources}). The theorem of Friedberg and Ginzburg gives \(C_a(f_\theta)=M(a)C_1(f_\theta)\) for one vector \(\theta\). The coefficient \(C_a(f_\theta)\) unfolds to a functional on \(\Theta_G\) which, at each place dividing \(a\), factors through a space of twisted coinvariants. That space has dimension four by a theorem of Gao~\cite{Ga}. Lifts of scalar matrices in the Siegel Levi \(\GL_3\) translate the spherical class into four basis vectors. Their quartic commutator with the lifted scalar units distinguishes these vectors (Lemma~\ref{lem:coinv}). Replacing the local translates by a global rational one shows that \(C_a(f_\theta)=m_{\mathrm{desc}}(a)C_1(f_\theta)\) with \(m_{\mathrm{desc}}(a)\) independent of \(\theta\), for \(a\in\cA(\fm)\), where \(\fm\) depends only on the ramification and the level of \(\theta\). Hence \(m_{\mathrm{desc}}(a)=M(a)\).

\emph{Step 2. The spherical descent vector} (\S\ref{sec:projection}). Choose a descent \(f\) with nonzero Borel constant term, spherical at an auxiliary place \(v\). Let \(E\) be the projection onto the joint eigenspace of the two Hecke operators \(T_+,T_-\) for the exceptional eigenvalues. Proposition~\ref{prop:e0} constructs \(e_0=Ef\) with the same Borel constant term and the coefficient identity of Step~1. This projection suffices for the ray identity. Appendix~\ref{app:descent} also determines the universal local descent at the comparison places of Theorem~\ref{app:main}. If \(v\) is chosen among them, its single spherical line gives \(e_0=f\), as shown in \S\ref{ss:local-image}.

\emph{Step 3. The global spectral comparison} (\S\ref{sec:cusp}). A component of \(e_0\) orthogonal to the Borel pseudo-Eisenstein series would give a cuspidal representation on the fourfold cover of \(\GL_2\) with an exceptional spherical component. The rank-two metaplectic correspondence places it in the exceptional family of \cite[\S5.3]{F}. Its linear central character is trivial, and \(\mu_8\subset F\) forces the inducing Hecke character to be even at every place. This member of the family lies in the residual spectrum. Thus \(e_0\in\Ltor\), where unfolding makes the Borel constant term injective (Lemma~\ref{lem:tor}).

\emph{Step 4. Products of theta functions} (\S\ref{sec:products}). For two forms \(\varphi,\varphi'\) on \(\tS(\A)\) of the same type we construct a function \(e_{\varphi,\varphi'}\in\Ltor\) on \(\tH(\A)\) whose pullback to the spin cover is \(\varphi\boxtimes\varphi'\). Its constant term lies in the same induced representation as that of \(e_0\). If the two types differ, their nonzero product constant term transforms by a different character. In that induced representation any two nonzero submodules intersect, and the module generated by \(e_{\varphi,\varphi'}\) is unitary; this shows that \(e_{\varphi,\varphi'}=Be_0\) for an operator \(B\) built from translations and archimedean derivatives. Hence there is a modulus \(\fm\) such that \(C_a(e_{\varphi,\varphi'})=M(a)C_1(e_{\varphi,\varphi'})\) for every \(a\in\cA(\fm)\).

\emph{Step 5. The product coefficient} (\S\ref{sec:proofs}). The coefficient \(C_a(e_{\varphi,\varphi'})\) is the product of the \(a\)-th coefficients of \(\varphi\) and \(\varphi'\). This gives the bilinear identity of Theorem~\ref{thm:other}(i), from which \S\ref{sec:proofs} deduces the other ray identities.

The condition on the prime generators can exclude an entire square class. For example, suppose \(a\equiv1\pmod{\fm_\Phi}\) and
\((a)=\fp\mathfrak q\) for distinct prime ideals in inverse nonidentity
ray classes. Every \(ax^2\), with \(x\in F^\times\), has odd valuation
at both primes, so \(aF^{\times2}\) is disjoint from \(\cA(\fm_\Phi)\).
To reach such indices for the Eckhardt--Patterson coefficient over
\(\Q(\zeta_8)\) with the trace character, we return to the unfolded descent.
Formula~\eqref{ep:e4} retains both local terms at each odd prime dividing
a squarefree index \(a\). In \S\ref{ep:s5} we impose a congruence at the place above \(2\)
on an auxiliary prime generator and vary its quadratic residue symbols at the odd
prime divisors of \(a\). Averaging the resulting identities and using
Eckhardt and Patterson's vanishing criterion~\cite[(39)]{EP} shows that,
for admissible \(a\), the quotient of \(p(a)^2\) by the prescribed odd Gauss
factors depends only on the component of \(a\) at the place above \(2\).
The transformation laws under multiplication by squares then extend the
factorization to every admissible index, as asserted in Theorem~\ref{thm:ep-refined}.

\subsection{Results used from the literature}\label{ss:inputs}
The ray theorems use the descent identities of Friedberg and Ginzburg~\cite{FG}, with the change of coordinates in \eqref{eq:corrected-w}, Gao's count of Whittaker functionals for a covering group of \(\GL_3\)~\cite{Ga}, and the global metaplectic correspondence for \(\GL_2\)~\cite{F,FK}. Their precise uses are Theorem~\ref{thm:FG}, Lemma~\ref{lem:jacquet}(c), and Proposition~\ref{prop:F}, respectively. We use the residual construction of Kazhdan and Patterson~\cite{KP}, the theory of Eisenstein series~\cite{MW}, and the usual Jacquet module and induction functors for covering groups~\cite{BZ,BJ,KS}.

Appendix~\ref{app:descent} is independent of the proof of Theorems~\ref{thm:main} and~\ref{thm:other}. Its calculation of the full descent uses the stable wave front set of the source~\cite{KOW}, the comparison of generalized and degenerate Whittaker quotients~\cite{Patel,GGS}, and the representation theory of the covering torus and its principal series~\cite{GG,Ga,Mc}.

\subsection{Notation}\label{ss:notation}
For a place \(w\) of \(F\), \(F_w\) is the completion, \(|\cdot|_w\) the normalized absolute value, and for finite \(w\), \(\OO_w\) is the ring of integers and \(q_w\) the cardinality of the residue field. \(\Lambda\) denotes the set of places above \(2\); a finite place is \emph{odd} if it is not in \(\Lambda\). The idele norm is \(|\cdot|_\A\). Right translation is \((\rho(g)\phi)(x)=\phi(xg)\), so that \(\rho(g)\rho(g')=\rho(gg')\). All Haar measures on quotients \(N(F)\backslash N(\A)\) of unipotent groups have total mass one. For an algebraic group \(N\) over \(F\) we write \([N]=N(F)\backslash N(\A)\). Representations of groups over nonarchimedean fields are smooth. A function \(\phi\) on a cover by \(\mu_n\) is \emph{genuine} if \(\phi(\zeta g)=\zeta\phi(g)\) for \(\zeta\in\mu_n\), where \(\mu_n(F)\) is identified with a subgroup of \(\C^\times\) by an embedding of \(\mu_8(F)\) that is fixed once and for all.

\paragraph{Gauss sums and ray generators.}
Write \(\OO\) for the ring of integers of \(F\), \(N(m)=|\OO/m\OO|\) for the absolute norm of a nonzero integral element, and \(\psi=\prod_w\psi_w\) for the character fixed in \S\ref{ss:results}. Let \(S_\psi\) consist of the odd places where \(\psi_w\) has conductor different from \(\OO_w\). We use the quartic Hilbert symbol \((\, ,\,)_{4,w}\) with the convention of \cite[\S2.1]{FG}. If \(m\) is prime to \(\Lambda\cup S_\psi\) and \(u\) is prime to \(m\), put
\[
     \Bigl(\frac{u}{m}\Bigr)_4=\prod_{w\mid(m)}(u,m)_{4,w},
     \qquad \Bigl(\frac{u}{m}\Bigr)_2=\Bigl(\frac{u}{m}\Bigr)_4^2 .
\]
For \(j=1,3\) the quartic Gauss sums and their normalizations are
\[
 g_j(1,m)=\sum_{u\in(\OO/m\OO)^\times}
       \Bigl(\frac{u}{m}\Bigr)_4^{\,j}\prod_{w\mid(m)}\psi_w(u/m),
 \qquad G_j(1,m)=N(m)^{-1/2}g_j(1,m).
\]
Their values at \(m=1\) are one. We write \(g=g_1\) and \(G=G_1\). Complex conjugation inverts the quartic character and replaces \(u\) by \(-u\) in the additive character. Since \(-1=\zeta_8^4\) in \(F\), \((-1/m)_4=1\). Changing variables therefore gives \(G_3(1,m)=\overline{G(1,m)}\), and likewise \(g_3(1,m)=\overline{g(1,m)}\). We use \(G_3\) in the proof. At an odd prime \(w=(p)\) outside \(S_\psi\), this agrees with the local normalization
\[
 G_3(1,p)=q_w^{1/2}\int_{\OO_w^\times}(u,p)_{4,w}^{\,3}\psi_w(u/p)\,du,
 \qquad \vol(\OO_w)=1 .
\]
In particular \(|G(1,p)|=1\).

\begin{definition}\label{def:ray}
We use the usual ray class group modulo a nonzero ideal of \(\OO\). For the coefficient identities we take the modulus \(\fm\) divisible by the primes in \(\Lambda\cup S_\psi\) and sufficiently deep that \(1+\fm\OO_w\subset\OO_w^{\times8}\) for every \(w\mid\fm\). A \emph{ray generator} modulo \(\fm\) is an element \(p\in\OO\) with \(p\equiv1\pmod\fm\) that generates a prime ideal. \(\cA(\fm)\) is the set of products \(a=p_1\cdots p_r\), \(r\ge0\), of ray generators of distinct prime ideals.
\end{definition}

If \(\fm\mid\fm'\) then \(\cA(\fm')\subset\cA(\fm)\), and any two moduli divide a third. By the Chebotarev density theorem for the ray class field, the prime ideals in each ray class modulo \(\fm\) have the same positive density. A prime ideal admits a ray generator modulo \(\fm\) precisely when it belongs to the identity ray class. For ray generators \(p,q\) of distinct prime ideals, the product formula for the quartic symbol has only the two factors at \((p)\) and \((q)\), because \(p\) and \(q\) are eighth powers at the places dividing \(\fm\); hence
\begin{equation}\label{eq:recip}
(p/q)_4=(q/p)_4 .
\end{equation}
For \(a=p_1\cdots p_r\in\cA(\fm)\), the Chinese remainder theorem and \eqref{eq:recip} give
\begin{equation}\label{eq:gauss-product}
 G(1,a)=\prod_iG(1,p_i)\prod_{i<j}\Bigl(\frac{p_i}{p_j}\Bigr)_2 .
\end{equation}
Indeed, the cross factors for \(p_i,p_j\) are \((p_i/p_j)_4(p_j/p_i)_4=(p_i/p_j)_2\). The cross factors are real, so the same formula holds for \(G_3\), in agreement with \cite[(34)]{FG}. For a divisor \(b\) formed from a subset of the prime generators of \(a\), the symbol \((b/(a/b))_2\) denotes the product of \((p/q)_2\) over \(p\mid b\) and \(q\mid a/b\). For later use, \eqref{eq:M} gives
\begin{equation}\label{eq:Mvalues}
 M(1)=1,\qquad M(p)=2\overline{G(1,p)},\qquad
 M(pq)=2\bigl(1+(p/q)_2\bigr)\,\overline{G(1,p)}\,\overline{G(1,q)}
\end{equation}
for ray generators \(p,q\) of distinct prime ideals.

\paragraph{Organization of the paper.}
Section~\ref{sec:covers} fixes the covering groups and lifts the spin
isogeny to the covers. Section~\ref{sec:types} describes the quartic
theta functions on the cover of \(\GL_2\) and their decomposition by type
on the cover of \(\SL_2\). Section~\ref{sec:FG} recalls the orthogonal
descent of Friedberg and Ginzburg. Section~\ref{sec:sources} compares
its Whittaker coefficients as the vector in the theta representation
of the cover of \(\SO_7\) varies.

Section~\ref{sec:projection} uses Hecke operators at one place to select a
vector with the prescribed Borel constant term. Section~\ref{sec:cusp}
locates this vector in the toral part of the spectrum.
Section~\ref{sec:products} compares its translates with products of two
quartic theta functions. Section~\ref{sec:proofs} uses this comparison
to prove the ray identities. Section~\ref{sec:refined} returns to the
descent integral to prove the Eckhardt--Patterson factorization over
\(\Q(\zeta_8)\).

Appendix~\ref{app:descent} determines the local descent at split
comparison places and shows that its supercuspidal summand occurs in
the global image. The remaining appendices supply ingredients for
Section~\ref{sec:refined}. Appendix~\ref{app:ep-odd} computes the local
contribution at odd places. Appendix~\ref{app:ep-source} realizes the
products needed for the different Eckhardt--Patterson tests as descents
with common data away from the place above \(2\).
Appendix~\ref{app:ep-nonzero} proves nonvanishing for an index in each
admissible dyadic square class.

\medskip
\noindent\textit{Acknowledgements.} We thank Adrian Diaconu for helpful comments.

\medskip
\noindent\textit{Disclosure.} Daniel Bump and Solomon Friedberg directed the investigation and edited the manuscript. OpenAI’s Astra and Anthropic’s Claude generated most of the text and proposed substantial parts of the mathematical arguments.

\section{Covering groups}\label{sec:covers}

\subsection{The field and its symbols}\label{ss:field}
Fix a primitive eighth root of unity \(\zeta_8\in F\) and put \(i=\zeta_8^2\). Then
\begin{equation}\label{eq:field}
-1=\zeta_8^4\in F^{\times4},\qquad 2=(\zeta_8+\zeta_8^{-1})^2\in F^{\times2},\qquad -2=(\zeta_8^3+\zeta_8)^2\in F^{\times2},
\end{equation}
and \(F\) is totally complex. For \(n\in\{2,4,8\}\) and a place \(w\) let \((\ ,\ )_{n,w}\colon F_w^\times\times F_w^\times\to\mu_n\) be the \(n\)-th order Hilbert symbol, with the convention of \cite[\S2.1]{FG}. It is bimultiplicative and satisfies \((x,y)_{n,w}(y,x)_{n,w}=1\), \((x,-x)_{n,w}=1\), \((x,1-x)_{n,w}=1\), \((x,y)_{8,w}^2=(x,y)_{4,w}\) and \((x,y)_{4,w}^2=(x,y)_{2,w}\). It is trivial at the complex places, trivial on \(\OO_w^\times\times\OO_w^\times\) at odd places, and \(\prod_w(x,y)_{n,w}=1\) for \(x,y\in F^\times\). By \eqref{eq:field},
\begin{equation}\label{eq:symbols}
(x,-1)_{4,w}=1,\qquad (x,x)_{4,w}=1,\qquad (x^2,-1)_{8,w}=1,\qquad (x,\zeta)_{2,w}=1\ \ (\zeta\in\mu_4).
\end{equation}
For \(d\in F^\times\) put \(\chi_d(x)=\prod_w(d,x_w)_{2,w}\) for \(x\in I\). This is the quadratic character of \(I/F^\times\) attached to \(F(\sqrt d)/F\); it is trivial on \(I^2\), depends only on \(d\) modulo \(F^{\times2}\), and \(\chi_d\chi_{d'}=\chi_{dd'}\).

\begin{lemma}\label{lem:field}
Let \(n\in\{2,4,8\}\).
\begin{itemize}
\item[\textup{(i)}] If \(x\in F^\times\) is an \(n\)-th power in \(F_w\) for all places \(w\) outside a finite set, then \(x\in F^{\times n}\). In particular \(F^\times\cap I^n=F^{\times n}\).
\item[\textup{(ii)}] Every character of the compact group \(I/F^\times I^2\) is \(\chi_d\) for a unique \(d\in F^\times/F^{\times2}\).
\item[\textup{(iii)}] Let \(\Sigma'\) be a finite set of places. There is a finite set \(\Sigma_n\) of odd places, disjoint from \(\Sigma'\), with the following property: if \(U=\prod_{w<\infty}U_w\) with \(U_w\subset\OO_w^\times\) for all \(w\) and \(U_w\subset\OO_w^{\times n}\) for \(w\in\Sigma_n\), then \(F^\times\cap I^nU=F^{\times n}\).
\end{itemize}
\end{lemma}
\begin{proof}
(i) Since \(\mu_n\subset F\), the extension \(F(x^{1/n})/F\) is abelian, and it splits completely at almost all places. By the Chebotarev density theorem it is trivial. (ii) By class field theory \(I/F^\times I^2\) is the Galois group of the maximal abelian extension of exponent two, which is \(F(\sqrt{F^\times})\) by Kummer theory; the Kummer pairing composed with the Artin map is \((x,d)\mapsto\chi_d(x)\). (iii) Let \(X_n\) be the group of \(x\in F^\times\) with \(n\mid\ord_w(x)\) for all finite \(w\), modulo \(F^{\times n}\). It is an extension of a subgroup of the \(n\)-torsion of the class group by \(\OO^\times/\OO^{\times n}\), hence finite. For each nontrivial class choose a representative \(x\) and, by (i), an odd place \(w_x\notin\Sigma'\) at which \(x\) is not an \(n\)-th power; let \(\Sigma_n\) be the set of these places. If \(x\in F^\times\cap I^nU\) then \(n\mid\ord_w(x)\) for all \(w\) (note that \(I^n\) contains \(\prod_{w\mid\infty}F_w^\times\)), and \(x\in F_w^{\times n}U_w=F_w^{\times n}\) for \(w\in\Sigma_n\). So the class of \(x\) in \(X_n\) is trivial.
\end{proof}

\subsection{Central extensions of \texorpdfstring{\(\SL_2\)}{SL2} over a local field}\label{ss:steinberg}
Let \(k\) be a local field of characteristic zero. In \(\SL_2(k)\) write
\begin{gather*}
n(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad n^-(x)=\begin{pmatrix}1&0\\x&1\end{pmatrix},\\
w(x)=n(x)\,n^-(-x^{-1})\,n(x)=\begin{pmatrix}0&x\\-x^{-1}&0\end{pmatrix},\qquad h(x)=w(x)\,w(-1)=\begin{pmatrix}x&0\\0&x^{-1}\end{pmatrix}.
\end{gather*}

\begin{lemma}\label{lem:steinberg}
Let \(1\to A\to E\to\SL_2(k)\to1\) be a central extension of topological groups with \(A\) finite.
\begin{itemize}
\item[\textup{(a)}] The extension splits uniquely over each of the two unipotent subgroups. Write \(\tn(x)\), \(\tn^-(x)\) for the lifts; they are called \emph{canonical}. An automorphism of \(E\) preserving \(A\) pointwise maps canonical lifts to canonical lifts of the image elements.
\item[\textup{(b)}] Put \(\tw(x)=\tn(x)\tn^-(-x^{-1})\tn(x)\), \(\hh(x)=\tw(x)\tw(-1)\) and \(c_E(x,y)=\hh(x)\hh(y)\hh(xy)^{-1}\in A\). Then \(\tw(-x)=\tw(x)^{-1}\), \(\tw(x)=\tn^-(-x^{-1})\tn(x)\tn^-(-x^{-1})\), and \(\tw(1)\hh(y)\tw(1)^{-1}=\hh(y^{-1})\).
\item[\textup{(c)}] Suppose that \(E\) is a normal subgroup of a group \(E'\) and that \(\delta\in E'\) centralizes \(A\) and induces on \(\SL_2(k)\) the conjugation by \(\diag(a,1)\). Then \(\delta\,\hh(x)\,\delta^{-1}=c_E(x,a)^{-1}\,\hh(x)\).
\item[\textup{(d)}] Let \(E_1,E_2\) be two such extensions, by \(A_1\subset A_2\), with \(c_{E_1}=c_{E_2}\). Then there is a unique homomorphism \(E_1\to E_2\) over \(\SL_2(k)\) which is the inclusion on \(A_1\). It maps \(\tn,\tn^-,\tw,\hh\) to \(\tn,\tn^-,\tw,\hh\).
\end{itemize}
\end{lemma}
\begin{proof}
(a) A unipotent subgroup is isomorphic to \(k\), which is uniquely divisible; hence a central extension of it by \(A\) is abelian and split, and \(\Hom(k,A)=0\). (b) These are relations of Steinberg \cite[\S6]{St}. The first is immediate from (a). By (a), conjugation by \(\tw(x)\) maps \(\tn(t)\) to \(\tn^-(-x^{-2}t)\) and \(\tn^-(t)\) to \(\tn(-x^2t)\); applying it to the three factors of \(\tw(x)\) itself gives the second relation. Similarly \(\tw(1)\) conjugates \(\tn(t)\) to \(\tn^-(-t)\) and \(\tn^-(t)\) to \(\tn(-t)\), hence \(\tw(x)\) to \(\tn^-(-x)\tn(x^{-1})\tn^-(-x)=\tw(x^{-1})\) by the second relation, and it fixes \(\tw(-1)=\tw(1)^{-1}\). So it maps \(\hh(y)=\tw(y)\tw(-1)\) to \(\hh(y^{-1})\). (c) By (a), \(\delta\tn(t)\delta^{-1}=\tn(at)\) and \(\delta\tn^-(t)\delta^{-1}=\tn^-(a^{-1}t)\), so \(\delta\tw(x)\delta^{-1}=\tw(ax)\) and
\[\delta\hh(x)\delta^{-1}=\tw(ax)\tw(-a)=\tw(ax)\tw(-1)\,\bigl(\tw(a)\tw(-1)\bigr)^{-1}=\hh(ax)\hh(a)^{-1}.\]
Since \(\hh(ax)=c_E(a,x)^{-1}\hh(a)\hh(x)\) and \(\hh(a)\hh(x)\hh(a)^{-1}=c_E(a,x)c_E(x,a)^{-1}\hh(x)\), the claim follows. (d) This is the theorem of Steinberg and Matsumoto: \(\SL_2(k)\) is perfect, its universal central extension is the Steinberg group generated by symbols \(\tn(x),\tn^-(x)\), and the kernel of the latter is generated by the elements \(\hh(x)\hh(y)\hh(xy)^{-1}\); see \cite[\S7]{St}, \cite{Ma}, \cite{Mo}. Hence \(E_j\) is the pushout of the universal extension by the map sending these generators to \(c_{E_j}(x,y)\).
\end{proof}

We call \(\hh(x)\) the \emph{Steinberg element} and \(c_E\) the \emph{symbol} of \(E\).

\subsection{Kubota's cover of \texorpdfstring{\(\GL_2\)}{GL2}}\label{ss:kubota}
For \(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in L(F_w)\) put \(X(g)=c\) if \(c\ne0\) and \(X(g)=d\) otherwise. Kubota's cocycle \cite{Ku}, \cite[\S0.1]{KP} is
\[\sigma_w(g,g')=\Bigl(\frac{X(gg')}{X(g)},\ \frac{X(gg')}{X(g')\det g}\Bigr)_{4,w},\]
and \(\tL(F_w)=L(F_w)\times\mu_4\) with \((g,\zeta)(g',\zeta')=(gg',\zeta\zeta'\sigma_w(g,g'))\). Put \(s(g)=(g,1)\), written \(s_w\) when the place must be indicated, and let \(\tS(F_w)\) be the inverse image of \(S(F_w)\). Let \(T_L\) be the diagonal torus, \(N_L\) the upper unipotent subgroup, \(r(a)=\diag(a,1)\).

\begin{lemma}\label{lem:kubota}
\begin{itemize}
\item[\textup{(a)}] \(\sigma_w(\diag(a,b),\diag(a',b'))=(a,b')_{4,w}\). The commutator of \(s(\diag(a,b))\) and \(s(\diag(a',b'))\) is \((a,b')_{4,w}(b,a')_{4,w}\). The center of the inverse image of \(T_L(F_w)\) is \(\mu_4\cdot s(\diag(F_w^{\times4},F_w^{\times4}))\), and \(s\) is multiplicative on \(\diag(F_w^{\times4},F_w^{\times4})\).
\item[\textup{(b)}] \(\sigma_w(n(x)g,g'n(y))=\sigma_w(g,g')\); in particular \(\sigma_w(n(x),g)=1\) and \(\sigma_w(g,n(x))=1\). Moreover \(\sigma_w(n^-(x),n^-(y))=1\). Thus \(s(n(x))\) and \(s(n^-(x))\) are the canonical lifts.
\item[\textup{(c)}] In \(\tS(F_w)\) the Steinberg element is \(\hh(x)=s(h(x))\) and the symbol is \(c(x,y)=(x,y)_{4,w}^{-1}\). In particular \(\hh\) is multiplicative on \(F_w^{\times2}\), the center of the inverse image of the diagonal torus of \(S\) is \(\mu_4\cdot\hh(F_w^{\times2})\), and \(\hh(-1)\) is central in \(\tS(F_w)\).
\item[\textup{(d)}] \(s(r(d))\,\hh(x^2)\,s(r(d))^{-1}=(d,x)_{2,w}\,\hh(x^2)\).
\item[\textup{(e)}] The commutator of \(s(zI_2)\) and \(s(g)\) is \((z,\det g)_{4,w}\). For \(y\in F_w^\times\), \(s(y^4I_2)s(g)=s(y^4g)=s(g)s(y^4I_2)\).
\item[\textup{(f)}] If \(w\) is odd, \(k\mapsto\kappa^*(k)=(k,\kappa(k))\) is a homomorphism on \(K_{L,w}=\GL_2(\OO_w)\), where \(\kappa(k)=(c,d/\det k)_{4,w}\) if \(0<|c|_w<1\) and \(\kappa(k)=1\) otherwise. It coincides with \(s\) on \(T_L(\OO_w)\), \(N_L(\OO_w)\) and \(n^-(\OO_w)\).
\item[\textup{(g)}] If \(w\) is complex, \(\sigma_w=1\).
\end{itemize}
\end{lemma}
\begin{proof}
All statements are computations with the formula for \(\sigma_w\), \eqref{eq:symbols} and the relation \((x,1-x)_{4,w}=1\). (a) For diagonal matrices \(X\) is the lower right entry, so \(\sigma_w=(b',(a)^{-1})_{4,w}=(a,b')_{4,w}\); the rest follows since the symbol is nondegenerate modulo fourth powers. (b) Left multiplication by \(n(x)\) does not change the bottom row and right multiplication by \(n(y)\) does not change \(X\). For the lower unipotents, \(\sigma_w(n^-(x),n^-(y))=((x+y)/x,(x+y)/y)_{4,w}\), which is \(1\) by the relation \((u,1-u)=1\) with \(u=y/(x+y)\) when \(x+y\ne0\), and equals \((x,-x)_{4,w}^{-1}=1\) otherwise. (c) By (b), \(\tw(x)=s(w(x))\) and \(\hh(x)=\sigma_w(w(x),w(-1))\,s(h(x))=(-1,x^{-1})_{4,w}\,s(h(x))=s(h(x))\); then \(c(x,y)=\sigma_w(h(x),h(y))=(x,y^{-1})_{4,w}\). The element \(\hh(-1)\) commutes with the torus by \eqref{eq:symbols} and with the canonical unipotent lifts by Lemma~\ref{lem:steinberg}(a). (d) By (a) the commutator is \((d,x^{-2})_{4,w}=(d,x)_{2,w}\). (e) \(X(zg)=zX(g)\) gives \(\sigma_w(zI_2,g)=(z,X(g))_{4,w}\) and \(\sigma_w(g,zI_2)=(z,X(g)/\det g)_{4,w}\); both are trivial if \(z\) is a fourth power. (f) is due to Kubota \cite{Ku}; see \cite[\S0.1]{KP}. (g) The symbol is trivial.
\end{proof}

The adelic group \(\tL(\A)\) is the restricted product of the \(\tL(F_w)\) with respect to the subgroups \(\kappa^*(K_{L,w})\), \(w\) odd, modulo the subgroup \(\{(\zeta_w)\in\bigoplus_w\mu_4:\prod_w\zeta_w=1\}\). For \(\gamma\in L(F)\) one has \(\kappa(\gamma)=1\) at almost all places, and by the product formula \(s_F(\gamma)=\prod_ws_w(\gamma)\) is a homomorphism \(L(F)\to\tL(\A)\); we regard \(L(F)\) as a subgroup of \(\tL(\A)\) through it. The unipotent group \(N_L(\A)\) is embedded by \(s\). For a diagonal matrix \(t\) with entries in \(I\) put \(\hs(t)=\prod_ws_w(t_w)\), and for \(y\in I\) write \(\hh(y)=\hs(h(y))\); by Lemma~\ref{lem:kubota}(c) this is the product of the local Steinberg elements. By Lemma~\ref{lem:kubota}(e),
\[Z^4=\{\hs(z^4I_2):z\in I\}\]
is a central subgroup of \(\tL(\A)\), isomorphic to \(I^4\), and every \(\hs(zI_2)\) commutes with \(\tS(\A)\). For \(a\in F^\times\) we write \(r(a)_F=s_F(r(a))\), and \(r(a)_f\), \(r(a)_\infty\) for the products of its components at the finite, respectively the archimedean, places; thus \(r(a)_F=r(a)_f\,r(a)_\infty\). At an archimedean place the cover is canonically split, and we write elements of \(L(F_w)\) for their lifts.

\subsection{The covers of \texorpdfstring{\(\SO_7\)}{SO7} and \texorpdfstring{\(\SO_4\)}{SO4}}\label{ss:orth}
Let \(J_m\) be the \(m\times m\) matrix with ones on the antidiagonal, and \(G=\SO_7\), \(H=\SO_4\) the special orthogonal groups of \(J_7\) and \(J_4\). Write \(e_{i,j}\) for the elementary matrices, \(e'_{i,j}=e_{i,j}-e_{8-j,8-i}\), and
\[t(a,b,c)=\diag(a,b,c,1,c^{-1},b^{-1},a^{-1})\in G,\qquad t(A,B)=\diag(A,B,B^{-1},A^{-1})\in H.\]
Following \cite[\S2.1]{FG}, the cover \(\tG(F_w)\) is the group \(G(F_w)\times\mu_8\) with the cocycle
\[\sigma_{G,w}(g_1,g_2)=\sigma_{8,w}(w_0g_1w_0^{-1},w_0g_2w_0^{-1}),\qquad w_0=\diag(I_4,J_3),\]
where \(\sigma_{8,w}\) is the cocycle of the eightfold cover of \(\SL_7(F_w)\) of Kazhdan and Patterson \cite[\S0]{KP}. In \cite{FG} this is called the fourfold cover of \(G\), because the theory it leads to is of degree four. Put \(s(g)=(g,1)\). We use the following properties of \(\sigma_{8,w}\).
\begin{itemize}
\item[(K1)] For diagonal matrices, \(\sigma_{8,w}(\diag(h_k),\diag(h'_k))=\prod_{k<l}(h_k,h'_l)_{8,w}\) \cite[(3)]{FG}.
\item[(K2)] For \(1\le k\le6\) and \(y\in F_w^{\times2}\), the section \(s\) of \(\SL_7(F_w)\) at \(\diag(1,\dots,y,y^{-1},\dots,1)\) (entries in places \(k,k+1\)) is the Steinberg element of the \(\SL_2\) attached to the simple root \(\alpha_k\). Indeed the section of \cite[\S0.1]{KP} on the torus is the ordered product of the Steinberg elements of the simple roots. Alternatively, in the block-compatible normalization of \cite{BLS} the restriction of \(\sigma_{8,w}\) to this \(\SL_2\) is Kubota's cocycle of degree eight, and the computation in the proof of Lemma~\ref{lem:kubota}(c) gives \(\hh(x)=(-1,x)_{8,w}^{\pm1}s(h(x))\), which is \(s(h(x))\) for squares by \eqref{eq:symbols}.
\item[(K3)] At an odd place the cover splits over \(G(\OO_w)\), by a homomorphism \(\kappa^*\) which coincides with \(s\) on diagonal matrices; the product \(\prod_ws_w\) defines the embedding of the rational diagonal matrices in the adelic cover \cite[\S2.1]{FG}.
\end{itemize}
The adelic cover \(\tG(\A)\) is formed as in \S\ref{ss:kubota}, and \(G(F)\) embeds in it. Since \(\SL_7(F)\), \(\SL_7(\OO_w)\) and the unipotent subgroups have no nontrivial homomorphisms to \(\mu_8\), the splittings over \(G(F)\), over \(G(\OO_w)\) for odd \(w\), and over unipotent subgroups are restrictions of unique splittings. In particular canonical lifts of integral unipotent elements lie in \(\kappa^*(G(\OO_w))\).

The group \(H\) is embedded in \(G\) as the stabilizer of the standard basis vectors \(E_1,E_4,E_7\) of \(F^7\), so that \(t(A,B)\) corresponds to \(t(1,A,B)\) \cite[(26)]{FG}. We identify \(H\) with its image and let \(\tH(F_w)\), \(\tH(\A)\) be its inverse images. Let \(T\) be the diagonal torus of \(H\), \(N\) the unipotent group of the matrices
\[l(r_1,r_2)=(I_7+r_1e'_{2,3})(I_7+r_2e'_{2,5}),\]
and \(B=TN\). Put \(m(a)=t(a,1)\). The two positive roots \(\alpha_-,\alpha_+\) of \(H\) are orthogonal, with root vectors \(e'_{2,3}\), \(e'_{2,5}\) and coroots \(h_-(x)=t(x,x^{-1})\), \(h_+(x)=t(x,x)\). Since \((e'_{2,3},e'_{3,2})\) and \((e'_{2,5},e'_{5,2})\) are \(\mathfrak{sl}_2\)-pairs, there are homomorphisms \(\iota_\pm\colon S\to H\) over \(F\) with
\begin{equation}\label{eq:iota}
\iota_-(n(r))=I_7+r\,e'_{2,3},\quad\iota_-(n^-(r))=I_7+r\,e'_{3,2},\qquad \iota_+(n(r))=I_7-2r\,e'_{2,5},\quad\iota_+(n^-(r))=I_7-\tfrac r2\,e'_{5,2},
\end{equation}
and \(\iota_\pm(h(x))=h_\pm(x)\). Their images commute, and \(\iota(s,s')=\iota_-(s)\iota_+(s')\) is a homomorphism \(S\times S\to H\) with kernel \(\{(1,1),(-1,-1)\}\). On tori, \(\iota(h(x),h(y))=t(xy,y/x)\). The connecting homomorphism of this isogeny is the spinor norm \(\sn\colon H(k)\to k^\times/k^{\times2}\), for \(k=F\) or \(F_w\). Its kernel is \(\iota(S(k)\times S(k))\) and \(\sn(t(A,B))=AB\). Hence
\begin{equation}\label{eq:HTS}
H(k)=T(k)\cdot\iota(S(k)\times S(k)).
\end{equation}

\begin{lemma}\label{lem:spin}
Let \(w\) be a place of \(F\). In (a) the Hilbert symbols are those of \(F_w\).
\begin{itemize}
\item[\textup{(a)}] On \(T(F_w)\) the cocycle is
\(\sigma_{G,w}(t(A,B),t(C,D))=(A,C)_8^{-1}(B,D)_8^{-1}(A,D)_8(B,C)_8^{-1}\),
and the commutator of \(s(t(A,B))\) and \(s(t(C,D))\) is \((A,C)_4^{-1}(B,D)_4^{-1}\). The center of the inverse image of \(T(F_w)\) is \(\mu_8\cdot s(t(F_w^{\times4},F_w^{\times4}))\), and \(s\) is multiplicative on \(t(F_w^{\times4},F_w^{\times4})\). In \(\tG(F_w)\) the commutator of \(s(t(c,c,c))\) and \(s(t(a,b,d))\) is \((c,abd)_4^{-1}\).
\item[\textup{(b)}] For each sign, the pullback of \(\tH(F_w)\) by \(\iota_\pm\) has symbol \((x,y)_{4,w}^{-1}\). Hence there are unique homomorphisms \(\ti_\pm\colon\tS(F_w)\to\tH(F_w)\) over \(\iota_\pm\) which are the inclusion \(\mu_4\subset\mu_8\) on the centers. Their images commute, and \(\ti(s,s')=\ti_-(s)\ti_+(s')\) is a homomorphism over \(\iota\).
\item[\textup{(c)}] For \(A,B\in F_w^\times\),
\begin{equation}\label{eq:six}
s\bigl(t(A^4,B^4)\bigr)=\ti\bigl(\hh((A/B)^2),\ \hh((AB)^2)\bigr).
\end{equation}
\item[\textup{(d)}] The element \(c_w=s(t(-1,-1))\) equals \(\ti_-(\hh(-1))=\ti_+(\hh(-1))\). It is central in \(\tH(F_w)\) and \(c_w^2=1\). The kernel of \(\ti\) consists of the elements \((\zeta a,\zeta^{-1}a)\) with \(\zeta\in\mu_4\) and \(a\in\{1,\hh(-1)\}\).
\end{itemize}
\end{lemma}
\begin{proof}
(a) Conjugation by \(w_0\) carries \(t(1,A,B)\) to \(\diag(1,A,B,1,1,A^{-1},B^{-1})\), and (K1) gives the formula. The commutator is the quotient of the cocycle by its transpose. The last assertion is the same computation for \(\diag(c,c,c,1,c^{-1},c^{-1},c^{-1})\) and \(\diag(a,b,d,1,a^{-1},b^{-1},d^{-1})\).

(b) Conjugation by \(m(a)=t(a,1)\) multiplies both root vectors \(e'_{2,3}\), \(e'_{2,5}\) by \(a\) and the opposite ones by \(a^{-1}\). So \(\delta=s(m(a))\) acts on the pullback of \(\tH(F_w)\) by \(\iota_\pm\) as in Lemma~\ref{lem:steinberg}(c), and that lemma gives \(c_\pm(x,a)^{-1}=[\delta,\hh_\pm(x)]\), where \(\hh_\pm(x)\) denotes the Steinberg element, a lift of \(t(x,x^{\pm1})\). By (a) this commutator is \((a,x)_4^{-1}\). Hence \(c_\pm(x,a)=(x,a)_4^{-1}\), the symbol of \(\tS(F_w)\) by Lemma~\ref{lem:kubota}(c), and Lemma~\ref{lem:steinberg}(d) gives \(\ti_\pm\). For fixed \(b\), the map \(a\mapsto[\ti_-(a),\ti_+(b)]\) is a homomorphism from \(\tS(F_w)\) to \(\mu_8\) which is trivial on \(\mu_4\); it is trivial because \(\SL_2(F_w)\) is perfect.

(c) We compute in the eightfold cover of \(\SL_7(F_w)\), after conjugation by \(w_0\). For \(j\ne k\) let \(\varphi_{jk}\colon\SL_2\to\SL_7\) be the homomorphism with \(\varphi_{jk}(n(r))=I_7+re_{j,k}\) and \(\varphi_{jk}(n^-(r))=I_7+re_{k,j}\), and let \(\hh_{jk}(x)\) be the Steinberg element of the pullback of the cover by \(\varphi_{jk}\). We use four facts.

\emph{(S1)} The symbol of each of these pullbacks is \(c_8(x,y)=(x,y)_8^{-1}\). This follows from Lemma~\ref{lem:steinberg}(c) applied to a diagonal matrix with entries \(a\) in place \(j\) and \(a^{-1}\) in a place different from \(j,k\); by (K1) the commutator of the sections at two diagonal matrices \(\diag(h_l)\), \(\diag(h'_l)\) of determinant one is \(\prod_l(h_l,h'_l)_8^{-1}\).

\emph{(S2)} If \(\{j,k\}\cap\{j',k'\}=\varnothing\), the lifts of \(\varphi_{jk}(\SL_2)\) and \(\varphi_{j'k'}(\SL_2)\) commute, by the argument in (b).

\emph{(S3)} For \(y\in F_w^{\times2}\): \(\hh_{kj}(y)=\hh_{jk}(y)^{-1}\), and \(\hh_{jl}(y)=\hh_{jk}(y)\hh_{kl}(y)\) for distinct \(j,k,l\). For the first, \(\varphi_{kj}\) exchanges the roles of \(n(r)\) and \(n^-(r)\), so in terms of the canonical lifts for \(\varphi_{jk}\) its Steinberg element is \(\tn^-(x)\tn(-x^{-1})\tn^-(x)\cdot\tn^-(-1)\tn(1)\tn^-(-1)\), which by the second relation of Lemma~\ref{lem:steinberg}(b) equals \(\tw(-x^{-1})\tw(1)=\hh(-x^{-1})\hh(-1)^{-1}\). For the second, \(\tw_{kl}(1)\) conjugates the canonical lifts of \(I_7+re_{j,k}\) and \(I_7+re_{k,j}\) to those of \(I_7-re_{j,l}\) and \(I_7-re_{l,j}\), so it conjugates \(\hh_{jk}(x)\) to \(\tw_{jl}(-x)\tw_{jl}(1)=\hh_{jl}(-x)\hh_{jl}(-1)^{-1}\). On the other hand \(\hh_{jk}(x)^{-1}\tw_{kl}(1)\hh_{jk}(x)=\tw_{kl}(x)\), so the same conjugate equals \(\hh_{jk}(x)\tw_{kl}(x)\tw_{kl}(-1)=\hh_{jk}(x)\hh_{kl}(x)\). In both cases one is left with the identities \(\hh(-y)\hh(-1)^{-1}=\hh(y)\) and \(\hh(y^{-1})=\hh(y)^{-1}\) for squares \(y\), which follow from (S1), since \(c_8(-1,y)=c_8(y,-1)=1\) and \(c_8(y,y^{-1})=1\) for squares by \eqref{eq:symbols}. (We used \(\tw(-x)\tw(1)=\hh(-x)\hh(-1)^{-1}\), which holds because \(\tw(1)^2=\hh(-1)^{-1}\).)

\emph{(S4)} By \eqref{eq:iota}, after conjugation by \(w_0\),
\[\iota_-=\varphi_{23}\cdot(\varphi_{76}\circ\mathrm{Ad}\,h(i)),\qquad \iota_+=(\varphi_{27}\circ\mathrm{Ad}\,h(\lambda_1))\cdot(\varphi_{36}\circ\mathrm{Ad}\,h(\lambda_2)),\qquad\lambda_1^2=-2,\ \lambda_2^2=2,\]
with \(\lambda_1,\lambda_2\in F\) by \eqref{eq:field}. The factors commute by (S2). Composing with an inner automorphism by \(h(\lambda)\) multiplies the Steinberg element \(\hh(x)\) by the commutator \(c_8(\lambda,x)c_8(x,\lambda)^{-1}=(\lambda,x)_4^{-1}\). For \(\iota_-\) this factor is \((i,x)_4^{-1}\); for \(\iota_+\) the product of the two factors is \((\lambda_1\lambda_2,x)_4^{-1}\) with \(\lambda_1\lambda_2=\pm2i=\pm(1+i)^2\). Since \(i\) and \(\pm2i\) are squares in \(F\), both are trivial when \(x\) is a square. Hence for squares \(y\), using (S3),
\[\hh_-(y)=\hh_{23}(y)\,\hh_{67}(y)^{-1},\qquad\hh_+(y)=\hh_{27}(y)\,\hh_{36}(y)=\prod_{k=2}^{6}\hh_{k,k+1}(y)\cdot\prod_{k=3}^{5}\hh_{k,k+1}(y).\]

Now let \(x=(A/B)^2\) and \(y=(AB)^2\). By (K2) each \(\hh_{k,k+1}\) at a square is the value of the section \(s\). The right side of \eqref{eq:six} is therefore a product of values of \(s\), and of inverses of such values, at diagonal matrices whose entries are \(x^{\pm1}\), \(y^{\pm1}\) or \(1\). By (K1) the cocycle on such matrices is a product of symbols \((z,z')_8^{\pm1}\) with \(z,z'\in\{x,y\}\), and these are trivial: \((x,x)_8=(A/B,A/B)_2=1\), \((y,y)_8=1\) and \((x,y)_8=(A/B,AB)_2=(A,B)_2(B,A)_2=1\) by \eqref{eq:symbols}. So the product is the value of \(s\) at the product of the matrices, which has the entries \(xy=A^4\), \(x^{-1}y=B^4\), \(x^{-1}y^{-1}=A^{-4}\), \(xy^{-1}=B^{-4}\) in the places \(2,3,6,7\). This matrix is the conjugate of \(t(1,A^4,B^4)\) by \(w_0\), which proves \eqref{eq:six}.

(d) Apply \eqref{eq:six} to \((A,B)=(\zeta_8,\zeta_8^{-1})\) and to \((A,B)=(\zeta_8,\zeta_8)\). The element \(c_w\) commutes with the lifts of the torus by (a) and \eqref{eq:symbols}, and with the canonical unipotent lifts because \(t(-1,-1)=-I_4\) is central in \(H\); these generate \(\tH(F_w)\). By (a), \(c_w^2=(-1,-1)_8^{-2}=1\). The description of the kernel follows.
\end{proof}

At an odd place put
\begin{equation}\label{eq:Kw}
K_{S,w}=\SL_2(\OO_w),\qquad K_{H,w}=\iota(K_{S,w}\times K_{S,w})\cdot T(\OO_w)\subset H(F_w)\cap G(\OO_w).
\end{equation}
This is a compact open subgroup of \(H(F_w)\), and \(H(F_w)=B(F_w)\,\iota(K_{S,w}\times K_{S,w})\) by \eqref{eq:HTS} and the Iwasawa decomposition of \(S(F_w)\). Since \(\SL_2(\OO_w)\) is generated by unipotent elements, \(\ti\circ(\kappa^*\times\kappa^*)=\kappa^*\circ\iota\) on \(K_{S,w}\times K_{S,w}\). The local maps therefore define a homomorphism
\[\ti\colon\tS(\A)\times\tS(\A)\longrightarrow\tH(\A)\]
which is compatible with the embeddings of \(S(F)\times S(F)\) and \(H(F)\) (because \(\SL_2(F)\) is perfect) and with those of the unipotent subgroups. For \(t\in T(\A)\) put \(\hs(t)=\prod_ws_w(t_w)\in\tH(\A)\). By \eqref{eq:six},
\begin{equation}\label{eq:sixglobal}
\hs\bigl(t(A^4,B^4)\bigr)=\ti\bigl(\hh((A/B)^2),\ \hh((AB)^2)\bigr)\qquad(A,B\in I),
\end{equation}
and for \(\alpha,\beta\in F^\times\) this element is the rational lift of \(t(\alpha^4,\beta^4)\). We write \(m(a)_F\), \(m(a)_f\), \(m(a)_\infty\) as for \(r(a)\). The center of the inverse image of \(T(\A)\) is \(\mu_8\cdot\hs(t(I^4,I^4))\).

\section{Theta functions on the cover of \texorpdfstring{\(\GL_2\)}{GL2} and their types}\label{sec:types}
The ray identities distinguish theta functions by what happens when they
are restricted to the cover of \(\SL_2\). We describe the components of
this restriction and show how to read their quadratic characters from
the Borel constant term. This gives the type condition
\textup{(T)} in Theorem~\ref{thm:main}.

\subsection{The theta space}\label{ss:thetaL}
Let \(B_L=T_LN_L\) be the upper triangular Borel subgroup of \(L\). By Lemma~\ref{lem:kubota}(a) the center of the inverse image of \(T_L(\A)\) is \(\mu_4\cdot\hs(\diag(I^4,I^4))\). For \(s\in\C\) let \(\xi_s\) be the genuine character of the group
\[B^L_*=T_L(F)\cdot\mu_4\,\hs(\diag(I^4,I^4))\cdot N_L(\A)\]
which is trivial on \(T_L(F)\) and \(N_L(\A)\) and satisfies \(\xi_s(\hs(\diag(a,b)))=|a/b|_\A^{(1+s)/2}\) for \(a,b\in I^4\). It is well defined by Lemma~\ref{lem:field}(i). Let \(I_L(s)\) be the space of smooth genuine functions \(f\) on \(\tL(\A)\) that are right-finite under a maximal compact subgroup and satisfy \(f(bg)=\xi_s(b)f(g)\) for \(b\in B^L_*\). A \emph{section} is a family \(f_s\in I_L(s)\), holomorphic in \(s\), whose members are right-invariant under a fixed compact open subgroup of \(\tL(\A_f)\), the inverse image of \(L(\A_f)\) for the ring \(\A_f\) of finite adeles, and span a finite-dimensional space under the maximal compact subgroup at infinity. The Eisenstein series
\[E(g,s;f_s)=\sum_{\gamma\in B_L(F)\backslash L(F)}f_s(\gamma g)\]
converges for \(\Re(s)>1\) and continues meromorphically~\cite{MW}. Its constant term along \(N_L\) is \(f_s+M(s)f_s\), where \(M(s)f(g)=\int_{N_L(\A)}f(w^{-1}ng)\,dn\) with \(w=w(1)\) is the standard intertwining operator. We use the two realizations of the inducing representation in \cite[\S II.1, Proposition~II.1.2]{KP}. Write \(J_s\) for the intertwining identification from the restricted tensor product of the local principal series to the scalar, rationally invariant model just defined. Equivalently, induce first from the full adelic torus with values in its irreducible torus representation, then evaluate in its rational model. A factorizable section means \(J_s(\otimes'_w f_{s,w})\). Let \(\Sigma\) contain the archimedean and dyadic places and the finite places where \(f_{s,w}\) is not the normalized spherical section. With \(\zeta_F^\Sigma\) the product of the finite factors outside \(\Sigma\),
\begin{equation}\label{eq:GK}
 M(s)f_s=\frac{\zeta_F^\Sigma(4s)}{\zeta_F^\Sigma(1+4s)}
 J_{-s}\!\left(\bigotimes_{w\in\Sigma} M_w(s)f_{s,w}
             \,\otimes\!\bigotimes_{w\notin\Sigma}' f^\circ_{-s,w}\right).
\end{equation}
Indeed the modified coroot is \(4\alpha^\vee\), giving the local Gindikin--Karpelevich factor \((1-q_w^{-1-4s})/(1-q_w^{-4s})\)~\cite[\S I.2]{KP}, \cite{Mc}. The local operators are holomorphic and nonzero for \(\Re(s)>0\). Hence the pole at \(1/4\) is at most simple, and the constant term of the residue is \(\Res_{s=1/4}M(s)f_s\).

\begin{definition}\label{def:thetaL}
The theta space \(\Theta_L\) is the span of the functions \(\rho(g)\Res_{s=1/4}E(\,\cdot\,,s;f_s)\), for \(g\in\tL(\A)\) and sections \(f_s\).
\end{definition}

The space \(\Theta_L\) is not zero: for a factorizable section with \(M_w(1/4)f_{1/4,w}\ne0\) for \(w\in\Sigma\) the residue has nonzero constant term. A scalar matrix \(z\) at an archimedean place is a fourth power, so its lift is central in \(\tL(\A)\) and \(\xi_s\) is trivial on it; hence
\begin{equation}\label{eq:scalars}
\Phi(gz)=\Phi(g)\qquad(\Phi\in\Theta_L,\ z\ \text{an archimedean scalar}).
\end{equation}

\paragraph{Whittaker coefficients.}
For the character \(\psi\) fixed in \S\ref{ss:results}, the Whittaker function of \(\Phi\in\Theta_L\) is
\[
      W_\Phi(g)=\int_{F\backslash\A}\Phi(n(x)g)\,\psi(x)\,dx,
      \qquad n(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix}.
\]
Thus \(\ell_a(\Phi)=|a|_f^{-1/2}W_\Phi(r(a)_f)\) and
\(\tau_\Phi(a)=\ell_a(\Phi)/\ell_1(\Phi)\) whenever \(\ell_1(\Phi)\ne0\).

\subsection{Forms of type \texorpdfstring{\(d\)}{d} on the cover of \texorpdfstring{\(\SL_2\)}{SL2}}\label{ss:rankone}
Let \(B_S=T_SN_S\) be the upper triangular Borel subgroup of \(S\). By Lemma~\ref{lem:kubota}(c) the center of the inverse image of \(T_S(\A)\) is \(\mu_4\cdot\hh(I^2)\), and \(\hh\) is multiplicative on \(I^2\). For \(d\in F^\times\) and \(s\in\C\) let \(\Xi^{(d)}_s\) be the genuine character of
\[B^S_*=T_S(F)\cdot\mu_4\,\hh(I^2)\cdot N_S(\A)\]
which is trivial on \(T_S(F)\) and \(N_S(\A)\) and satisfies
\begin{equation}\label{eq:Xi}
\Xi^{(d)}_s(\hh(x^2))=\chi_d(x)\,|x|_\A^{2(1+s)}\qquad(x\in I).
\end{equation}
The right side depends only on \(x^2\) by \eqref{eq:symbols}, and the character is well defined by Lemma~\ref{lem:field}(i). It depends only on the class of \(d\) in \(F^\times/F^{\times2}\). Define the induced space \(I^{(d)}_S(s)\), sections \(P_s\), and the Eisenstein series \(E_S(g,s;P_s)=\sum_{\gamma\in B_S(F)\backslash S(F)}P_s(\gamma g)\) as in \S\ref{ss:thetaL}. Induction in stages identifies the rational torus model with the restricted tensor product as in \S\ref{ss:thetaL}. Here the center on the coroot consists of squares, and the Gindikin--Karpelevich factor still uses \(4\alpha^\vee\): on \(\hh(\varpi^4)\) the quadratic factor is \(\chi_d(\varpi^2)=1\). Thus \eqref{eq:GK} has the same spherical scalar.

\begin{definition}\label{def:type}
For \(d\in F^\times\), \(\Theta^{(d)}_S\) is the span of the functions \(\rho(g)\Res_{s=1/4}E_S(\,\cdot\,,s;P_s)\) for \(g\in\tS(\A)\) and sections \(P_s\) of \(I^{(d)}_S(s)\). A function on \(\tS(\A)\) has \emph{type} \(d\) if it lies in \(\Theta^{(d)}_S\). We put \(\Theta_L[d]=\{\Phi\in\Theta_L:\Phi|_{\tS(\A)}\in\Theta^{(d)}_S\}\).
\end{definition}

For a function \(\varphi\) on \(S(F)\backslash\tS(\A)\) write \(c_\varphi(g)=\int_{F\backslash\A}\varphi(n(x)g)\,dx\) for its constant term.

\begin{lemma}\label{lem:rankone}
Let \(\varphi\in\Theta^{(d)}_S\).
\begin{itemize}
\item[\textup{(a)}] \(\varphi\) is a smooth genuine function on \(S(F)\backslash\tS(\A)\). It is square-integrable and orthogonal to all cusp forms.
\item[\textup{(b)}] \(c_\varphi(\hh(x^2)g)=\chi_d(x)\,|x|_\A^{3/2}\,c_\varphi(g)\) for \(x\in I\), \(g\in\tS(\A)\).
\item[\textup{(c)}] A function in \(\sum_{d'}\Theta^{(d')}_S\) with vanishing constant term is zero, and the sum of the spaces \(\Theta^{(d')}_S\), \(d'\in F^\times/F^{\times2}\), is direct.
\item[\textup{(d)}] \(\varphi(g\,\hh(-1)_w)=\varphi(g)\) for every place \(w\), where \(\hh(-1)_w\) is the Steinberg element at \(w\).
\item[\textup{(e)}] If \(\varphi\) is the residue of a section \(P_s\), then \(\rho(g)\varphi\), for \(g\) in \(\tS(\A_f)\) or in the maximal compact subgroup \(K_{S,\infty}\) of \(S(F\otimes\mathbb R)\), and \(\rho(X)\varphi\), for \(X\) in the enveloping algebra of the Lie algebra of \(S(F\otimes\mathbb R)\), are the residues of the sections \(\rho(g)P_s\) and \(\rho(X)P_s\). In particular \(\varphi\) is finite under \(K_{S,\infty}\), and all its derivatives are square-integrable.
\end{itemize}
\end{lemma}
\begin{proof}
It suffices to treat a residue \(\varphi=\Res_{s=1/4}E_S(\,\cdot\,,s;P_s)\). Its constant term is \(\Res_{s=1/4}M(s)P_s\), with \(M(s)P(g)=\int_{N_S(\A)}P(w^{-1}ng)\,dn\) and \(w=w(1)\in S(F)\). The rational lift of \(w\) is the product of the local elements \(\tw(1)\), so by Lemma~\ref{lem:steinberg}(b) it conjugates \(\hh(y)\) to \(\hh(y^{-1})\). The change of variable \(n\mapsto\hh(x^2)n\hh(x^2)^{-1}\) has modulus \(|x|_\A^4\), hence \(M(s)P(\hh(x^2)g)=|x|_\A^4\,\Xi^{(d)}_s(\hh(x^{-2}))\,M(s)P(g)=\chi_d(x)|x|_\A^{2(1-s)}M(s)P(g)\). At \(s=1/4\) this is (b). The half-sum of the positive roots takes the value \(|y|_\A\) on \(h(y)\), and by (b) the constant term has the exponent \(|y|_\A^{3/4}\) on \(\hh(y)\), \(y\in I^2\); the residue is therefore square-integrable by Langlands' criterion \cite[I.4.11]{MW}. It is orthogonal to cusp forms because the Eisenstein series is. This proves (a). (c) A function as in (a) with vanishing constant term along \(N_S\) is cuspidal, since the constant terms along the other rational Borel subgroups are obtained by left translation by \(S(F)\); being orthogonal to cusp forms it is zero. If \(\sum_{d'}\varphi_{d'}=0\) then \(\sum_{d'}c_{\varphi_{d'}}=0\), and by (b) and the linear independence of the characters \(\chi_{d'}\) of \(I\) each \(c_{\varphi_{d'}}\) vanishes. (d) By Lemma~\ref{lem:kubota}(c), \(\hh(-1)_w\) is central in \(\tS(\A)\), and it equals \(\hh(x^2)\) for the idele \(x\) which is \(i\) at \(w\) and \(1\) elsewhere. So it acts on \(I_S^{(d)}(s)\) by \(\chi_d(x)=(d,i)_{2,w}=1\), see \eqref{eq:symbols}, and commutes with the summation over \(\gamma\). (e) The operators \(\rho(g)\) and \(\rho(X)\) map sections to sections and commute with the summation over \(\gamma\) and with the residue; the last assertion follows from (a).
\end{proof}

\begin{lemma}\label{lem:conj}
For \(d\in F^\times\) let \(c_d(g)=r(d)_F^{-1}\,g\,r(d)_F\). This is an automorphism of \(\tS(\A)\) which preserves \(S(F)\), with \(c_d(n(x))=n(x/d)\), and
\[\Theta^{(dd')}_S=\{\varphi\circ c_d:\varphi\in\Theta^{(d')}_S\}\qquad(d,d'\in F^\times).\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:kubota}(d), \(c_d(\hh(x^2))=\chi_d(x)\hh(x^2)\). Hence \(P\mapsto P\circ c_d\) maps \(I^{(d')}_S(s)\) to functions transforming by \(\Xi^{(dd')}_s\), and it commutes with the summation over \(B_S(F)\backslash S(F)\). Write \(r(d)_F=r(d)_f\,r(d)_\infty\) and \(r(d)_\infty=z\,h_\infty\) with \(z\) an archimedean scalar and \(h_\infty\in T_S(F\otimes\mathbb R)\). Then \(P\circ c_d(g)=P(h_\infty^{-1}\,r(d)_f^{-1}g\,r(d)_f\,h_\infty)\), and \(h_\infty^{-1}\) lies in the center of the torus, so
\(P_s\circ c_d=\Xi^{(d')}_s(h_\infty^{-1})\,\rho(h_\infty)P'_s\) with \(P'_s(g)=P_s(r(d)_f^{-1}g\,r(d)_f)\).
The latter is a section of \(I^{(dd')}_S(s)\): conjugation by \(r(d)_f\) does not affect the archimedean components and maps compact open subgroups to compact open subgroups. So \(\varphi\circ c_d\) is a translate of a residue for the type \(dd'\) when \(\varphi\) is a residue for the type \(d'\), and \((\rho(g)\varphi)\circ c_d=\rho(c_d^{-1}(g))(\varphi\circ c_d)\). This gives one inclusion; the other follows by applying it to \(d^{-1}\).
\end{proof}

\subsection{The type decomposition of a theta function}\label{ss:decomp}

\begin{lemma}\label{lem:types}
\begin{itemize}
\item[\textup{(i)}] For every \(\Phi\in\Theta_L\) there are a finite set \(D\subset F^\times/F^{\times2}\) and unique functions \(\varphi_d\in\Theta^{(d)}_S\), \(d\in D\), with \(\Phi|_{\tS(\A)}=\sum_{d\in D}\varphi_d\).
\item[\textup{(ii)}] A vector \(\Phi\in\Theta_L\) belongs to \(\Theta_L[d]\) if and only if \(c_\Phi(\hh(x^2)g)=\chi_d(x)|x|_\A^{3/2}c_\Phi(g)\) for all \(x\in I\) and \(g\in\tS(\A)\).
\item[\textup{(iii)}] In \textup{(i)}, for each \(d\in D\) there is \(\Phi_d\in\Theta_L[d]\) with \(\Phi_d|_{\tS(\A)}=\varphi_d\).
\item[\textup{(iv)}] \(\Theta_L[d]\) is stable under \(\rho(g)\) for \(g\in\tS(\A)\). For \(b\in F^\times\), both \(\rho(r(b)_F)\) and \(\rho(r(b)_f)\) map \(\Theta_L[d]\) onto \(\Theta_L[bd]\); more precisely \((\rho(r(b)_F)\Phi)|_{\tS(\A)}=\Phi|_{\tS(\A)}\circ c_b\).
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let first \(\Phi=\Res_{s=1/4}E(\,\cdot\,,s;f_s)\), with \(f_s\) right-invariant under a compact open subgroup \(K_L\) of \(\tL(\A_f)\). Since \(B_L(F)\backslash L(F)=B_S(F)\backslash S(F)\), the restriction of the Eisenstein series to \(\tS(\A)\) is the series \(E_S\) of the restricted function \(f_s|_{\tS(\A)}\). For \(x\in I\) and \(g\in\tL(\A)\) put \(F_g(x)=|x|_\A^{-2(1+s)}f_s(\hh(x^2)g)\). Since \(\hh(\gamma^2)\) is rational for \(\gamma\in F^\times\) and \(\hh(y^4)=\hs(\diag(y^4,y^{-4}))\) lies in the center of the torus with \(\xi_s(\hh(y^4))=|y|_\A^{4(1+s)}\), the function \(F_g\) is defined on the compact group \(I/F^\times I^2\). Let \(g\in\tS(\A)\) and write \(g=ntk\) by the Iwasawa decomposition, with \(t\) in the inverse image of \(T_S(\A)\) and \(k\) in a fixed maximal compact subgroup. As \(\hh(x^2)\) is central in the inverse image of the torus, \(f_s(\hh(x^2)g)=f_s(tk\cdot k^{-1}\hh(x^2)k)\). By compactness there is an open subgroup \(W_0\) of the finite ideles such that \(k^{-1}\hh(x^2)k\in K_L\) for all \(x\in W_0\) and all \(k\). Hence \(F_g\) factors through the finite group \(Q=I/F^\times I^2W_0\) for all \(g\in\tS(\A)\) and all \(s\) (the archimedean ideles are squares). By Lemma~\ref{lem:field}(ii) its Fourier expansion on \(Q\) reads
\[f_s|_{\tS(\A)}=\sum_{d\in D}P^{(d)}_s,\qquad P^{(d)}_s(g)=\frac1{|Q|}\sum_{x\in Q}\chi_d(x)\,|x|_\A^{-2(1+s)}f_s(\hh(x^2)g),\]
where \(D\) is the finite set of \(d\) with \(\chi_d\) trivial on \(W_0\). Each \(P^{(d)}_s\) is a section of \(I^{(d)}_S(s)\); taking residues gives the decomposition. For a translate \(\rho(g)\Phi\), write \(g=g_fg_\infty\) and \(g_\infty=zs_\infty\) with \(z\) a scalar and \(s_\infty\in S(F\otimes\mathbb R)\); by \eqref{eq:scalars}, \((\rho(g)\Phi)|_{\tS(\A)}=\rho(s_\infty)\bigl((\rho(g_f)\Phi)|_{\tS(\A)}\bigr)\), and \(\rho(g_f)\Phi\) is the residue for the section \(\rho(g_f)f_s\). Uniqueness is Lemma~\ref{lem:rankone}(c).

(ii) follows from (i) and Lemma~\ref{lem:rankone}(b),(c): the constant terms \(c_{\varphi_d}\) transform by distinct characters.

(iii) Again let \(\Phi\) be the residue for \(f_s\); the case of a translate is reduced to this one as in (i). Shrinking \(K_L\) we may assume, by Lemma~\ref{lem:field}(iii) with \(n=4\), that \(F^\times\cap I^4\det K_L=F^{\times4}\). Then \(U=F^\times I^4\det K_L\) is an open subgroup of \(I\) and \(\delta(\alpha y^4u)=\alpha F^{\times2}\) is a well defined homomorphism \(\delta\colon U\to F^\times/F^{\times2}\). For \(e\in F^\times\) and \(g\in\tL(\A)\) let \(P^{(e)}f_s(g)\) be the integral of \(\chi_e(x)F_g(x)\) over \(I/F^\times I^2\), and define
\[Q_df_s(g)=\begin{cases}P^{(d\,\delta(\det g))}f_s(g),&\det g\in U,\\0,&\text{otherwise.}\end{cases}\]
The commutator of \(\hh(x^2)\) with the rational lift of \(t=\diag(\alpha,\beta)\) is \(\prod_w(x_w,\alpha\beta)_{2,w}=\chi_{\alpha\beta}(x)\), by Lemma~\ref{lem:kubota}(a). Hence \(P^{(e)}f_s(tg)=P^{(e\alpha\beta)}f_s(g)\), and \(Q_df_s(tg)=Q_df_s(g)\) because \(\delta(\det(tg))=\alpha\beta\,\delta(\det g)\). The function \(Q_df_s\) is also invariant under \(N_L(\A)\), transforms by \(\xi_s\) under the center of the torus, whose determinants lie in \(I^4\), and is right-invariant under \(K_L\) and finite under the maximal compact subgroup at infinity. So \(Q_df_s\) is a section of \(I_L(s)\). Its restriction to \(\tS(\A)\) is \(P^{(d)}_s\). The residue \(\Phi_d\) of \(E(\,\cdot\,,s;Q_df_s)\) lies in \(\Theta_L\) and restricts to \(\varphi_d\).

(iv) The first statement is clear. Left invariance under \(r(b)_F\) gives \(\Phi(g\,r(b)_F)=\Phi(c_b(g))\) for \(g\in\tS(\A)\), and Lemma~\ref{lem:conj} applies. Finally \(r(b)_f=r(b)_F\,r(b)_\infty^{-1}\), and \(r(b)_\infty^{-1}\) is the product of an archimedean scalar and an element \(k_b\in S(F\otimes\mathbb R)\); by \eqref{eq:scalars}, \(\rho(r(b)_f)\Phi=\rho(r(b)_F)\rho(k_b)\Phi\).
\end{proof}

\subsection{Coefficients}\label{ss:coeff}
For \(a\in F^\times\) let \(k_a\in S(F\otimes\mathbb R)\) be the element with component \(h(a^{-1/2})\) at each archimedean place; \(k_1=1\). For a function \(\varphi\) on \(\tS(\A)\) which is a finite sum of forms of various types put
\begin{equation}\label{eq:lambda}
\lambda_a(\varphi)=|a|_f^{-1/2}\int_{F\backslash\A}\varphi(n(x)k_a)\,\psi(ax)\,dx .
\end{equation}
By Lemma~\ref{lem:rankone}(d) this does not depend on the choice of the square roots.

\begin{lemma}\label{lem:coeffL}
\begin{itemize}
\item[\textup{(i)}] For \(\Phi\in\Theta_L\) with type decomposition \(\sum_{d\in D}\varphi_d\) and \(a\in F^\times\), \(\ell_a(\Phi)=\lambda_a(\Phi|_{\tS(\A)})=\sum_{d\in D}\lambda_a(\varphi_d)\).
\item[\textup{(ii)}] If \(\varphi\in\Theta^{(d)}_S\) is not zero, there are \(b\in F^\times\) and \(g\in\tS(\A)\) with \(\int_{F\backslash\A}\varphi(n(x)g)\psi(bx)\,dx\ne0\).
\end{itemize}
\end{lemma}
\begin{proof}
(i) Write \(r(a)_f=r(a)_F\,r(a)_\infty^{-1}\). Since \(\Phi\) is left-invariant under \(r(a)_F\) and \(r(a)_F^{-1}n(x)r(a)_F=n(x/a)\), the change of variable \(x\mapsto ax\), of modulus \(|a|_\A=1\), gives
\[W_\Phi(r(a)_f)=\int_{F\backslash\A}\Phi\bigl(n(x)\,r(a)_\infty^{-1}\bigr)\,\psi(ax)\,dx .\] Now \(r(a)_\infty^{-1}\) is the product of the scalar \(a^{-1/2}\) and \(k_a\), and \eqref{eq:scalars} applies.

(ii) Otherwise the Fourier expansion on \(F\backslash\A\) shows that \(\varphi(n(x)g)=c_\varphi(g)\) for all \(x\in\A\), so \(\varphi\) is left-invariant under \(N_S(\A)\). Being invariant under the rational element \(w(1)\), it is left-invariant under the canonical lifts of the lower unipotent subgroup as well, hence under the Steinberg elements \(\hh(x)\) at every place and under \(\hh(x)\hh(y)\hh(xy)^{-1}=(x,y)_{4,w}^{-1}\). At an odd place this symbol takes all values in \(\mu_4\). As \(\varphi\) is genuine, \(\varphi=0\).
\end{proof}
\section{The descent of Friedberg and Ginzburg}\label{sec:FG}

\subsection{The theta representation of the cover of \texorpdfstring{\(\SO_7\)}{SO7}}
Let \(U\) be the upper triangular unipotent subgroup of \(G\) and \(T_G\) the diagonal torus. Let \(P=MV\) be the Siegel parabolic subgroup, with Levi subgroup \(M\cong\GL_3\) embedded by \(g\mapsto\diag(g,1,g^*)\), \(g^*=J_3\,{}^tg^{-1}J_3\), and unipotent radical \(V\), and put \(N_3=U\cap M\) and \(D(c)=t(c,c,c)\), the center of \(M\). Let \(R=M_RU_R\) be the parabolic subgroup stabilizing the line through \(E_1\), with Levi subgroup \(\GL_1\times\SO_5\). The group \(H\) of \S\ref{ss:orth} lies in \(M_R\) and fixes the character \(\psi_R(u)=\psi(u_{1,4})\) of \(U_R(\A)\).

The theta space \(\Theta_G\) is the span of the right translates by \(\tG(\A)\) of the multi-residues at \((s_1,s_2,s_3)=(\frac34,\frac24,\frac14)\) of the Eisenstein series on \(\tG(\A)\) induced from the Borel subgroup and the genuine character which is \(|a|_\A^{s_1}|b|_\A^{s_2}|c|_\A^{s_3}\delta^{1/2}\), with \(\delta\) the modular character of the Borel subgroup, on the standard lifts of the central elements \(t(a,b,c)\), \(a,b,c\in I^4\) \cite[\S3.1]{FG}. We use the following facts from \cite[\S3.1]{FG}; they are proved there as in \cite{KP}.
\begin{itemize}
\item[\((\Theta1)\)] As a representation of \(\tG(\A_f)\), \(\Theta_G\) is a multiple of an irreducible representation \(\Theta_f=\bigotimes'_{w<\infty}\Theta_w\); thus \(\Theta_G=\Theta_\infty\otimes\Theta_f\), where the archimedean group and its enveloping algebra act on the first factor. Each \(\Theta_w\) is irreducible and admissible. For odd \(w\) it is the image of the long intertwiner \(I(\chi_\Theta)\to I({}^{w_{\rm long}}\chi_\Theta)\) between normalized unramified principal series (see the proof of Lemma~\ref{lem:jacquet}), where \(w_{\rm long}\) is the longest Weyl element and \(\chi_\Theta\) is the unramified genuine character whose value on the standard lift of \(t(a,b,c)\), with \(a,b,c\in F_w^{\times4}\), is \(|a|_w^{3/4}|b|_w^{2/4}|c|_w^{1/4}\). The space fixed by \(\kappa^*(G(\OO_w))\) is a line spanned by \(\theta^\circ_w\).
\item[\((\Theta2)\)] \(\Theta_G\) is stable under the enveloping algebra of the Lie algebra of \(G(F\otimes\mathbb R)\).
\end{itemize}
The second statement holds because a derivative of a translate of a residue is a translate of the residue of a differentiated section.

\subsection{The descent}
For \(\theta\in\Theta_G\) the \emph{descent} is the function on \(\tH(\A)\)
\[f_\theta(g)=\int_{[U_R]}\theta(ug)\,\psi_R(u)\,du .\]
For a continuous function \(\phi\) on \(H(F)\backslash\tH(\A)\) and \(a\in F^\times\) put
\[L_\phi(g)=\int_{[N]}\phi(ng)\,dn,\qquad C_a(\phi)=|a|_f^{-1}\int_{[N]}\phi(n\,m(a)_f)\,\psi_N(n)\,dn,\]
where \(\psi_N(l(r_1,r_2))=\psi\bigl(r_1-\tfrac12r_2\bigr)\).
By \eqref{eq:iota}, \(\psi_N(\iota(n(x),n(y)))=\psi(x+y)\). On \(\Theta_G\) let
\[\ell(\theta)=\int_{[U]}\theta(u)\,\psi_U(u)\,du,\qquad\psi_U(u)=\psi(u_{1,2}+u_{2,3}),\]
so that \(\ell(\rho(u)\theta)=\psi_U(u)^{-1}\ell(\theta)\) for \(u\in U(\A)\). Finally put
\[z(r_1,r_2)=I_7+r_1e'_{5,2}+r_2e'_{4,3}-\tfrac12r_2^2e_{5,3},\qquad y(x)=I_7+x\,e'_{5,1}.\]

\begin{theorem}[Friedberg and Ginzburg]\label{thm:FG}
\begin{itemize}
\item[\textup{(a)}] For every \(\theta\in\Theta_G\) the function \(f_\theta\) is smooth, genuine, left-invariant under \(H(F)\) and square-integrable on \(H(F)\backslash\tH(\A)\). For \(g\in\tH(\A)\), \(\rho(g)f_\theta=f_{\rho(g)\theta}\).
\item[\textup{(b)}] For \(A,B\in I\) and \(g\in\tH(\A)\),
\(L_{f_\theta}\bigl(\hs(t(A^4,B^4))\,g\bigr)=|A|_\A^{3}\,L_{f_\theta}(g)\). There is \(\theta\) with \(L_{f_\theta}\ne0\).
\item[\textup{(c)}] There is an element \(w_*\in G(F)\), lying in \(G(\OO_w)\) for all odd \(w\) and satisfying \(w_*\,m(a)\,w_*^{-1}=t(a,1,1)\), such that for all \(\theta\in\Theta_G\)
\[\int_{[N]}f_\theta(n)\psi_N(n)\,dn=\int_{\A^3}\ell\bigl(\rho(z(r_1,r_2)\,y(x))\,\rho(w_*)\theta\bigr)\,\psi(r_1)\,dr_1\,dr_2\,dx,\]
the integral being absolutely convergent.
\item[\textup{(d)}] There are a modulus \(\fm_{\mathrm{ref}}\) and a vector \(\theta_{\mathrm{ref}}\in\Theta_G\), fixed by \(\kappa^*(G(\OO_w))\) for all finite \(w\nmid\fm_{\mathrm{ref}}\), such that \(C_1(f_{\theta_{\mathrm{ref}}})\ne0\) and
\[C_a(f_{\theta_{\mathrm{ref}}})=M(a)\,C_1(f_{\theta_{\mathrm{ref}}})\qquad(a\in\cA(\fm_{\mathrm{ref}})).\]
\item[\textup{(e)}] For \(\theta\in\Theta_G\) put \(\theta^V(g)=\int_{[V]}\theta(vg)\,dv\). For every archimedean idele \(c\) there is \(\omega(c)\in\C^\times\) with \(\theta^V(D(c)g)=\omega(c)\theta^V(g)\) for all \(\theta\in\Theta_G\) and all \(g\) in the inverse image of \(M(\A)\). Consequently \(\ell(\rho(D(c))\theta)=\omega(c)\,\ell(\theta)\).
\end{itemize}
\end{theorem}

\begin{proof}[References and comments]
(a) is \cite[(24) and Proposition~4]{FG}; the equivariance is clear from the definition, since \(H\) normalizes \(U_R\) and fixes \(\psi_R\).

(b) In the proof of \cite[Proposition~4]{FG} it is shown that \(\int_{[N]}f_\theta(n\,t)\,dn=|ab|^{3/4}\int_{[N]}f_\theta(n)\,dn\) for \(t=t(ab,b)\) whose standard lift lies in a fixed maximal abelian subgroup of the inverse image of the torus; this subgroup contains the center. Applied to the right translates of \(f_\theta\), which are again descents by (a), this gives (b). In that proof the exponent \(|a|^{9/8}\) printed in \cite[Proposition~2(ii)]{FG} must be read as \(|a|^{11/4}=\delta_Q^{1-s_0}(t(a,a,1))\) with \(s_0=21/32\), in accordance with the remark following that proposition; with this value the argument gives the exponent \(|ab|^{3/4}\) as stated there.

We give the nonvanishing argument. In the standard \(B_3\) coordinates write \(U_\beta\) for the group of the root \(\beta\). The two root exchanges in \cite[\S4.2.1, (25)--(27)]{FG}, in the successive Weyl coordinates used there, have the following pairings:
\[
\begin{array}{c|c|c|c}
 X&Y&\text{root carrying the character on }[X,Y]&
              \text{higher commutator root}\\ \hline
 e_1-e_2&e_2&e_1&e_1+e_2\\
 e_2-e_3&e_3&e_2&e_2+e_3 .
\end{array}
\]
In each row the third root has a nonzero coefficient and the fourth has coefficient zero. The commutator thus pairs the parameters by \((x,y)\mapsto\psi(bxy)\), \(b\in F^\times\). Fourier expansion on \(F\backslash\A\) identifies the coefficient for either polarization with the integral of right translates of the other over the complementary adelic root group. Applying this identity in both directions shows equivalence of identical vanishing on the source. Between the exchanges, and after the second one, the expansions in \cite[\S4.2.1]{FG} have only their constant term, since the other coefficients have orbit \((5,1,1)\) and vanish by \cite[Proposition~3]{FG}. Rational Weyl conjugation preserves identical vanishing. Consequently \(L_{f_\theta}\) vanishes for every \(\theta\) precisely when the maximal-unipotent coefficient with character \(u\mapsto\psi(u_{34})\) vanishes for every \(\theta\).

To see that the latter coefficient is nonzero, take the standard parabolic whose Levi retains only the short simple root \(\alpha=e_3\), and write \(V_\alpha\) for its radical. The Borel residue defining \(\Theta_G\) has nonzero Borel constant term: its long intertwiner has nonzero residue on suitable sections by the constant-term calculation in \cite[\S3.1]{FG}. By transitivity, \(\theta^{V_\alpha}\) is nonzero for some \(\theta\). The rational diagonal torus scales \(u_{34}\) by all of \(F^\times\). If the indicated coefficient vanished identically, all nonconstant Fourier coefficients of \(x\mapsto\theta^{V_\alpha}(x_\alpha(x)g)\) would vanish for every \(g\) and every \(\theta\). Fourier inversion makes \(\theta^{V_\alpha}\) left invariant under \(U_\alpha(\A)\). The rational Weyl element of the Levi then gives left invariance under \(U_{-\alpha}(\A)\) as well. At an odd place the two lifted root groups generate the Steinberg elements for \(\alpha^\vee=2e_3\). Their multiplication law contains the symbol \((x,y)_8^{-4}=(x,y)_2\), since the ambient quadratic form is \(-\sum_i y_i^2\) on cocharacters (equivalently restrict the cocycle of \S\ref{ss:orth} to this coroot). Some such symbol is \(-1\). Invariance would therefore make \(\theta^{V_\alpha}\) invariant under the central element \(-1\), contrary to its genuineness and nonvanishing.

(c) We use the root exchanges of \cite[\S\S2.2, 4.2.2]{FG} with the following correction to the change of coordinates between (28) and (29) on p.~1935. Recall that $J_n$ is the antidiagonal identity matrix. After the first exchange the character on the block $X$ in rows $1,2$ and columns $3,4,5$ is $\psi(\operatorname{tr}(XP))$. The required character is $\psi(\operatorname{tr}(XP_0))$, where
\[
 P=\begin{pmatrix}0&1\\1&0\\0&-1/2\end{pmatrix},\qquad
 P_0=\begin{pmatrix}1&0\\0&0\\0&1\end{pmatrix}.
\]
Conjugation by $\diag(L,B,J_2L^{-t}J_2)$ sends $X$ to $LXB^{-1}$, so $BP=P_0L$. Taking Gram matrices gives $L^tJ_2L=\diag(1,-1)$. In the direction of conjugation used in \cite{FG}, the printed block $L=\left(\begin{smallmatrix}1&1/2\\1&-1/2\end{smallmatrix}\right)$ instead gives $\diag(2,-1/2)$.

Take $c=i/\sqrt2$, $a=1/(2c)$ and
\[
 L=\begin{pmatrix}a&a\\c&-c\end{pmatrix},\qquad
 B=\begin{pmatrix}a/2&a&-a\\-1/2&0&-1\\-c/2&c&c\end{pmatrix},\qquad
 M=\begin{pmatrix}0&2a\\c&0\end{pmatrix}.
\]
Direct multiplication gives $B^tJ_3B=J_3$, $\det B=1$, $BP=P_0L$ and $L=n(a/c)M n(-1)$. Let $W$ send the ordered standard basis to $(E_1,-E_5,E_2,-E_4,E_6,-E_3,E_7)$. It sends $e'_{13},e'_{25},e'_{12}$ to $e'_{12},e'_{23},-e'_{15}$, respectively. Thus the Levi character is $\psi_U(u)=\psi(u_{12}+u_{23})$. Translation absorbs $n(-1)$ in the integrated root group. Conjugating $I-(a/c)e'_{15}$ by $z(r,t)$ gives an upper unipotent with entries $(a/c)r$ and zero in positions $(1,2)$ and $(2,3)$. Moving it through $\ell$ yields $\psi(-(a/c)r)=\psi(r)$. The remaining change of vector is by the rational lift of
\begin{equation}\label{eq:corrected-w}
 w_*=W\diag(M,B,J_2M^{-t}J_2),\qquad w_*E_2=dE_1,\quad w_*E_6=d^{-1}E_7,\quad d=1/c=-i\sqrt2 .
\end{equation}
This matrix is integral at every odd place, conjugates $m(y)$ to $t(y,1,1)$, and carries the remaining integrated root group to the $e'_{51}$ group up to rational reparametrization. The changes of additive variables preserve adelic measure by the product formula. This gives the stated integral with outer character $\psi(r_1)$. Its absolute convergence follows from Lemma~\ref{lem:Lambda}.

The spinor norm of $w_*$ gives a check on the conjugation factor at square arguments. Put $\beta=i\sqrt2$. From \eqref{eq:corrected-w},
\[
 \det\!\left(\frac{I_7+w_*}{2}\right)
   =\frac{4-\beta}{256}
   =\beta\left(\frac{1-\beta}{16}\right)^2 .
\]
This determinant is nonzero, so Zassenhaus's formula \cite[p.~446]{Zas} gives $\sn(w_*)=\beta\bmod F^{\times2}$. For each odd $w$ and $x\in F_w^\times$ the quadratic twist by the spinor norm therefore has value
$(x,\sn(w_*))_{2,w}=(x,\beta^2)_{4,w}=(x,-2)_{4,w}$ at $w_*$. This agrees with the value at $x^2$ of the conjugation factor $\xi_w$ defined in the proof of (d) below, computed from the pinned lifts in \S\ref{odd:s4}.

(d) is \cite[Theorem~2(ii)]{FG}, as follows. That theorem concerns a factorizable vector, unramified outside a finite set \(S_{\rm ref}\supset\Lambda\cup S_\psi\) of finite places, and the finite part \(\tau_{\mathrm{fin}}\) of its normalized coefficient, with \(\tau_{\mathrm{fin}}(e)=1\); the indices are the finite ideles \((a,a,\dots)\) for products \(a\) of generators of prime ideals outside \(S_{\rm ref}\) which are sufficiently close to \(1\) at the places of \(S_{\rm ref}\). These generators may be chosen in \(\cA(\fm_{\mathrm{ref}})\) for a suitable modulus supported on \(S_{\rm ref}\), and the normalization \(|a|_f^{-1}\) in \(C_a\) is the one of \cite[Proposition~6]{FG}. By \cite[Lemmas~5 and~7]{FG} the Whittaker coefficient of the descent of \(\theta_\infty\otimes\theta_f\) is the product of an archimedean factor depending on \(\theta_\infty\) and of the finite part, and by \cite[Lemma~4]{FG} the archimedean factor is not identically zero. We take \(\theta_{\mathrm{ref}}=\theta_\infty\otimes\theta_f\) with the finite component of \cite[Theorem~2]{FG} and an archimedean component whose factor is not zero. One point of the proof in \cite[\S6]{FG} deserves a comment: the term with \(n=0\), \(m=1\) on p.~1946 contains the normalized quadratic Gauss sum \(q_w^{1/2}\int_{\OO_w^\times}(u,p)_{2,w}\psi_w(u/p)\,du\), which is taken to be \(1\). This is correct for ray generators \(p\): the sum is the local root number at \(w=(p)\) of the quadratic character \(\chi_p\), computed with \(\psi_w\) and the uniformizer \(p\), since \(\chi_p(p)=(p,p)_{2,w}=1\); the root numbers of \(\chi_p\) at all other places are \(1\), because \(\chi_p\) is trivial at the places dividing \(\fm_{\mathrm{ref}}\) and at the complex places and unramified elsewhere, where \(\psi\) has conductor \(\OO_w\); and the global root number of a quadratic character is \(1\).

For the matrix in \eqref{eq:corrected-w}, let $\xi_w(y)$ be the central factor comparing conjugation of $s_w(m(y))$ by the rational lift $\widetilde w_*$ of $w_*$ with $s_w(t(y,1,1))$. The diagonal cocycles agree on these two cocharacters, so $\xi_w$ is a character of order dividing eight. Its product over $w$ is one on $F^\times$ by rational splitting. Choose the reference modulus sufficiently deep that its ray generators are eighth powers at the exceptional finite places. At the good odd places away from $(p)$ the generator $p$ is a unit and the compact splitting gives $\xi_w(p)=1$. The complex factors are trivial. Hence $\xi_{(p)}(p)=1$ for each individual ray generator. For a general prime generator the calculation retains the local conjugation factor. In the pinned section its value at $x^2$ is $(x,-2)_{4,w}$, as computed in \S\ref{odd:s4}.

The choice of generator in \cite[Theorem~2]{FG} does not affect the assertion here. Choose the modulus to impose the finite level of the reference vector. Two generators of the same prime ideal, both congruent to \(1\) modulo \(\fm_{\rm ref}\), differ by a unit \(\epsilon\equiv1\bmod\fm_{\rm ref}\). The lift \(m(\epsilon)_f\) fixes the vector, and \(m(a\epsilon)_f=m(a)_f m(\epsilon)_f\) by rational splitting and triviality of the archimedean cocycles. For each ray generator \(p\), the product formula gives \((\epsilon/p)_4=1\), since the local Hilbert symbols of \(\epsilon,p\) away from \((p)\) are trivial. Substitution in the prime Gauss sum and \eqref{eq:gauss-product} show that \(M(a)\) is also unchanged.

(e) By \cite[Proposition~2(i)]{FG} and its proof, the restriction of \(\theta^V\) to the inverse image of \(M(\A)\) lies in the space \(|\det|\cdot\Theta_M\), where \(\Theta_M\) is spanned by the residues of the Eisenstein series on the cover of \(M(\A)\) induced from the Borel subgroup and a fixed genuine character \(\mu\) of the center of the torus. The lift of \(D(c)\) is central in the inverse image of \(M(\A)\) and lies in the center of the torus, so it acts on these Eisenstein series, hence on \(\Theta_M\), by the scalar \(\mu(D(c))\). For the last assertion write \(\ell(\theta)=\int_{[N_3]}\theta^V(n)\psi_U(n)\,dn\), which is legitimate because \(\psi_U\) is trivial on \(V\), and note that \(D(c)\) commutes with \(N_3(\A)\).
\end{proof}

\section{Dependence of the descent coefficients on the theta vector}\label{sec:sources}
Friedberg and Ginzburg's calculation gives
\(C_a(f_{\theta_{\mathrm{ref}}})=M(a)C_1(f_{\theta_{\mathrm{ref}}})\)
for a reference vector in \(\Theta_G\). We keep the residual
representation \(\Theta_G\) fixed and vary the vector \(\theta\) to which
we apply the descent. Proposition~\ref{prop:sources} shows that the same
multiplier \(M(a)\) works for every such vector of a given finite level,
provided \(a\in\cA(\fm)\) for a modulus chosen for that level and the
ramified places. We compare the two coefficient functionals directly, so
the identity also applies when \(C_1(f_\theta)=0\).

\subsection{Twisted coinvariants}
For a finite place \(w\) let \(\Theta_w(U,\psi)\) be the span of the vectors \(\rho(u)\vartheta-\psi_{U,w}(u)^{-1}\vartheta\) with \(u\in U(F_w)\), \(\vartheta\in\Theta_w\), and
\[J_w=\Theta_w/\Theta_w(U,\psi),\qquad\vartheta\mapsto[\vartheta].\]
Since \(D(x)\) centralizes \(N_3\), normalizes \(V\), and \(\psi_U\) is trivial on \(V\), the operators \(\rho(\tilde D(x))\), \(\tilde D(x)=s(D(x))\), act on \(J_w\).

\begin{lemma}\label{lem:central}
For every finite place \(w\) there is an open subgroup \(U_w\subset\OO_w^\times\) such that \(\rho(\tilde D(u))\) acts trivially on \(J_w\) for all \(u\in U_w\).
\end{lemma}
\begin{proof}
The space \(J_w\) is a quotient of the Jacquet module \(J_V(\Theta_w)\) of \(\Theta_w\) along \(V\), a smooth representation of the inverse image \(\tM_w\) of \(M(F_w)\). It is finitely generated: \(\Theta_w\) is generated by one vector \(\vartheta\), \(G(F_w)=P(F_w)\,C\) for a compact set \(C\), and the translates of \(\vartheta\) by the lifts of the elements of \(C\) span a finite-dimensional space, whose image generates \(J_V(\Theta_w)\) under \(\tM_w\). For \(u\in F_w^{\times4}\) the element \(\tilde D(u)\) is central in \(\tM_w\): it commutes with the lifts of the torus by Lemma~\ref{lem:spin}(a), and with the canonical lifts of the root subgroups of \(M\), which it centralizes; these generate \(\tM_w\). A central element which fixes a finite set of generators acts trivially, and each generator is fixed by \(\tilde D(u)\) for \(u\) in an open subgroup.
\end{proof}

\begin{lemma}\label{lem:jacquet}
Let \(w\) be an odd place.
\begin{itemize}
\item[\textup{(a)}] The normalized Jacquet module of \(\Theta_w\) along the Borel subgroup is the irreducible representation of the inverse image of \(T_G(F_w)\) with central character \({}^{w_{\rm long}}\chi_\Theta\).
\item[\textup{(b)}] The Jacquet module \(J_V(\Theta_w)\) is an irreducible representation of \(\tM_w\). Up to a twist by a positive character of \(M(F_w)\) it is the theta representation \(\Theta(\tM_w,\mu)\), in the sense of \cite{Ga}, attached to an unramified exceptional character \(\mu\).
\item[\textup{(c)}] \(\dim J_w=4\).
\end{itemize}
\end{lemma}
\begin{proof}
For a genuine character \(\chi\) of the center of the inverse image of the torus let \(i(\chi)\) be the irreducible representation with this central character and \(I(\chi)\) the normalized principal series. The Jacquet module of \(I(\chi)\) along the Borel subgroup is glued from the \(i({}^u\chi)\), \(u\) in the Weyl group \(W\) \cite[2.12]{BZ}; the proofs of \cite{BZ} apply to covering groups, see \cite{BJ}. For \(\chi=\chi_\Theta\) the characters \({}^u\chi\) are pairwise distinct.

(a) Let \(\alpha\) be a simple root and \(T_\alpha(\chi)\colon I(\chi)\to I({}^{s_\alpha}\chi)\) the intertwining operator. For unramified \(\chi\) one has \(T_\alpha({}^{s_\alpha}\chi)\circ T_\alpha(\chi)=c_\alpha(\chi)c_\alpha({}^{s_\alpha}\chi)\) with \(c_\alpha(\chi)=(1-q_w^{-1}\chi_\alpha)/(1-\chi_\alpha)\), where \(\chi_\alpha\) is the value of \(\chi\) at the element \(\hh_\alpha(\varpi^{n_\alpha})\) of the coroot of \(\alpha\), with \(n_\alpha=4\) for the two long simple roots and \(n_\alpha=2\) for the short one \cite[\S I.2]{KP}, \cite{Mc}, \cite[\S3]{Ga}. These are the local factors of the quotient of zeta functions in \cite[\S3.1]{FG}: for the character \(|a|^{s_1}|b|^{s_2}|c|^{s_3}\) the three numbers \(\chi_\alpha\) are \(q_w^{-4(s_1-s_2)}\), \(q_w^{-4(s_2-s_3)}\) and \(q_w^{-4s_3}\). For \(\chi=\chi_\Theta\) they are all equal to \(q_w^{-1}\); this is the condition that \(\chi_\Theta\) be exceptional \cite[p.~1927]{FG}. Hence \(c_\alpha({}^{s_\alpha}\chi)=0\) and the composite vanishes. Both operators are nonzero, and in the Levi subgroup \(M_\alpha\) of semisimple rank one the principal series have length at most two, their Jacquet modules being of length two. So in \(M_\alpha\) the image of the operator corresponding to \(T_\alpha(\chi)\) is an irreducible proper subrepresentation \(\tau_\alpha\) of the principal series attached to \({}^{s_\alpha}\chi\); by Frobenius reciprocity its Jacquet module is \(i({}^{s_\alpha}\chi)\). By exactness of induction, \(T_\alpha(\chi)I(\chi)\) is induced from \(\tau_\alpha\). By the geometric lemma its Jacquet module along the Borel subgroup is glued from the \(i({}^{u s_\alpha}\chi)\) with \(u\alpha>0\), that is, from the \(i({}^v\chi)\) with \(v\alpha<0\). Now \(\Theta_w\) is the image of the operator attached to the longest element \(w_{\rm long}\), which factors through \(T_\alpha(\chi)\) for every simple \(\alpha\). So the Jacquet module of \(\Theta_w\) is glued from \(i({}^v\chi)\) with \(v\alpha<0\) for all simple \(\alpha\), that is, \(v=w_{\rm long}\); and it is not zero by Frobenius reciprocity, since \(\Theta_w\subset I({}^{w_{\rm long}}\chi)\). The exponent of \({}^{w_{\rm long}}\chi\) is the negative of the exponent of \(\chi\); Weyl conjugation preserves its genuine central action.

(b) Let \(\tau\) be the normalized Jacquet module of \(\Theta_w\) along \(P\). By transitivity and (a) its Jacquet module along the Borel subgroup of \(M\) is irreducible. Every irreducible subquotient of \(\tau\) is a subquotient of the Jacquet module of a principal series, hence of a principal series of \(\tM_w\), and has a nonzero Jacquet module along the Borel subgroup \cite[\S2]{BZ}. By exactness \(\tau\) is irreducible, and by Frobenius reciprocity it is a subrepresentation of the principal series \(I_M({}^{w_{\rm long}}\chi_\Theta)\) of \(\tM_w\). Let \(w_M\) be the longest element of the Weyl group of \(M\) and \(\mu={}^{w_M}({}^{w_{\rm long}}\chi_\Theta)\). Then \(\mu\) is unramified and exceptional for \(\tM_w\), that is, \(\mu_\alpha=q_w^{-1}\) for the two simple roots of \(M\). The theta representation \(\Theta(\tM_w,\mu)\) is the image of \(I_M(\mu)\to I_M({}^{w_M}\mu)=I_M({}^{w_{\rm long}}\chi_\Theta)\), and by the argument of (a) its Jacquet module is \(i({}^{w_{\rm long}}\chi_\Theta)\). Since this exponent occurs once in the Jacquet module of \(I_M({}^{w_{\rm long}}\chi_\Theta)\), that principal series has only one irreducible subrepresentation, and \(\tau=\Theta(\tM_w,\mu)\).

(c) Since \(\psi_U\) is trivial on \(V\) and generic on \(N_3\), \(J_w\) is the space of twisted coinvariants of \(J_V(\Theta_w)\) for \(N_3\) and a generic character; its dimension is that of the space of Whittaker functionals of \(\Theta(\tM_w,\mu)\). The cover \(\tM_w\) is the restriction to \(\GL_3(F_w)\) of the eightfold cover of \(\SL_7(F_w)\), a cover of Brylinski--Deligne type with quadratic form \(Q(y)=-(y_1^2+y_2^2+y_3^2)\) on the cocharacter lattice \(Y=\Z^3\) and \(n=8\); see \cite[p.~1924]{FG} and Lemma~\ref{lem:spin}(a). In the notation of \cite{Ga}, \(Y_{Q,n}=4\Z^3\), \(Y^{sc}_{Q,n}=\{4y:y_1+y_2+y_3=0\}\), and the Weyl group \(S_3\) acts by \(u[y]=u(y-\rho)+\rho\) with \(\rho=(1,0,-1)\). For \(u\ne1\) the difference \(u[y]-y\) has coordinate sum zero, so it lies in \(Y_{Q,n}\) exactly when it lies in \(Y^{sc}_{Q,n}\), and this happens for some \(u\ne1\) exactly when two coordinates of \(y-\rho\) are congruent modulo \(4\). Hence the lower and the upper bound of \cite[Theorem~3.14]{Ga} for the dimension of the space of Whittaker functionals both equal the number of orbits of \(S_3\) on the triples of distinct residues modulo \(4\), which is \(4\).
\end{proof}

\subsection{Stabilization of the local integrals}
Put \(u_1(t)=I_7+te'_{1,6}\), \(u_2(t)=I_7+te'_{1,5}\) and \(u_3(t)=I_7+te'_{2,4}-\frac12t^2e_{2,6}\); these are elements of \(U\). A computation with \(7\times7\) matrices gives, for \(z=z(r_1,r_2)\):
\begin{equation}\label{eq:exchange}
\begin{aligned}
&z\,y(x)\,u_1(t)\,y(x)^{-1}z^{-1}\in U,&&\psi_U=\psi(-xt);\\
&z\,u_2(t)\,z^{-1}\in U,&&\psi_U=\psi(-r_1t);\\
&z(0,r_2)\,u_3(t)\,z(0,r_2)^{-1}\in U,&&\psi_U=\psi(-r_2t).
\end{aligned}
\end{equation}
Moreover \(z(r_1,r_2)=z(0,r_2)\,z(r_1,0)\).

\begin{lemma}\label{lem:stab}
Let \(w\) be a finite place and \(\vartheta\in\Theta_w\).
\begin{itemize}
\item[\textup{(a)}] The map \((r_1,r_2,x)\mapsto[\rho(z(r_1,r_2)y(x))\vartheta]\) from \(F_w^3\) to \(J_w\) is locally constant with compact support. For a compact open set \(C\) containing the support put
\[I_w\vartheta=\int_C\psi_w(r_1)\,\rho(z(r_1,r_2)\,y(x))\vartheta\ dr_1\,dr_2\,dx\in\Theta_w;\]
its class in \(J_w\) does not depend on \(C\).
\item[\textup{(b)}] If \(w\) is odd, \(w\notin S_\psi\) and \(\vartheta=\theta^\circ_w\), the support is contained in \(\OO_w^3\) and \([I_w\theta^\circ_w]=[\theta^\circ_w]\).
\end{itemize}
\end{lemma}
\begin{proof}
(a) Local constancy holds because \(\vartheta\) is a smooth vector. Let \(\vartheta\) be fixed by \(u_1(t)\) for \(t\) in a lattice \(\fp^m\). By the first line of \eqref{eq:exchange}, \(\rho(zy(x))\vartheta=\rho(zy(x)u_1(t))\vartheta=\rho(u')\rho(zy(x))\vartheta\) with \(u'\in U(F_w)\) and \(\psi_U(u')=\psi_w(-xt)\), so \((1-\psi_w(xt))[\rho(zy(x))\vartheta]=0\). Hence the class vanishes unless \(\psi_w(xt)=1\) for all \(t\in\fp^m\), which confines \(x\) to a compact set. On this set \(\rho(y(x))\vartheta\) takes finitely many values. Applying the same argument to these vectors with \(u_2\) and the second line of \eqref{eq:exchange} confines \(r_1\) to a compact set; then \(\rho(z(r_1,0)y(x))\vartheta\) takes finitely many values, and \(u_3\) with the third line confines \(r_2\). (b) The vector \(\theta^\circ_w\) is fixed by the canonical lifts of the integral unipotent elements. Since \(\psi_w\) has conductor \(\OO_w\), the three steps give \(x\in\OO_w\), then \(r_1\in\OO_w\), then \(r_2\in\OO_w\), and on \(\OO_w^3\) the integrand is \(\theta^\circ_w\).
\end{proof}
In forming restricted tensor products we take \(C=\OO_w^3\) at the good spherical places and give \(\OO_w\) volume one. Then \(I_w\theta_w^\circ=\theta_w^\circ\) already in \(\Theta_w\).

By \((\Theta1)\) a vector of \(\Theta_G\) is a finite sum of vectors \(\theta_\infty\otimes\theta_f\) with \(\theta_f=\bigotimes_w\theta_w\) a pure tensor in \(\Theta_f\). For such a vector put
\begin{align*}
\Lambda(\theta)&=\int_{\A^3}\ell\bigl(\rho(z(r_1,r_2)y(x))\theta\bigr)\,\psi(r_1)\,dr_1\,dr_2\,dx,\\
\Lambda^\infty(\theta)&=\int_{(F\otimes\mathbb R)^3}\ell\bigl(\rho(z(r_1,r_2)y(x))\theta\bigr)\,\psi_\infty(r_1)\,dr_1\,dr_2\,dx,
\end{align*}
the second integral being over the archimedean components only. The unfolded expression for \(\int_{[N]}f_\theta\psi_N\) in Theorem~\ref{thm:FG}(c) is \(\Lambda(\rho(w_*)\theta)\).

\begin{lemma}\label{lem:Lambda}
Both \(\Lambda(\theta)\) and \(\Lambda^\infty(\theta)\) converge absolutely for all \(\theta\in\Theta_G\). For every finite place \(w\), \(\Lambda^\infty\) vanishes on \(\Theta_\infty\otimes\Theta_w(U,\psi)\otimes\bigotimes_{w'\ne w}\Theta_{w'}\); that is, as a function of the component at \(w\) it factors through \(J_w\). For a pure tensor,
\[\Lambda\Bigl(\theta_\infty\otimes\bigotimes_w\theta_w\Bigr)=\Lambda^\infty\Bigl(\theta_\infty\otimes\bigotimes_wI_w\theta_w\Bigr).\]
\end{lemma}
\begin{proof}
Write \(h=z(0,r_2)z(r_1,0)y(x)\) and \(b_\eta(r_1,r_2,x)=\ell(\rho(h)\eta)\), initially with all three variables archimedean. At a complex place \(w\) write \(\psi_w(t)=\exp(i\lambda_w(t))\) with \(\lambda_w\) a nonzero real linear form. Put
\[
  (t_1,t_2,t_3)=(x,r_1,r_2),\qquad
  (s_1,s_2,s_3)=(1,y(x),z(r_1,0)y(x)).
\]
For \(e=1,i\) let \(X_{j,w}(e)\) be the tangent vector to \(u_j(be)\) at \(b=0\), with \(b\) real. Insert \(u_j(be)\) just before \(s_j\) in \(h\). Moving it to the left by \eqref{eq:exchange} and using the \(\psi_U^{-1}\)-equivariance of \(\ell\), or moving it to the right past \(s_j\) and differentiating, gives
\[
 i\lambda_w(t_{j,w}e)b_\eta
     =b_{\,d\rho(\operatorname{Ad}(s_{j,w}^{-1})X_{j,w}(e))\eta}.
\]
The two linear forms in \(t_{j,w}\) obtained from \(e=1,i\) span the real dual of \(\C\). The coefficients of the differentiated vector on the right, in a fixed real Lie algebra basis, are polynomial in \(r_1,x\) for \(j=3\), in \(x\) for \(j=2\), and constant for \(j=1\). To multiply \(b_\eta\) by a coordinate monomial, eliminate first all coordinates of \(r_2\), then those of \(r_1\), and finally those of \(x\). The result is a finite sum of \(b_{d\rho(D)\eta}\) with fixed enveloping algebra elements \(D\).

Here the growth estimate is taken on the source group \(G\). We give the detail which makes its exponent independent of \(D\). As in the definition by residues, start with a right \(K_\infty\)-finite section. Its residue \(\eta_0\) has moderate growth and is finite under the infinitesimal center (by the infinitesimal character of the inducing family at the pole). For a Cartan decomposition of the real archimedean Lie algebra, let \(\Omega_G,\Omega_K\) be the corresponding Casimirs, with signs chosen so that \(\Omega_G-2\Omega_K\) is elliptic. The two operators commute and their joint span on \(\eta_0\) is finite dimensional by central finiteness and \(K_\infty\)-finiteness. A fixed polynomial in this elliptic operator annihilates \(\eta_0\). Applied on a fixed archimedean identity neighborhood \(B\) with compact closure, interior elliptic estimates for \(b\mapsto\eta_0(gb)\) bound \(|d\rho(D)\eta_0(g)|\) by \(C_D\sup_{b\in B}|\eta_0(gb)|\). The height on \(G(\A)\) is submultiplicative, so one moderate-growth exponent works for every \(D\). This remains true for finite sums of right translates, by conjugating \(D\) past each fixed translation. These vectors span \(\Theta_G\) with the convention on sections of \S\ref{ss:thetaL}.

Choose compact representatives for \([U]\) in the definition of \(\ell\). The entries of \(h\) and \(h^{-1}\) are polynomials in the archimedean variables. Hence for some \(L\) depending on \(\eta\), every \(b_{d\rho(D)\eta}\) is bounded by \(C_{D,\eta}(1+\|(r_1,r_2,x)\|)^L\). Multiplying \(b_\eta\) by \((1+\|(r_1,r_2,x)\|^2)^m\) and applying the preceding monomial calculation gives the same exponent for every \(m\). Thus \(b_\eta\) decays faster than any inverse power, and \(\Lambda^\infty\) converges absolutely.

At finite places Lemma~\ref{lem:stab} confines the integrand of \(\Lambda\) to a compact product, with factor \(\OO_w^3\) at almost every \(w\). On those factors the integral unipotents fix the spherical vector. At the remaining places the compact set yields only finitely many translates of each fixed smooth vector. The archimedean bound is therefore uniform over this product, proving absolute convergence of \(\Lambda\). Fubini and Lemma~\ref{lem:stab} now give the displayed identity. Finally, for \(u\in U(F_w)\) the operator \(\rho(u)\) commutes with every archimedean translation and acts on \(\ell\) by \(\psi_U(u)^{-1}\). Integrating gives the asserted factorization of \(\Lambda^\infty\).
\end{proof}

\begin{lemma}\label{lem:coinv}
Let \(w\) be an odd place not dividing \(\fm_{\mathrm{ref}}\) and \(\varpi\) a uniformizer. The classes \(j_k=[\rho(\tilde D(\varpi^k))\theta^\circ_w]\), \(k=0,1,2,3\), form a basis of \(J_w\).
\end{lemma}
\begin{proof}
For \(u\in\OO_w^\times\) the element \(\tilde D(u)\) lies in \(\kappa^*(G(\OO_w))\) by (K3) and fixes \(\theta^\circ_w\). By Lemma~\ref{lem:spin}(a) the commutator of \(\tilde D(u)\) and \(\tilde D(\varpi^k)\) is \((u,\varpi^{3k})_{4,w}^{-1}=(u,\varpi)_{4,w}^{k}\). Hence \(\rho(\tilde D(u))j_k=(u,\varpi)_{4,w}^{k}\,j_k\). The character \(u\mapsto(u,\varpi)_{4,w}\) of \(\OO_w^\times\) has order four, so \(j_0,\dots,j_3\) are eigenvectors for four distinct characters. They are not zero: \(j_k\) is the image of \(j_0\) under an invertible operator, and \(j_0\ne0\) because, by Theorem~\ref{thm:FG}(c),(d), Lemma~\ref{lem:Lambda} and Lemma~\ref{lem:stab}(b), the nonzero number \(C_1(f_{\theta_{\mathrm{ref}}})\) is the value of a functional on \(\Theta_w\) which factors through \(J_w\), at a multiple of \(\theta^\circ_w\); here we use that \(w_*\in G(\OO_w)\). So the \(j_k\) are linearly independent, and \(\dim J_w=4\) by Lemma~\ref{lem:jacquet}(c).
\end{proof}

\subsection{The comparison}
Let \(S_0\) be a finite set of finite places containing the places that divide \(\fm_{\mathrm{ref}}\), and for each \(w\in S_0\) let \(U'_w\subset\OO_w^{\times8}\) be an open subgroup of \(\OO_w^\times\). By Lemma~\ref{lem:spin}(a), \(x\mapsto s(m(x))\) is a homomorphism on \(U'_w\). Let \(\Theta_G(S_0,U')\) be the space of \(\theta\in\Theta_G\) which are fixed by \(\kappa^*(G(\OO_w))\) for all finite \(w\notin S_0\) and by \(s(m(x))\) for all \(x\in U'_w\), \(w\in S_0\).

\begin{proposition}\label{prop:sources}
There is a modulus \(\fm=\fm(S_0,U')\) such that
\[C_a(f_\theta)=M(a)\,C_1(f_\theta)\qquad\text{for all }\theta\in\Theta_G(S_0,U')\text{ and all }a\in\cA(\fm).\]
\end{proposition}
\begin{proof}
Shrinking the groups \(U'_w\) we may assume that \(\theta_{\mathrm{ref}}\in\Theta_G(S_0,U')\). Let \(\fm\) be a modulus divisible by \(\fm_{\mathrm{ref}}\) and by the primes of \(S_0\) with \(1+\fm\OO_w\subset U'_w\cap U_w\) for \(w\in S_0\), where \(U_w\) is the group of Lemma~\ref{lem:central}. Let \(a=p_1\cdots p_r\in\cA(\fm)\) and \(v_i=(p_i)\); these places are odd and outside \(S_0\). We show that
\begin{equation}\label{eq:kappa}
C_a(f_\theta)=m_{\mathrm{desc}}(a)\,C_1(f_\theta)\qquad(\theta\in\Theta_G(S_0,U'))
\end{equation}
with a number \(m_{\mathrm{desc}}(a)\) that does not depend on \(\theta\). Applied to \(\theta_{\mathrm{ref}}\), for which \(C_1\ne0\), this gives \(m_{\mathrm{desc}}(a)=M(a)\) by Theorem~\ref{thm:FG}(d).

By linearity, and after averaging over the compact groups \(s(m(U'_w))\), we may assume that \(\theta=\theta_\infty\otimes\bigotimes_w\theta_w\) is a pure tensor with \(\theta_w=\theta^\circ_w\) for \(w\notin S_0\) and \(\theta_w\) fixed by \(s(m(U'_w))\) for \(w\in S_0\). In what follows a \emph{constant} is a nonzero complex number which depends only on \(a\), on the places \(v_i\) and on the integers \(k_i\) introduced below, and not on \(\theta\).

By Theorem~\ref{thm:FG}(a),(c), \(C_a(f_\theta)=|a|_f^{-1}\Lambda(\rho(w_*)\rho(m(a)_f)\theta)\). The component of \(m(a)_f\) at \(w\in S_0\) is \(s(m(a))\) with \(a\in U'_w\); at a finite place \(w\notin S_0\cup\{v_i\}\) it lies in \(\kappa^*(G(\OO_w))\); at \(v_i\) it is a constant times \(s(m(p_i))s(m(a/p_i))\), and \(a/p_i\) is a unit. So \(\rho(m(a)_f)\theta\) is a constant times the tensor which has the component \(\rho(s(m(p_i)))\theta^\circ\) at each \(v_i\) and the components of \(\theta\) elsewhere. The element \(w_*\) acts componentwise, by a constant on \(\theta^\circ_w\) for odd \(w\notin S_0\), and it conjugates \(s(m(p_i))\) to a constant times \(s(t(p_i,1,1))\). Write \(\theta'_w\) for the component of \(\rho(w_*)\theta\) at a place \(w\ne v_i\). By Lemma~\ref{lem:Lambda},
\[C_a(f_\theta)=\text{const}\cdot\Lambda^\infty\Bigl(\theta'_\infty\otimes\bigotimes_{w\ne v_i}I_w\theta'_w\otimes\bigotimes_iI_{v_i}\rho(s(t(p_i,1,1)))\theta^\circ_{v_i}\Bigr),\]
and the same formula with \(a=1\) reads \(C_1(f_\theta)=\text{const}\cdot\Lambda^\infty(\Xi_0)\), where \(\Xi_0=\theta'_\infty\otimes\bigotimes_{w\ne v_i}I_w\theta'_w\otimes\bigotimes_i\theta^\circ_{v_i}\), by Lemma~\ref{lem:stab}(b).

By Lemma~\ref{lem:coinv}, with the uniformizer \(p_i\) at \(v_i\), there are numbers \(c_{i,k}\), depending only on \(v_i\) and \(p_i\), with \([I_{v_i}\rho(s(t(p_i,1,1)))\theta^\circ_{v_i}]=\sum_{k=0}^3c_{i,k}[\rho(\tilde D(p_i^k))\theta^\circ_{v_i}]\). Since \(\Lambda^\infty\) factors through the coinvariants at the places \(v_i\),
\[C_a(f_\theta)=\text{const}\cdot\sum_{k\in\{0,1,2,3\}^r}\prod_ic_{i,k_i}\ \Lambda^\infty(\Xi_k),\qquad\Xi_k=\theta'_\infty\otimes\bigotimes_{w\ne v_i}I_w\theta'_w\otimes\bigotimes_i\rho(\tilde D(p_i^{k_i}))\theta^\circ_{v_i}.\]
It remains to show that \(\Lambda^\infty(\Xi_k)\) is a constant times \(\Lambda^\infty(\Xi_0)\). Put \(c=\prod_ip_i^{k_i}\in F^\times\), and let \(D(c)_F\) be the rational lift of \(D(c)\), with archimedean and finite parts \(D(c)_\infty\) and \(D(c)_f=\prod_{w<\infty}s_w(D(c))\), see (K3). Consider \(\rho(D(c)_f)\Xi_0\). At \(v_i\), \(s(D(c))\) is a constant times \(\tilde D(p_i^{k_i})\tilde D(c/p_i^{k_i})\), and the second factor fixes \(\theta^\circ\) because \(c/p_i^{k_i}\) is a unit. At a finite place \(w\notin S_0\cup\{v_i\}\), \(s(D(c))\in\kappa^*(G(\OO_w))\) fixes \(\theta^\circ_w\), to which \(I_w\theta'_w\) is proportional modulo \(\Theta_w(U,\psi)\). At \(w\in S_0\), \(c\in U_w\) and \(\rho(s(D(c)))\) is the identity on \(J_w\). Hence \(\rho(D(c)_f)\Xi_0\) and a constant multiple of \(\Xi_k\) have the same classes in the coinvariants at every finite place, and by Lemma~\ref{lem:Lambda}, \(\Lambda^\infty(\Xi_k)=\text{const}\cdot\Lambda^\infty(\rho(D(c)_f)\Xi_0)\). For archimedean \(g\) we have \(\rho(g)\rho(D(c)_f)=\rho(D(c)_F)\,\rho(D(c)_\infty^{-1})\,\rho(g)\). The functional \(\ell\) is invariant under \(\rho(D(c)_F)\), because \(D(c)\) is rational, normalizes \(U\) with modulus \(|c|_\A^{m}=1\), and preserves \(\psi_U\); and \(\ell\circ\rho(D(c)_\infty^{-1})=\omega(c)^{-1}\ell\) by Theorem~\ref{thm:FG}(e). Therefore \(\Lambda^\infty(\rho(D(c)_f)\Xi_0)=\omega(c)^{-1}\Lambda^\infty(\Xi_0)\). This proves \eqref{eq:kappa}.
\end{proof}

\section{Hecke operators at an auxiliary place and the projection}\label{sec:projection}
Starting with a descent whose Borel constant term is nonzero, we project
onto a joint eigenspace for two Hecke operators at one odd place.
The projected vector \(e_0\) has the same Borel constant term and still
satisfies the coefficient identity of Section~\ref{sec:sources}.
Its spectral characterization will allow us to compare it with products
of theta functions in Section~\ref{sec:products}.

\subsection{A Hecke operator on the cover of \texorpdfstring{\(\SL_2\)}{SL2}}\label{ss:hecke}
Let \(v\) be an odd place, \(q=q_v\), \(\varpi\) a uniformizer, \(K_S=K_{S,v}\), and
\[\cX=\kappa^*(K_S)\,\hh(\varpi^4)\,\kappa^*(K_S)\subset\tS(F_v).\]

\begin{lemma}\label{lem:hecke}
\begin{itemize}
\item[\textup{(a)}] The projection \(\cX\to K_Sh(\varpi^4)K_S\) is bijective, \(\cX^{-1}=\cX\), and \(\cX\) is the disjoint union of the \(q^8+q^7\) cosets \(\tilde x\,\kappa^*(K_S)\), where \(\tilde x\) runs over
\begin{itemize}
\item[\textup{(I)}] \(\tn(z)\,\hh(\varpi^4)\) for \(z\in\OO_v/\varpi^8\OO_v\);
\item[\textup{(II)}] \((u,\varpi)_{4,v}^{-j}\ \tn(\varpi^{-j}u^{-1})\,\hh(\varpi^{4-j})\) for \(1\le j\le7\) and \(u\in(\OO_v/\varpi^{8-j}\OO_v)^\times\);
\item[\textup{(III)}] \(\hh(\varpi^{-4})\).
\end{itemize}
\item[\textup{(b)}] Let \(\Phi\) be a genuine function on \(\tS(F_v)\) which is left-invariant under the canonical lifts \(\tn(x)\) and right-invariant under \(\kappa^*(K_S)\). Then
\[\frac1{q^8+q^7}\sum_{\tilde x\in\cX/\kappa^*(K_S)}\Phi(\tilde x)=\frac{q^8\,\Phi(\hh(\varpi^4))+(q^4-q^3)\,\Phi(1)+\Phi(\hh(\varpi^{-4}))}{q^8+q^7}.\]
In particular, if \(\Phi(\hh(\varpi^{\pm4}))=(q^{-4}Z)^{\pm1}\Phi(1)\) for some \(Z\in\C^\times\), the left side equals
\begin{equation}\label{eq:eigen}
\frac{q^4}{q^8+q^7}\bigl(Z+Z^{-1}+1-q^{-1}\bigr)\Phi(1),
\end{equation}
and this is \(q^{-3}\Phi(1)\) if and only if \(Z\in\{q,q^{-1}\}\) or \(\Phi(1)=0\).
\end{itemize}
\end{lemma}
\begin{proof}
(a) Put \(h=h(\varpi^4)\). The group \(K_S\cap hK_Sh^{-1}\) consists of the matrices in \(K_S\) whose upper right entry lies in \(\varpi^8\OO_v\); it is generated by \(T_S(\OO_v)\) and unipotent elements. The map \(k\mapsto\kappa^*(k)\,\hh(\varpi^4)\,\kappa^*(h^{-1}kh)^{-1}\hh(\varpi^4)^{-1}\) is a homomorphism from this group to \(\mu_4\). It is trivial on unipotent elements, which are fourth powers of unipotent elements, and on \(T_S(\OO_v)\), because \(\hh(\varpi^4)\) commutes with \(\hh(u)\) by Lemma~\ref{lem:kubota}(c). This gives the bijectivity. By Lemma~\ref{lem:steinberg}(b), \(\hh(\varpi^4)^{-1}=\hh(\varpi^{-4})=\tw(1)\hh(\varpi^4)\tw(1)^{-1}\) with \(\tw(1)\in\kappa^*(K_S)\), so \(\cX^{-1}=\cX\).

The cosets of \(K_S\cap hK_Sh^{-1}\) in \(K_S\) correspond to the points of the projective line over \(\OO_v/\varpi^8\), with representatives \(n(z)\), \(z\in\OO_v/\varpi^8\), and \(k_z=\left(\begin{smallmatrix}0&1\\-1&z\end{smallmatrix}\right)\), \(z\in\varpi\OO_v/\varpi^8\). The first give (I). For \(z=0\), \(k_0=w(1)\) gives (III). For \(z=\varpi^ju\) with \(1\le j\le7\),
\[k_z\,h(\varpi^4)=n(z^{-1})\,h(\varpi^{4-j})\,k',\qquad k'=\begin{pmatrix}u^{-1}&0\\-\varpi^{8-j}&u\end{pmatrix}\in K_S .\]
In the cover, \(\kappa^*(k_z)=s(k_z)\), and the formula for Kubota's cocycle gives \(\sigma_v(k_z,h(\varpi^4))=(\varpi^4,-\varpi^8)_4=1\) and \(\sigma_v(h(\varpi^{4-j}),k')=(-\varpi^{8-j},\varpi^{j-4})_4=1\), by \eqref{eq:symbols}. Hence \(\kappa^*(k_z)\hh(\varpi^4)=\tn(z^{-1})\hh(\varpi^{4-j})s(k')\), and \(s(k')=\kappa(k')^{-1}\kappa^*(k')\) with \(\kappa(k')=(-\varpi^{8-j},u)_4=(u,\varpi)_4^{\,j}\). This gives (II).

(b) By the invariance of \(\Phi\) the terms of type (I) contribute \(q^8\Phi(\hh(\varpi^4))\), and those of type (II) with a given \(j\) contribute \(\Phi(\hh(\varpi^{4-j}))\sum_u(u,\varpi)_{4,v}^{-j}\). The character \(u\mapsto(u,\varpi)_{4,v}\) of \(\OO_v^\times\) has order four, so the sum vanishes unless \(j=4\), when it is \(q^4-q^3\). The last assertion is the identity \(Z+Z^{-1}=q+q^{-1}\).
\end{proof}

\subsection{Hecke operators on \texorpdfstring{\(\tH(\A)\)}{H} and \texorpdfstring{\(\tL(\A)\)}{L}}
Let \(K_{H,v}\) be the group \eqref{eq:Kw} and \(K_{L,v}=\GL_2(\OO_v)\). For a function \(\phi\) on \(\tH(\A)\) which is right-invariant under \(\kappa^*(K_{H,v})\), and for a function \(\phi\) on \(\tL(\A)\) which is right-invariant under \(\kappa^*(K_{L,v})\), put
\begin{equation}\label{eq:T}
T_\pm\phi(g)=\frac1{q^8+q^7}\sum_{\tilde x\in\cX/\kappa^*(K_S)}\phi\bigl(g\,\ti_\pm(\tilde x)\bigr),\qquad
T^L\phi(g)=\frac1{q^8+q^7}\sum_{\tilde x\in\cX/\kappa^*(K_S)}\phi(g\,\tilde x).
\end{equation}

\begin{lemma}\label{lem:heckeH}
The operator \(T_\pm\) is right convolution with the invariant probability measure on the double coset \(\kappa^*(K_{H,v})\,\ti_\pm(\hh(\varpi^4))\,\kappa^*(K_{H,v})\), and \(T^L\) is right convolution with the invariant probability measure on \(\kappa^*(K_{L,v})\,\hh(\varpi^4)\,\kappa^*(K_{L,v})\). These double cosets are symmetric. Hence the operators preserve the right invariance under \(\kappa^*(K_{H,v})\), respectively \(\kappa^*(K_{L,v})\), and are self-adjoint contractions on the corresponding spaces of square-integrable functions. The operators \(T_+\) and \(T_-\) commute.
\end{lemma}
\begin{proof}
The element \(\ti_\pm(\hh(\varpi^4))\) commutes with \(\ti_\mp(\tS(F_v))\) by Lemma~\ref{lem:spin}(b), and with the lifts of \(T(\OO_v)\) by Lemma~\ref{lem:spin}(a),(c), since it is the standard lift of \(t(\varpi^4,\varpi^{\pm4})\). As \(K_{H,v}=\iota(K_S\times K_S)T(\OO_v)\), the double coset equals \(\ti_\pm(\cX)\,\kappa^*(K_{H,v})\). Two elements \(\ti_\pm(\tilde x)\), \(\ti_\pm(\tilde x')\) lie in the same right coset of \(\kappa^*(K_{H,v})\) only if \(\tilde x^{-1}\tilde x'\in\kappa^*(K_S)\), because \(K_{H,v}\cap\iota_\pm(S(F_v))=\iota_\pm(K_S)\): an element \(t(A,B)\in T(\OO_v)\) of trivial spinor norm is \(\iota(h(x),h(y))\) with units \(x,y\). Symmetry follows from Lemma~\ref{lem:hecke}(a). For \(\tL\) the argument is the same, with \(K_{L,v}=K_S\cdot\{\diag(1,u)\}\) and Lemma~\ref{lem:kubota}(a).
\end{proof}

\subsection{The toral part of \texorpdfstring{\(L^2\)}{L2} and the induced representation}\label{ss:toral}
Let \(\mathcal L\) be the Hilbert space of genuine square-integrable functions on \(H(F)\backslash\tH(\A)\). For a continuous genuine function \(\beta\) on \(N(\A)T(F)\backslash\tH(\A)\) with compact support, the pseudo-Eisenstein series \(\theta_\beta(g)=\sum_{\gamma\in B(F)\backslash H(F)}\beta(\gamma g)\) lies in \(\mathcal L\) \cite[II.1]{MW}. Let \(\Ltor\) be the closure of the span of these series. It is invariant under right translations.

\begin{lemma}\label{lem:tor}
For \(\phi\in\mathcal L\) and \(\beta\) as above, \(\langle\phi,\theta_\beta\rangle=\int_{N(\A)T(F)\backslash\tH(\A)}L_\phi(g)\overline{\beta(g)}\,dg\). Consequently \(\phi\) is orthogonal to \(\Ltor\) if and only if \(L_\phi=0\) almost everywhere, and a continuous function in \(\Ltor\) whose constant term \(L_\phi\) vanishes identically is zero.
\end{lemma}
\begin{proof}
The formula is the usual unfolding. If \(\phi\in\Ltor\) is continuous and \(L_\phi=0\), then \(\phi\) is orthogonal to \(\Ltor\), hence to itself.
\end{proof}

By Lemma~\ref{lem:spin}(a) the center of the inverse image of \(T(\A)\) is \(\mu_8\cdot\hs(t(I^4,I^4))\). Let \(\xi_0\) be the genuine character of
\[B_*=T(F)\cdot\mu_8\,\hs(t(I^4,I^4))\cdot N(\A)\]
which is trivial on \(T(F)\) and \(N(\A)\) and satisfies \(\xi_0(\hs(t(A^4,B^4)))=|A|_\A^3\) for \(A,B\in I\); it is well defined by Lemma~\ref{lem:field}(i) and the remark after \eqref{eq:sixglobal}. Let \(\cI\) be the space of smooth genuine functions \(y\) on \(\tH(\A)\) which are right-invariant under some compact open subgroup of \(\tH(\A_f)\) and satisfy \(y(bg)=\xi_0(b)y(g)\) for \(b\in B_*\). It is stable under right translations and under the enveloping algebra at infinity. By Theorem~\ref{thm:FG}(b),
\begin{equation}\label{eq:LinI}
L_{f_\theta}\in\cI\qquad(\theta\in\Theta_G).
\end{equation}

\begin{lemma}\label{lem:Ieigen}
If \(y\in\cI\) is right-invariant under \(\kappa^*(K_{H,v})\), then \(T_+y=T_-y=q^{-3}y\).
\end{lemma}
\begin{proof}
Both sides are right-invariant under \(\kappa^*(K_{H,v})\) and left-invariant under \(N(\A)\). By the Iwasawa decomposition \(H(F_v)=N(F_v)T(F_v)\iota(K_S\times K_S)\) it suffices to compare them at \(g=g^vt\), where \(g^v\) has trivial component at \(v\) and \(t\) is a lift of an element of \(T(F_v)\). The function \(\Phi(x)=y(g^vt\,\ti_\pm(x))\) on \(\tS(F_v)\) satisfies the hypotheses of Lemma~\ref{lem:hecke}(b), because \(t\) normalizes \(N(F_v)\). By \eqref{eq:six}, \(\ti_-(\hh(\varpi^4))=s(t(\varpi^4,\varpi^{-4}))\) and \(\ti_+(\hh(\varpi^4))=s(t(\varpi^4,\varpi^4))\); these elements are central in the inverse image of the torus, commute with \(g^v\), and \(\xi_0\) takes the value \(|\varpi|_v^3=q^{-3}\) on both. Hence \(\Phi(\hh(\varpi^{\pm4}))=q^{\mp3}\Phi(1)\), which is the case \(Z=q\) of \eqref{eq:eigen}.
\end{proof}

\subsection{The eigenspace}
Recall the central elements \(c_w\) of Lemma~\ref{lem:spin}(d). Let \(\cH\) be the closed subspace of \(\mathcal L\) of the functions that are right-invariant under \(\kappa^*(K_{H,v})\) and under \(c_w\) for every place \(w\), and
\[\cH_c=\{\phi\in\cH:\ T_+\phi=T_-\phi=q^{-3}\phi\}.\]

\begin{proposition}\label{prop:nocusp}
\(\cH_c\subset\Ltor\).
\end{proposition}

The proof in \S\ref{sec:cusp} uses the global metaplectic correspondence for \(\GL_2\).

\subsection{The vector \texorpdfstring{\(e_0\)}{e0}}\label{ss:e0}
Let \(\fh_\infty\) be the Lie algebra of \(H(F\otimes\mathbb R)\), \(K_{H,\infty}\) its maximal compact subgroup \(\iota(K_{S,\infty}\times K_{S,\infty})\), and \(\cB\) the algebra of operators on smooth functions on \(\tH(\A)\) generated by the right translations \(\rho(g)\), \(g\in\tH(\A)\), the derivations \(\rho(X)\), \(X\in\fh_\infty\), and the operators \(\rho(\alpha)\phi=\int_{K_{H,\infty}}\alpha(k)\rho(k)\phi\,dk\) for continuous functions \(\alpha\) on \(K_{H,\infty}\). The \emph{finite support} of \(B\in\cB\) is the set of finite places at which one of the translations occurring in a fixed expression of \(B\) has a component outside the maximal compact subgroup. Expand each compact average in a word in the generators. A word with \(j\) averages becomes a finite sum of operators of the form
\[
 \phi\longmapsto\int_{K_{H,\infty}^{\,j}}
     a(k)\,\rho(g(k))\,d\rho(D)\phi\,dk .
\]
Here \(a\) is continuous, \(D\) is fixed in the enveloping algebra, \(g(k)_f\) is fixed, and \(k\mapsto g(k)_\infty\) is continuous. Indeed, moving each derivative to the right uses \(\rho(X)\rho(g)=\rho(g)\rho(\operatorname{Ad}(g_\infty^{-1})X)\). The resulting operators have bounded degree and can be expanded in a fixed basis of that filtered piece of the enveloping algebra. Their continuous coefficients enter \(a\). The compact translations themselves retain their order in \(g(k)\). The operators of \(\cB\) commute with \(\phi\mapsto L_\phi\) and preserve \(\cI\).

\begin{proposition}\label{prop:e0}
There are \(\theta\in\Theta_G\), an odd place \(v\) and a function \(e_0\) on \(\tH(\A)\) with the following properties.
\begin{itemize}
\item[\textup{(i)}] \(e_0\) is smooth and lies in \(\cH_c\), hence in \(\Ltor\); for every \(B\in\cB\) the function \(Be_0\) is smooth and lies in \(\Ltor\).
\item[\textup{(ii)}] \(L_{e_0}=L_{f_\theta}\); this function is not zero and lies in \(\cI\).
\item[\textup{(iii)}] For every \(B\in\cB\) there is a modulus \(\fm_B\), depending only on the finite components of the translations occurring in \(B\), such that
\begin{equation}\label{eq:transport}
C_a(Be_0)=M(a)\,C_1(Be_0)\qquad(a\in\cA(\fm_B)).
\end{equation}
\end{itemize}
\end{proposition}
\begin{proof}
\emph{Choice of the data.} By Theorem~\ref{thm:FG}(b) there is \(\theta_1\in\Theta_G\) with \(L_{f_{\theta_1}}\ne0\). Let \(S_1\) be a finite set of finite places, containing those dividing \(\fm_{\mathrm{ref}}\), such that \(\theta_1\) is fixed by \(\kappa^*(G(\OO_w))\) for all finite \(w\notin S_1\), and let \(v\) be an odd place outside \(S_1\). Put
\[\theta=\prod_{w\in S_1\ \text{or}\ w\mid\infty}\tfrac12\bigl(1+\rho(c_w)\bigr)\,\theta_1,\qquad f=f_\theta .\]
For finite \(w\notin S_1\) the element \(c_w=\ti_-(\hh(-1))\) lies in \(\kappa^*(G(\OO_w))\) and fixes \(\theta_1\). Since the \(c_w\) are central of order at most two, \(f\) is invariant under all of them, and under \(\kappa^*(K_{H,v})\subset\kappa^*(G(\OO_v))\); by Theorem~\ref{thm:FG}(a), \(f\in\cH\). Moreover \(c_w=s(t(\zeta_8^4,\zeta_8^4))\) and \(\xi_0(c_w)=1\), so \(c_w\) acts trivially on \(\cI\) and \(L_f=L_{f_{\theta_1}}\ne0\).

\emph{The projection.} By Lemma~\ref{lem:heckeH}, \(A_0=1-\frac18\sum_\pm(T_\pm-q^{-3})^2\) is a self-adjoint operator on \(\cH\) with \(0\le A_0\le1\). Hence \(A_0^n\) converges strongly to the orthogonal projection \(E\) onto the kernel of \(1-A_0\), which is \(\cH_c\). Put \(e_0=Ef\). The same operators act on \(\Theta_G\) through \(\ti_\pm\), and by Theorem~\ref{thm:FG}(a) \(f_n=A_0^nf\) is the descent of \(\theta_n=A_0^n\theta\). For \(X\) in the enveloping algebra of \(\fh_\infty\), \(\rho(X)f\) is the descent of \(\rho(X)\theta\in\Theta_G\), by \((\Theta2)\), so it lies in \(\cH\), and \(\rho(X)f_n=A_0^n\rho(X)f\) converges in \(\mathcal L\) to \(E\rho(X)f\). All \(f_n\) are right-invariant under one compact open subgroup of \(\tH(\A_f)\). By the Sobolev lemma on the finitely many arithmetic quotients of \(H(F\otimes\mathbb R)\) involved, \(f_n\) converges to \(e_0\) uniformly on compact sets together with all derivatives; in particular \(e_0\) is smooth and \(\rho(X)e_0=E\rho(X)f\). By Proposition~\ref{prop:nocusp}, \(e_0\) and all \(\rho(X)e_0=E\rho(X)f\) lie in \(\cH_c\subset\Ltor\). In the integral expression for \(B\in\cB\) above, the vector \(d\rho(D)e_0\) and all its translates belong to \(\Ltor\). Their compact integral belongs to this closed subspace. It is smooth by differentiation under the compact integral, with a common open stabilizer at the finite places. This proves (i).

\emph{The constant term.} By \eqref{eq:LinI} and Lemma~\ref{lem:Ieigen}, \(L_{(T_\pm-q^{-3})\phi}=(T_\pm-q^{-3})L_\phi=0\) for \(\phi=f\) and then for \(\phi=f_n\) by induction; so \(L_{f_n}=L_f\) for all \(n\), and \(L_{e_0}=L_f\) by uniform convergence on compact sets. This proves (ii).

\emph{The coefficients.} Let first \(B=\sum_j\rho(g_j)\rho(X_j)\) with \(g_j\in\tH(\A)\) and \(X_j\) in the enveloping algebra. Then \(Bf_n\) is the descent of \(\theta^B_n=\sum_j\rho(g_j)\rho(X_j)\theta_n\). Let \(S_0\) be the union of \(S_1\), \(\{v\}\) and the finite support of \(B\). The vector \(\theta_n\) is fixed by \(\kappa^*(G(\OO_w))\) for finite \(w\notin S_1\cup\{v\}\), by \(\kappa^*(K_{H,v})\), and at the places of \(S_1\) by the same open subgroup as \(\theta\), because the operator \(A_0\) acts at \(v\) and is right convolution with a measure that is invariant under \(\kappa^*(K_{H,v})\) on both sides. Hence there are open subgroups \(U'_w\subset\OO_w^{\times8}\), \(w\in S_0\), depending on the finite components of the \(g_j\) but not on \(n\), such that \(\theta^B_n\in\Theta_G(S_0,U')\) for all \(n\). By Proposition~\ref{prop:sources}, \(C_a(Bf_n)=M(a)C_1(Bf_n)\) for all \(n\) and all \(a\in\cA(\fm)\), with \(\fm=\fm(S_0,U')\). As \(Bf_n\to Be_0\) uniformly on compact sets and \(C_a\) is an integral over a compact set, \eqref{eq:transport} follows. A general element of \(\cB\) is a finite sum of integrals over powers of \(K_{H,\infty}\), against continuous functions, of operators of this form whose translations have fixed finite components; the finite level conditions give one modulus for the whole integral. Since \(C_a\) is itself a compact integral of a smooth function, Fubini gives \eqref{eq:transport}.
\end{proof}

\subsection{The universal local descent and the global image}\label{ss:local-image}
At an odd unramified place \(v\), let \(D_v=J_{U_R(F_v),\psi_{R,v}^{-1}}(\Theta_v)\) be the universal local descent. Here, for a unipotent group \(N'\) with a character \(\chi\), \(J_{N',\chi}(\Pi)\) denotes the unnormalized twisted coinvariants of a smooth representation \(\Pi\), its quotient by the span of the vectors \(\rho(n)\vartheta-\chi(n)\vartheta\); thus \(J_w=J_{U(F_w),\psi_{U,w}^{-1}}(\Theta_w)\) in \S\ref{sec:sources}. The inverse character comes from the integral in \S\ref{sec:FG}. Since \(H\) fixes \(\psi_R\), right translation of a source vector by \(u\in U_R(F_v)\) multiplies its descent by \(\psi_{R,v}(u)^{-1}\). The module \(J_w\) at \(w=v\) of \S\ref{sec:sources} uses the maximal unipotent of \(G\) and the character \(\psi_U\). Fixing the source data away from \(v\) in the descent integral gives a \(\tH(F_v)\)-equivariant map from \(D_v\) to the global descent space \(\sigma^{(4)}_{\SO_4}\), the span of the functions \(f_\theta\), \(\theta\in\Theta_G\).

Theorem~\ref{app:main} gives a finite Galois extension of \(F\) such that, at all but finitely many places \(v\) splitting completely in it,
\[
 D_v=D_v^+\oplus D_v^-,\qquad D_v^+\simeq\theta_v,\qquad D_v^-\simeq\pi_v .
\]
These are the two eigenspaces of \(c_v=\kappa^*(-I_4)\). The positive summand is the spherical exceptional representation with the central character specified by the Borel constant term. The negative summand is irreducible and supercuspidal. By equivariance the corresponding projections on descent functions are
\[
 f^\pm(h)=\tfrac12\bigl(f(h)\pm f(hc_v)\bigr).
\]
Thus the averaged descent \(f^+\) factors through \(\theta_v\) at \(v\). The image of \(\pi_v\) under a given descent map is spanned by the differences \(f^-\) as the local source vector varies. Proposition~\ref{app:global} shows that some choice of the away data gives a nonzero difference.

\paragraph{The spherical vector.}
Whenever \(\dim D_v^{\kappa^*(K_{H,v})}=1\), the prepared spherical descent \(f\) of Proposition~\ref{prop:e0} satisfies \(e_0=f\). Indeed, the operators \(T_\pm\) of Lemma~\ref{lem:heckeH} preserve that line and act on it by scalars \(t_\pm\). Equivariance gives \(T_\pm f=t_\pm f\), also for a finite sum of source tensors. Since \(L_f\in\cI\) is spherical and nonzero, commutation with the constant term and Lemma~\ref{lem:Ieigen} give
\[
 t_\pm L_f=L_{T_\pm f}=T_\pm L_f=q_v^{-3}L_f .
\]
Hence \(f\) belongs to the joint eigenspace onto which the projection \(E\) of the proof of Proposition~\ref{prop:e0} projects. Theorem~\ref{app:main} gives this one-dimensional spherical line at every comparison place under its hypotheses, and \(v\) in Proposition~\ref{prop:e0} may be chosen among them. The inclusion of the joint eigenspace in \(\Ltor\) is the global assertion of Proposition~\ref{prop:nocusp}.

\section{Cusp forms with a theta component}\label{sec:cusp}
In this section \(v\) is a fixed odd place and \(T^L\), \(T_\pm\) are the operators \eqref{eq:T}. We prove Proposition~\ref{prop:nocusp} by reducing it to the following statement about the cover of \(\GL_2\). Recall the central subgroup \(Z^4=\{\hs(z^4I_2)\}\) of \(\tL(\A)\).

\begin{proposition}\label{prop:F}
There is no nonzero function \(\tilde u\) on \(\tL(\A)\) with the following properties: \(\tilde u\) is genuine, left-invariant under \(L(F)\), invariant under \(Z^4\), and square-integrable on \(L(F)Z^4\backslash\tL(\A)\); it is cuspidal, that is, \(\int_{F\backslash\A}\tilde u(n(x)g)\,dx=0\) for almost all \(g\); and it is right-invariant under \(\kappa^*(K_{L,v})\) with \(T^L\tilde u=q_v^{-3}\tilde u\).
\end{proposition}

\subsection{From the orthogonal group to \texorpdfstring{\(\SL_2\)}{SL2}}

\begin{lemma}\label{lem:slice}
Suppose that \(\cH_c\) contains a nonzero function orthogonal to \(\Ltor\). Then there is a nonzero continuous genuine function \(u\) on \(S(F)\backslash\tS(\A)\) which is square-integrable, cuspidal, right-invariant under a compact open subgroup of \(\tS(\A_f)\) and under \(\kappa^*(K_{S,v})\), invariant under \(\hh(-1)_w\) for every place \(w\), and satisfies
\[\frac1{q^8+q^7}\sum_{\tilde x\in\cX/\kappa^*(K_S)}u(g\tilde x)=q^{-3}u(g),\qquad q=q_v.\]
\end{lemma}
\begin{proof}
Let \(\phi\ne0\) be such a function. Convolving on the right with a function \(\alpha_\infty\otimes\alpha_f\), where \(\alpha_\infty\) is smooth of compact support on the archimedean group and \(\alpha_f\) is the characteristic function of a small compact open subgroup containing \(\kappa^*(K_{H,v})\) as its component at \(v\), we may assume that \(\phi\) is smooth; the convolution commutes with \(T_\pm\) and the \(c_w\), preserves \(\Ltor\) and its orthogonal complement, and is not zero for suitable \(\alpha\). By Lemma~\ref{lem:tor}, \(L_\phi=0\). Let \(N_\pm=\iota_\pm(N_S)\), so that \(N=N_-N_+\), and \(\phi^{N_+}(g)=\int_{[N_+]}\phi(ng)\,dn\).

\emph{Case A: \(\phi^{N_+}=0\).} Put \(\Phi_1=\phi\), \(\epsilon=+\), and \(u_g(x)=\phi(\ti_+(x)g)\) for \(g\in\tH(\A)\).

\emph{Case B: \(\phi^{N_+}\ne0\).} Put \(\Phi_1=\phi^{N_+}\), \(\epsilon=-\), and \(u_g(x)=\phi^{N_+}(\ti_-(x)g)\).

In both cases \(u_g\) is a continuous genuine function on \(S(F)\backslash\tS(\A)\), because \(\ti_\epsilon\) is compatible with the rational points and, in case B, \(\iota_-(S)\) commutes with \(N_+\). Its constant term along \(N_S\) is \(\phi^{N_+}(\ti_+(x)g)=0\) in case A and \(L_\phi(\ti_-(x)g)=0\) in case B. As all rational Borel subgroups of \(S\) are conjugate under \(S(F)\), \(u_g\) is cuspidal.

Next we show that \(u_g\) is square-integrable for almost all \(g\). The group \(H_\epsilon=\iota_\epsilon(S)\) is normal in \(H\), the group \(H(F)H_\epsilon(\A)\) is closed in \(H(\A)\), being the inverse image of a discrete subgroup of \((H/H_\epsilon)(\A)\), and \(H(F)\cap H_\epsilon(\A)=H_\epsilon(F)\). Hence
\[\int_{H(F)\backslash H(\A)}|\phi|^2=\int_{H(F)H_\epsilon(\A)\backslash H(\A)}\Bigl(\int_{S(F)\backslash S(\A)}|\phi(\ti_\epsilon(x)g)|^2\,dx\Bigr)dg,\]
so the inner integral \(\Psi(g)\) is finite for almost all \(g\), and \(\Psi\) is a locally integrable function on \(H(\A)\). This settles case A. In case B, the Cauchy--Schwarz inequality gives \(|u_g(x)|^2\le\int_{[N_+]}|\phi(\ti_-(x)ng)|^2\,dn\), so \(\int|u_g|^2\le\int_{[N_+]}\Psi(ng)\,dn\); by Fubini's theorem and the local integrability of \(\Psi\), the right side is finite for almost all \(g\). The set of \(g\) with \(u_g\ne0\) is open and not empty. So there is \(g\) for which \(u_g\) is nonzero and square-integrable.

We may take \(g\) with trivial component at \(v\). Indeed, let \(\gamma\in H(F)\) in case A, and \(\gamma\in T(F)\iota_-(S(F))N_+(F)\) in case B. Then \(\Phi_1\) is left-invariant under \(\gamma\), and \(u_{\gamma g}=u_g\circ\mathrm{Ad}(\gamma^{-1})\), where \(\mathrm{Ad}(\gamma^{-1})\) is an automorphism of \(\tS(\A)\) preserving \(S(F)\) and the measure; so \(u_{\gamma g}\) has the same properties. By \eqref{eq:HTS} and the Iwasawa decomposition, \(H(F_v)=N(F_v)T(F_v)\cdot K_{H,v}\), and \(H(F)\), respectively \(T(F)\iota_-(S(F))N_+(F)\), is dense in \(H(F_v)\), respectively contains a dense subgroup of \(N(F_v)T(F_v)\). So \(\gamma\) can be chosen with \((\gamma g)_v\in\kappa^*(K_{H,v})\mu_8\), and then the component at \(v\) can be removed because \(\Phi_1\) is right-invariant under \(\kappa^*(K_{H,v})\).

Let \(u=u_g\) for such \(g\). Since the component of \(g\) at \(v\) is trivial, \(g\) commutes with \(\ti_\epsilon(\tS(F_v))\). Therefore \(u\) is right-invariant under \(\kappa^*(K_{S,v})\), and the displayed average of \(u\) at \(x\) is \((T_\epsilon\Phi_1)(\ti_\epsilon(x)g)=q^{-3}u(x)\); in case B we use that \(T_-\) commutes with the constant term along \(N_+\). The invariance under \(\hh(-1)_w\) follows from \(\ti_\epsilon(\hh(-1)_w)=c_w\), Lemma~\ref{lem:spin}(d), since \(c_w\) is central and \(\Phi_1\) is invariant under it. The invariance under a compact open subgroup follows from that of \(\phi\).
\end{proof}

\begin{lemma}\label{lem:extend}
If a function \(u\) as in Lemma~\ref{lem:slice} exists, then a function \(\tilde u\ne0\) with the properties listed in Proposition~\ref{prop:F} exists.
\end{lemma}
\begin{proof}
Let \(J\) be the inverse image in \(\tL(\A)\) of \(\{g:\det g\in I^8\}\). Since \(\det(z^4g)=z^8\det g\), \(J=Z^4\cdot\tS(\A)\). The intersection \(Z^4\cap\tS(\A)\) consists of the elements \(\hs(\varepsilon I_2)\) with \(\varepsilon_w=\pm1\), that is, of the products of the elements \(\hh(-1)_w\). The function \(u\) is invariant under each \(\hh(-1)_w\) and under a compact open subgroup which contains \(\hh(-1)_w\) for almost all \(w\). Hence \(\tilde u_0(zx)=u(x)\), for \(z\in Z^4\) and \(x\in\tS(\A)\), is a well defined function on \(J\). An element \(\gamma\in L(F)\cap J\) has \(\det\gamma\in F^\times\cap I^8=F^{\times8}\) by Lemma~\ref{lem:field}(i), so \(\gamma=a^4\gamma_1\) with \(a\in F^\times\), \(\gamma_1\in S(F)\), and its rational lift is \(\hs(a^4I_2)\gamma_1\). Thus \(\tilde u_0\) is left-invariant under \(L(F)\cap J\).

Let \(K_1\) be a compact open subgroup of \(\tS(\A_f)\) fixing \(u\), with component \(\kappa^*(K_{S,w})\) at almost all places, including \(v\). Choose a compact open subgroup \(K'=\prod_{w<\infty}K'_w\) of \(L(\A_f)\) with a splitting \(\kappa'\) such that
\begin{itemize}
\item[(1)] \(K'_v=K_{L,v}\) and \(\kappa'=\kappa^*\) at \(v\);
\item[(2)] \(\kappa'(K')\cap J\subset Z^4K_1\);
\item[(3)] \(F^\times\cap I^8\det K'=F^{\times8}\).
\end{itemize}
This is possible. At almost all \(w\) take \(K'_w=K_{L,w}\) with \(\kappa^*\): an element \(k\) with \(\det k=a^8\), \(a\in\OO_w^\times\), is \(a^4\cdot a^{-4}k\) and \(\kappa^*(k)=s(a^4I_2)\kappa^*(a^{-4}k)\). At the remaining places take a small principal congruence subgroup, on which the cover splits, \(\det k\) has a unique eighth root \(a(k)\) close to \(1\), and \(\kappa'(k)s(a(k)^4I_2)^{-1}\) lies in \(K_1\); by Lemma~\ref{lem:field}(iii), applied with \(n=8\) and \(\Sigma'=\{v\}\), condition (3) holds if \(K'_w\) is small at finitely many odd places different from \(v\).

Let \(\Omega=L(F)\,J\,\kappa'(K')\), the inverse image of the open subgroup \(F^\times I^8\det K'\) of \(I\) under the determinant; it is open and closed. Define \(\tilde u(\gamma jk)=\tilde u_0(j)\) for \(\gamma\in L(F)\), \(j\in J\), \(k\in\kappa'(K')\), and \(\tilde u=0\) outside \(\Omega\). If \(\gamma jk=\gamma'j'k'\) then \(\delta=\gamma'^{-1}\gamma\) has determinant in \(F^\times\cap I^8\det K'=F^{\times8}\), so \(\delta\in L(F)\cap J\) and \(k'k^{-1}=j'^{-1}\delta j\in\kappa'(K')\cap J\subset Z^4K_1\); hence \(\tilde u_0(j')=\tilde u_0(\delta j)=\tilde u_0(j)\). So \(\tilde u\) is well defined. It is genuine, continuous, left-invariant under \(L(F)\), invariant under \(Z^4\), right-invariant under \(\kappa'(K')\), and not zero.

For the norm, put \(K_0=\kappa'(K')\), \(\Gamma_J=L(F)\cap J\) and
\(Z^4_S=Z^4\cap\tS(\A)\). By (3), \(L(F)\cap JK_0=\Gamma_J\).
It follows that \(L(F)Z^4\backslash\Omega\) identifies with
\(\Gamma_J Z^4\backslash JK_0\). Disintegrate Haar measure over the
compact group \(JK_0/J\simeq K_0/(K_0\cap J)\). On every fiber the
integral of \(|\tilde u|^2\) is the same by right \(K_0\)-invariance.
The fiber at the identity is
\[
 \Gamma_J Z^4\backslash J
 \simeq Z^4_S S(F)\backslash\tS(\A),
\]
since \(\Gamma_J\subset Z^4 S(F)\). The central group \(Z^4_S\) of
adelic signs is compact and fixes \(u\). Integrating first over
\(Z^4_S/(Z^4_S\cap S(F))\) in the norm of \(u\) shows that this fiber
integral is finite. Hence \(\tilde u\) is square-integrable modulo \(Z^4\).

For \(g=\gamma jk\in\Omega\) with \(j=zx\) we have \(\tilde u(n(y)g)=u(\gamma^{-1}n(y)\gamma\,x)\), and \(\gamma^{-1}N_L\gamma\) is the unipotent radical of a rational Borel subgroup of \(S\); so \(\tilde u\) is cuspidal. Finally, \(\cX\subset\tS(F_v)\subset J\), the set \(\Omega\) is stable under right multiplication by \(\cX\), and \(T^L\tilde u\) is right-invariant under \(\kappa'(K')\); for \(k\) with trivial component at \(v\), which commutes with \(\cX\), we get \(T^L\tilde u(\gamma jk)=\frac1{q^8+q^7}\sum_{\tilde x}u(x\tilde x)=q^{-3}u(x)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nocusp}, assuming Proposition~\ref{prop:F}]
The orthogonal projection onto \(\Ltor\) commutes with right translations, hence with \(T_\pm\) and the \(c_w\). So if \(\cH_c\not\subset\Ltor\), then \(\cH_c\) contains a nonzero function orthogonal to \(\Ltor\), and Lemmas~\ref{lem:slice} and~\ref{lem:extend} contradict Proposition~\ref{prop:F}.
\end{proof}

\subsection{The rank-two metaplectic correspondence}\label{ss:trace}
To identify the cover, put \(d(t)=\diag(1,t)\). The formula for \(\sigma_w\) in \S\ref{ss:kubota} restricts to Flicker's \(\alpha\) on \(S(F_w)\), and \(t\mapsto s(d(t))\) splits the determinant. Direct substitution gives \(\sigma_w(d(t),s_0)=1\) for \(s_0\in S(F_w)\). In the reverse order \(\sigma_w(s_0,d(t))=1\) if \((s_0)_{21}\ne0\), and equals \((t,(s_0)_{22})_{4,w}\) otherwise. These are the defining relations of \cite[\S0.2, pp.~124--125]{F}, since \(L=d(F_w^\times)S\). Flicker's passage from \(\alpha\) to \(\beta\) is a change of section trivial on diagonal matrices. It gives Flicker's rational and odd hyperspecial splittings as in \S\ref{ss:kubota} and preserves the central lifts of scalar fourth powers. We take the trivial character on \(Z^4\). The central characters in the rank-two correspondence satisfy \(\omega_{\rm lin}(zI_2)=\omega_{\rm cov}(s(z^4I_2))\). In applying the anti-genuine convention of \cite[\S2]{F} one may take complex conjugates on both sides. This preserves the scalar central character here and the real eigenvalue \(q_v^{-3}\).

\begin{proof}[Proof of Proposition~\ref{prop:F}]
Suppose \(\tilde u\ne0\) has the properties in the proposition. The cuspidal spectrum is discrete. Projection to its irreducible summands commutes with \(T^L\) and the action of \(K_{L,v}\), so an irreducible cuspidal representation \(\widetilde\pi\) has a spherical vector of eigenvalue \(q^{-3}\), \(q=q_v\). Let \(\eta_v\) be an unramified genuine inducing parameter for its spherical component. The inducing principal series has a single \(K_{L,v}\)-fixed line. Exactness of compact invariants identifies its Hecke character with that of the spherical constituent, including at a reducibility point \cite[\S2.1]{F}. In the spherical principal series apply a linear functional to the torus representation which is nonzero on the value of the spherical section at the identity. Restricting the resulting scalar section to \(\tS(F_v)\), Lemma~\ref{lem:hecke}(b) applies with \(Z=\eta_v(\hh(\varpi^4))\), since \(\delta^{1/2}(h(\varpi^4))=q^{-4}\). Equation~\eqref{eq:eigen} gives \(Z+Z^{-1}=q+q^{-1}\).

The unramified linear parameter is
\(\eta'_v(\diag(a,b))=\eta_v(s(\diag(a^4,b^4)))\)~\cite[\S\S1.4, 5.2]{F}. It is trivial on scalars and its value on \(h(\varpi)\) is \(q^{\pm1}\). Up to Weyl conjugacy it is
\((\chi_v|\cdot|^{1/2},\chi_v|\cdot|^{-1/2})\) with \(\chi_v\) unramified and \(\chi_v^2=1\). Its spherical constituent is the character \(\chi_v\circ\det\). Thus \(\widetilde\pi_v\) is the spherical exceptional constituent of the corresponding covering principal series.

We use the rank-two global correspondence of \cite[\S5]{F} with the
corrections in \cite[\S29, p.~109]{FK}. There Flicker and Kazhdan correct
the trace formula on p.~159 of \cite{F}, give a reference for the
regularity argument on p.~160, and explain how the corrected comparison
yields the full global correspondence for \(\GL_2\).
Since the linear constituent at \(v\) is one-dimensional,
\cite[\S5.3, Corollary~(b), p.~180]{F} places \(\widetilde\pi\) in the
family described in \cite[\S5.3(ii)]{F}. Write \(\chi_w\) for the character
in the linear parameter of this family at \(w\) (Flicker's \(\mu'_w\)).
The linear constituent at \(w\) is either \(\chi_w\circ\det\) or the
corresponding special representation. Both have central character \(\chi_w^2\).
Triviality on \(Z^4\) therefore gives \(\chi_w^2=1\) at every \(w\).
For \(\zeta\in\mu_4\) write \(\zeta=\xi^2\) with \(\xi\in\mu_8\subset F_w\).
Then \(\chi_w(\zeta)=\chi_w(\xi)^2=1\). The set \(V\) of places with
odd \(\chi_w\) in Flicker's sense \cite[\S5.2, p.~174]{F} is empty.
For \(V=\varnothing\), \cite[\S5.3(ii), pp.~179--180]{F} places
\(\widetilde\pi\) in \(L_1\), the residual discrete spectrum,
contradicting cuspidality. This proves Proposition~\ref{prop:F} and completes the proof of Proposition~\ref{prop:nocusp}.
\end{proof}

\section{Products}\label{sec:products}
In this section we attach to two forms \(\varphi,\varphi'\) of the same type on \(\tS(\A)\) a function \(e_{\varphi,\varphi'}\) on \(\tH(\A)\) which restricts to their product, and we show that it is obtained from the function \(e_0\) of Proposition~\ref{prop:e0} by an operator of \(\cB\). The first step is an analysis of the induced representation \(\cI\) of \S\ref{ss:toral}.

\subsection{The cover of the torus}\label{ss:torus}
Let \(\tT(\A)\) and \(\tT_w\) be the inverse images of \(T(\A)\) and \(T(F_w)\) in \(\tH(\A)\) and \(\tH(F_w)\), and let \(Z=\mu_8\,\hs(t(I^4,I^4))\) and \(Z_w=\mu_8\,s(t(F_w^{\times4},F_w^{\times4}))\) be their centers (Lemma~\ref{lem:spin}(a)). Let \(\xi_{0,w}\) be the restriction of \(\xi_0\) to \(Z_w\); thus \(\xi_{0,w}(s(t(A^4,B^4)))=|A|_w^3\). The group \(Q=\tT(\A)/Z\) is identified with \((I/I^4)^2\), and by Lemma~\ref{lem:spin}(a) the commutator induces on it the alternating pairing
\[\bigl\langle(A,B),(C,D)\bigr\rangle=\prod_w(A_w,C_w)_{4,w}^{-1}(B_w,D_w)_{4,w}^{-1}\in\mu_4 .\]
It is the product of the corresponding pairings on the finite groups \(Q_w=(F_w^\times/F_w^{\times4})^2\). Let \(\Gamma\) be the image of \(T(F)\) in \(Q\). We use the following facts.
\begin{itemize}
\item[(Q1)] The pairing on \(Q_w\) is nondegenerate. If \(w\) is odd, the image \(Q_w^\circ\) of \(T(\OO_w)\) is its own orthogonal complement.
\item[(Q2)] \(\Gamma\) is discrete in \(Q\), the quotient \(Q/\Gamma\) is compact, and \(\Gamma^\perp=\Gamma\).
\end{itemize}
The first is the nondegeneracy of the Hilbert symbol on \(F_w^\times/F_w^{\times4}\), together with the fact that at an odd place \(u\mapsto(\varpi,u)_{4,w}\) is a character of order four of \(\OO_w^\times\) and the symbol is trivial on units. In (Q2), \(\Gamma\) is discrete by Lemma~\ref{lem:field}(iii) with \(n=4\); \(I/F^\times I^4\) is compact because it is a quotient of the group of idele classes of norm one, the archimedean ideles being fourth powers; and \(\Gamma\subset\Gamma^\perp\) by the product formula. Conversely, as in Lemma~\ref{lem:field}(ii), every character of the compact group \(I/F^\times I^4\) has the form \(x\mapsto\prod_w(\gamma,x_w)_{4,w}\) with \(\gamma\in F^\times\), by Kummer theory and class field theory. So an idele which is orthogonal to \(F^\times\) for the quartic symbol lies in \(F^\times I^4\), and \(\Gamma^\perp\subset\Gamma\).

Let \(\omega\) be the space of the functions \(u\) on \(\tT(\A)\) which are right-invariant under an open subgroup of \(\tT(\A_f)\) and satisfy \(u(z\tau t)=\xi_0(z)u(t)\) for \(z\in Z\) and \(\tau\in T(F)\). The group \(\tT(\A)\) acts on \(\omega\) by right translation.

\begin{lemma}\label{lem:heis}
\begin{itemize}
\item[\textup{(a)}] For every place \(w\) there is, up to isomorphism, exactly one irreducible smooth genuine representation \(\omega_w\) of \(\tT_w\) on which \(Z_w\) acts by \(\xi_{0,w}\). It is finite-dimensional. If \(w\) is complex, \(\tT_w=Z_w\) and \(\omega_w=\xi_{0,w}\). If \(w\) is odd, the vectors of \(\omega_w\) fixed by \(s(T(\OO_w))\) form a line.
\item[\textup{(b)}] The representation \(\omega\) is irreducible, and \(\omega\cong\bigotimes'_w\omega_w\), the restricted tensor product with respect to these lines.
\end{itemize}
\end{lemma}
\begin{proof}
(a) This is the theorem of Stone and von Neumann for the group \(\tT_w\); see \cite[\S0.3]{KP}. A smooth genuine representation on which \(Z_w\) acts by \(\xi_{0,w}\) is a module over the group algebra of \(Q_w\) twisted by a cocycle whose antisymmetrization is the commutator pairing. By (Q1) this algebra is a matrix algebra, so it has a unique simple module. If \(w\) is complex, \(Q_w\) is trivial. If \(w\) is odd, \(s\) is a homomorphism on \(T(\OO_w)\) by Lemma~\ref{lem:spin}(a), and by (Q1) the centralizer of \(s(T(\OO_w))\) is the abelian group \(A_w=Z_w\,s(T(\OO_w))\). Realize \(\omega_w\) as the space of functions \(u\) on \(\tT_w\) with \(u(at)=\xi'(a)u(t)\) for \(a\in A_w\), where \(\xi'\) extends \(\xi_{0,w}\) and is trivial on \(s(T(\OO_w))\); it has the dimension \(|Q_w|^{1/2}=[\tT_w:A_w]\) of the simple module. If \(u\) is fixed by \(k\in s(T(\OO_w))\) then \(u(t)=u(tk)=[t,k]\,u(t)\), where \([t,k]\in\mu_4\) is the commutator; so \(u\) vanishes outside \(A_w\).

(b) Let \(K=\prod_{w<\infty}K_w\) be a compact open subgroup of \(T(\A_f)\) with \(K_w=T(\OO_w)\) for all \(w\) outside a finite set containing \(\Lambda\), and \(K_w\subset t(\OO_w^{\times8},\OO_w^{\times8})\) for the remaining \(w\). Then \(\hs\) is a homomorphism on \(K\), by Lemma~\ref{lem:spin}(a), and \(\xi_0\) is trivial on \(\hs(K)\cap Z\). Let \(\bar K=\prod_w\bar K_w\) be the image of \(K\) in \(Q\). It is an isotropic compact open subgroup, and since \(\Gamma\) is discrete we may and do take \(K\) so small that \(\bar K\cap\Gamma=0\). By (Q1), \(\bar K^\perp=\prod_w\bar K_w^\perp\) contains \(\bar K\) with finite index, the orthogonal complement of \(\bar K^\perp\) is \(\bar K\), and the characters of \(Q\) which are trivial on \(\bar K\) are the maps \(\langle x,\cdot\,\rangle\) with \(x\in\bar K^\perp\). Put \(m^2=|\bar K^\perp/\bar K|\); this is the order of a finite group with a nondegenerate alternating pairing.

Let \(\omega^K\) be the space of vectors fixed by \(\hs(K)\). A function \(u\in\omega^K\) is determined by its values on representatives of the double cosets of \(T(F)Z\) and \(\hs(K)\), which correspond to the elements of \(Q/(\Gamma+\bar K)\). There is no condition on these values: if \(t\,k\,t^{-1}\in T(F)Z\) for some \(k\in\hs(K)\), then the image of \(k\) in \(Q\) lies in \(\bar K\cap\Gamma=0\), so \(k\in Z\) and \(\xi_0(tkt^{-1})=\xi_0(k)=1\). Hence
\[\dim\omega^K=|Q/(\Gamma+\bar K)|=|\Gamma^\perp\cap\bar K^\perp|=|\Gamma\cap\bar K^\perp| ,\]
by the description of the characters of \(Q/\bar K\) and (Q2). The group \(\Gamma\cap\bar K^\perp\) maps injectively to \(\bar K^\perp/\bar K\), and its image is isotropic because \(\Gamma\subset\Gamma^\perp\). An isotropic subgroup of a finite group of order \(m^2\) with a nondegenerate alternating pairing has at most \(m\) elements. So \(1\le\dim\omega^K\le m\).

On the other hand, the centralizer \(C_K\) of \(\hs(K)\) in \(\tT(\A)\) is the inverse image of \(\bar K^\perp\), and it acts on \(\omega^K\) by right translations, with \(Z\) acting by \(\xi_0\) and \(\hs(K)\) trivially. This makes \(\omega^K\) a module over the twisted group algebra \(\mathcal A_K\) of \(\bar K^\perp/\bar K\), which is a matrix algebra of dimension \(m^2\) because the pairing on \(\bar K^\perp/\bar K\) is nondegenerate. Therefore \(m\) divides \(\dim\omega^K\). It follows that \(\dim\omega^K=m\) and that \(\omega^K\) is a simple \(\mathcal A_K\)-module. A nonzero invariant subspace of \(\omega\) contains nonzero vectors fixed by \(\hs(K)\) for all sufficiently small \(K\), hence contains \(\omega^K\) for all such \(K\). So \(\omega\) is irreducible.

The algebra \(\mathcal A_K\) is the Hecke algebra of the genuine functions on \(\tT(\A_f)\) which are bi-invariant under \(\hs(K)\), transform by \(\xi_0^{-1}\) under the center and have compact support modulo the center: such a function is supported in \(C_K\), by the computation in (a). The irreducible smooth representations with nonzero \(\hs(K)\)-fixed vectors correspond bijectively to the simple modules of this algebra \cite[2.10]{BZ76}. Since \(\mathcal A_K\) has only one simple module, \(\omega\) is, up to isomorphism, the only irreducible smooth genuine representation of \(\tT(\A)\) on which \(Z\) acts by \(\xi_0\). The restricted tensor product \(\bigotimes'_w\omega_w\) is such a representation.
\end{proof}

\subsection{The structure of \texorpdfstring{\(\cI\)}{I}}\label{ss:structI}
For a finite place \(w\) let \(\cI_w\) be the space of the functions \(y\colon\tH(F_w)\to\omega_w\) which are right-invariant under an open subgroup and satisfy \(y(tng)=\omega_w(t)y(g)\) for \(t\in\tT_w\) and \(n\in N(F_w)\). The group \(\tH(F_w)\) acts by right translation, and \(\cI_w\) is an admissible representation because \(\omega_w\) is finite-dimensional and \(B(F_w)\backslash H(F_w)\) is compact. For a complex place \(w\) the cover is split, \(K_{H,w}=\iota(K_{S,w}\times K_{S,w})\) is a maximal compact subgroup of \(H(F_w)\) with \(K_{S,w}=\mathrm{SU}(2)\), and \(\cI_w\) denotes the space of the smooth functions \(y\) on \(H(F_w)\) which are finite under \(K_{H,w}\) and satisfy \(y(tng)=\xi_{0,w}(t)y(g)\). It is a module for the Lie algebra \(\fh_w\) of \(H(F_w)\) and for \(K_{H,w}\).

Let \(\cI^\circ\) be the space of the functions in \(\cI\) which are finite under \(K_{H,\infty}=\prod_{w\mid\infty}K_{H,w}\), and \(\cB^\circ\subset\cB\) the algebra generated by the translations \(\rho(g)\) with \(g\in\tH(\A_f)\) or \(g\in K_{H,\infty}\) and by the operators \(\rho(X)\), \(X\in\fh_\infty\). Then \(\cI^\circ\) is a \(\cB^\circ\)-module. A \emph{submodule} of \(\cI^\circ\), or of \(\cI_w\), is a subspace invariant under these operators, respectively under the local ones.

\begin{lemma}\label{lem:struct}
\begin{itemize}
\item[\textup{(a)}] \(\cI^\circ\cong\bigotimes'_w\cI_w\) as a \(\cB^\circ\)-module, the restricted tensor product being taken with respect to the vectors fixed by \(\kappa^*(K_{H,w})\), which form a line for almost all \(w\). For every compact open subgroup \(K_f\) of \(\tH(\A_f)\) and every irreducible representation \(\tau\) of \(K_{H,\infty}\), the space of the \(K_f\)-fixed vectors of type \(\tau\) in \(\cI^\circ\) is finite-dimensional.
\item[\textup{(b)}] If \(w\) is finite, \(\cI_w\) has finite length and contains an irreducible submodule \(S_w\) which is contained in every nonzero submodule.
\item[\textup{(c)}] If \(w\) is complex, \(\cI_w\) is irreducible.
\item[\textup{(d)}] Any two nonzero submodules of \(\cI^\circ\) have a nonzero intersection.
\end{itemize}
\end{lemma}
\begin{proof}
(a) For \(y\in\cI\) and \(g\in\tH(\A)\) the function \(\tilde y(g)\colon t\mapsto y(tg)\) lies in \(\omega\), and \(y\mapsto\tilde y\) identifies \(\cI\) with the space of the smooth functions \(\tilde y\colon\tH(\A)\to\omega\) which are right-invariant under some compact open subgroup of \(\tH(\A_f)\) and satisfy \(\tilde y(tng)=\rho(t)\tilde y(g)\) for \(t\in\tT(\A)\), \(n\in N(\A)\). Identify \(\omega\) with \(\bigotimes'_w\omega_w\) by Lemma~\ref{lem:heis}(b). Then a pure tensor \(\bigotimes_wy_w\) defines such a function, \(g\mapsto\bigotimes_wy_w(g_w)\). By the Iwasawa decomposition a function \(\tilde y\) as above is determined by its restriction to a maximal compact subgroup, and if it is finite under \(K_{H,\infty}\) this restriction is a finite sum of products of local functions; so the map from the restricted tensor product is bijective. For odd \(w\) outside a finite set, \(\tH(F_w)=\tT_wN(F_w)\kappa^*(K_{H,w})\) and \(\tT_w\cap\kappa^*(K_{H,w})\supset s(T(\OO_w))\), so a vector of \(\cI_w\) fixed by \(\kappa^*(K_{H,w})\) is determined by its value at \(1\), which lies in the line of Lemma~\ref{lem:heis}(a). The last assertion follows from the admissibility of the modules \(\cI_w\).

(b) We use the notation and the references of the proof of Lemma~\ref{lem:jacquet}, for the group \(\tH(F_w)\). The modulus character of \(B\) is \(\delta(t(a,b))=|a|_w^2\), so \(\cI_w\) is the normalized principal series \(I(\chi)\) attached to the character \(\chi=\xi_{0,w}\delta^{-1/2}\) of \(Z_w\), that is, \(\chi(s(t(a,b)))=|a|_w^{-1/4}\) for \(a,b\in F_w^{\times4}\). The Weyl group of \(H\) has four elements; it acts on \(Z_w\) through the permutation and the simultaneous inversion of \(a\) and \(b\), and the four characters \({}^u\chi\), which take the values \(|a|_w^{\mp1/4}\) and \(|b|_w^{\mp1/4}\), are pairwise distinct. By the geometric lemma the normalized Jacquet module of \(\cI_w\) along \(N\) is glued from the four pairwise inequivalent irreducible representations \(i({}^u\chi)\). Every irreducible subquotient of \(\cI_w\) has a nonzero Jacquet module, and the Jacquet functor is exact; so \(\cI_w\) has length at most four. If \(W\) is a nonzero submodule, Frobenius reciprocity applied to the inclusion \(W\subset I(\chi)\) shows that \(i(\chi)\) is a quotient of the Jacquet module of \(W\). Since \(i(\chi)\) occurs only once in the Jacquet module of \(\cI_w\), two nonzero submodules cannot have zero intersection. Hence \(\cI_w\) has exactly one irreducible submodule, and every nonzero submodule contains it.

(c) Here \(\xi_{0,w}(t(a,b))=|a|_w^{3/4}\), and \(\iota\colon S(F_w)\times S(F_w)\to H(F_w)\) is surjective with \(\iota(h(x),h(x'))=t(xx',x'/x)\). The pullback of \(\cI_w\) by \(\iota\) is therefore the tensor product of two copies of the module of the \(K_{S,w}\)-finite functions on \(\SL_2(\C)\) with \(y(n\,h(x)g)=|x|_w^{3/4}y(g)\). This is the restriction to \(\SL_2(\C)\) of the principal series of \(\GL_2(\C)\) which is denoted \(\rho(\mu_1,\mu_2)\) in \cite[\S6]{JL}, with \(\mu_1\mu_2^{-1}(z)=|z|_w^{-1/4}=(z\bar z)^{-1/4}\). By \cite[Theorem~6.2]{JL} it is irreducible, since this character is not of the form \(z^p\bar z^q\) with integers \(p,q\) such that \(pq>0\); and it remains irreducible on restriction to \(\SL_2(\C)\), because the center acts by scalars. A tensor product of two irreducible admissible modules is irreducible.

(d) We first prove the following. \emph{Let \(M_1\), \(M_2\) be modules over algebras \(A_1\), \(A_2\), and suppose that \(M_j\) contains a simple submodule \(S_j\) with \(\operatorname{End}_{A_j}(S_j)=\C\) which is contained in every nonzero submodule of \(M_j\). Then every nonzero \(A_1\otimes A_2\)-submodule \(W\) of \(M_1\otimes M_2\) contains \(S_1\otimes S_2\).} Let \(x=\sum_{i=1}^rm_i\otimes n_i\) be a nonzero element of \(W\) with \(n_1,\dots,n_r\) linearly independent. The \(A_1\)-submodule of \(M_1^r\) generated by \((m_1,\dots,m_r)\) is not zero, so it contains a nonzero element \((s_1,\dots,s_r)\) of \(S_1^r\), because \(S_1^r\) meets every nonzero submodule of \(M_1^r\). Thus \(W\) contains the nonzero element \(\sum_is_i\otimes n_i\) of \(S_1\otimes M_2\). By the density theorem, an \(A_1\)-submodule of \(S_1\otimes M_2\) has the form \(S_1\otimes M_2'\) for a subspace \(M_2'\) of \(M_2\). For \(W\cap(S_1\otimes M_2)\) the subspace \(M_2'\) is a nonzero \(A_2\)-submodule, so it contains \(S_2\).

By (b), (c), Schur's lemma for irreducible admissible modules, and induction, it follows that for every finite set \(\Sigma\) of places the module \(M_\Sigma=\bigotimes_{w\in\Sigma}\cI_w\) contains an irreducible submodule \(S_\Sigma\) which is contained in every nonzero submodule. Now let \(W\), \(W'\) be nonzero submodules of \(\cI^\circ\). By (a) there is a finite set \(\Sigma\), containing the archimedean places, such that both contain nonzero elements of the form \(m\otimes y^\Sigma\), where \(m\in M_\Sigma\) and \(y^\Sigma\) is the tensor product of the chosen spherical vectors at the places outside \(\Sigma\). The spaces \(\{m\in M_\Sigma:m\otimes y^\Sigma\in W\}\) and \(\{m\in M_\Sigma:m\otimes y^\Sigma\in W'\}\) are nonzero submodules of \(M_\Sigma\); both contain \(S_\Sigma\). Hence \(W\cap W'\ne0\).
\end{proof}

\subsection{The product functions}\label{ss:product}
For a genuine function \(\beta\) on \(N_S(\A)T_S(F)\backslash\tS(\A)\), continuous with compact support, let \(\theta^S_\beta(g)=\sum_{\gamma\in B_S(F)\backslash S(F)}\beta(\gamma g)\). As in Lemma~\ref{lem:tor}, \(\langle u,\theta^S_\beta\rangle=\int c_u\bar\beta\) for a genuine square-integrable function \(u\) on \(S(F)\backslash\tS(\A)\). Hence the orthogonal complement of the series \(\theta^S_\beta\) consists of the functions whose constant term vanishes almost everywhere, that is, of the cuspidal functions; and a square-integrable function which is orthogonal to the cuspidal functions lies in the closure of the span of the \(\theta^S_\beta\). The cusp forms are dense in the space of square-integrable cuspidal functions, so the functions of Lemma~\ref{lem:rankone}(a) have this property.

\begin{lemma}\label{lem:product}
Let \(\varphi\), \(\varphi'\) be continuous genuine functions on \(S(F)\backslash\tS(\A)\) which are square-integrable, orthogonal to the cuspidal functions, right-invariant under compact open subgroups \(K_1\), \(K_1'\) of \(\tS(\A_f)\), and invariant under \(\hh(-1)_w\) for every place \(w\). There are a compact open subgroup \(K_H\) of \(H(\A_f)\) and a splitting \(\kappa_H\) of the cover over \(K_H\), depending only on \(K_1\) and \(K_1'\), with the following properties.
\begin{itemize}
\item[\textup{(i)}] \(\Omega=H(F)\cdot\iota(S(\A)\times S(\A))\cdot K_H\) is an open subgroup of \(H(\A)\), and \(H(F)\cap\iota(S(\A)\times S(\A))K_H=\iota(S(F)\times S(F))\).
\item[\textup{(ii)}] There is a unique genuine function \(e=e_{\varphi,\varphi'}\) on \(\tH(\A)\) which vanishes outside the inverse image \(\tilde\Omega\) of \(\Omega\) and satisfies
\[e\bigl(\gamma\,\ti(s,s')\,\kappa_H(k)\bigr)=\varphi(s)\,\varphi'(s')\qquad(\gamma\in H(F),\ s,s'\in\tS(\A),\ k\in K_H).\]
\item[\textup{(iii)}] \(e\) is continuous, left-invariant under \(H(F)\), right-invariant under \(\kappa_H(K_H)\), square-integrable, and \(e\in\Ltor\).
\item[\textup{(iv)}] The constant term \(L_e\) vanishes outside \(\tilde\Omega\), and \(L_e(\tau\,\ti(s,s')\kappa_H(k))=c_\varphi(s)\,c_{\varphi'}(s')\) for \(\tau\in T(F)\).
\item[\textup{(v)}] For \(g,g'\in S(F\otimes\mathbb R)\), \(\rho(\iota(g,g'))\,e_{\varphi,\varphi'}=e_{\rho(g)\varphi,\rho(g')\varphi'}\). If \(\varphi\) and \(\varphi'\) are smooth and all their derivatives by elements of the enveloping algebra of the Lie algebra of \(S(F\otimes\mathbb R)\) satisfy the hypotheses of the lemma, then \(e\) is smooth, and \(\rho(\iota(X,X'))\,e_{\varphi,\varphi'}=e_{\rho(X)\varphi,\varphi'}+e_{\varphi,\rho(X')\varphi'}\) for \(X,X'\) in this Lie algebra.
\end{itemize}
\end{lemma}
\begin{proof}
\emph{Choice of \(K_H\).} Let \(\Sigma\) be a finite set of finite places which contains \(\Lambda\) and the set \(\Sigma_2\) of Lemma~\ref{lem:field}(iii) (for \(n=2\) and \(\Sigma'=\emptyset\)), and such that \(K_1\) and \(K_1'\) contain \(\prod_{w\in\Sigma}K^0_w\times\prod_{w\notin\Sigma}\kappa^*(K_{S,w})\), respectively the same group with \(K'^0_w\) in place of \(K^0_w\); here \(K^0_w\), \(K'^0_w\) are compact open subgroups of \(\tS(F_w)\), which we take so small that they map injectively to \(S(F_w)\) and that their images do not contain \(-1\). For \(w\in\Sigma\) let \(K_{H,w}\) be the image of \(\ti(K^0_w\times K'^0_w)\) in \(H(F_w)\). The projection is injective on \(\ti(K^0_w\times K'^0_w)\), and \(\kappa_H\) is defined on \(K_{H,w}\) as the inverse map. The group \(K_{H,w}\) is compact and open, because \(\iota\) is an open map on the \(F_w\)-points, and it is contained in \(\iota(S(F_w)\times S(F_w))\). For finite \(w\notin\Sigma\) let \(K_{H,w}\) be the group \eqref{eq:Kw} and \(\kappa_H=\kappa^*\). Put \(K_H=\prod_wK_{H,w}\). We claim:
\begin{itemize}
\item[(1)] if \(k\in K_H\cap\iota(S(\A_f)\times S(\A_f))\), then \(\kappa_H(k)\in\ti(K_1\times K_1')\);
\item[(2)] if \(\gamma\in H(F)\cap\iota(S(\A)\times S(\A))K_H\), then \(\gamma\in\iota(S(F)\times S(F))\).
\end{itemize}
For (1) only the places \(w\notin\Sigma\) need an argument. An element \(\iota(k_1,k_2)\,t(A,B)\) of \(K_{H,w}\), with \(k_1,k_2\in K_{S,w}\) and units \(A,B\), has spinor norm \(AB\). If this is a square, then \(t(A,B)=\iota(h(x),h(x'))\) with units \(x\), \(x'\), so the element lies in \(\iota(K_{S,w}\times K_{S,w})\), where \(\kappa^*\circ\iota=\ti\circ(\kappa^*\times\kappa^*)\). For (2), the spinor norm of \(\gamma\) is represented by an element of \(F^\times\) which, at every place \(w\), lies in \(F_w^{\times2}U_w\) with \(U_w=\OO_w^{\times2}\) for \(w\in\Sigma\) and \(U_w=\OO_w^\times\) for the other finite \(w\). By Lemma~\ref{lem:field}(iii) it is a square, and the kernel of the spinor norm on \(H(F)\) is \(\iota(S(F)\times S(F))\).

(i) \(\Omega\) is the inverse image, under the spinor norm \(H(\A)\to I/I^2\), of the image of \(F^\times\prod_wU_w\), which is an open subgroup. The second statement is (2).

(ii) Every element of \(\tilde\Omega\) can be written as \(\zeta\gamma\,\ti(s,s')\kappa_H(k)\) with \(\zeta\in\mu_8\), and we must show that \(\zeta\varphi(s)\varphi'(s')\) depends only on the product. Suppose that \(\zeta\gamma\,\ti(s,s')\kappa_H(k)=\zeta_1\gamma_1\ti(s_1,s_1')\kappa_H(k_1)\). By (2), \(\gamma_1^{-1}\gamma=\iota(\delta,\delta')\) with \(\delta,\delta'\in S(F)\), and this holds in \(\tH(\A)\) for the rational lifts, because \(\ti\) is compatible with the rational points. Then \(k_1k^{-1}\in K_H\cap\iota(S(\A_f)\times S(\A_f))\), so by (1) \(\kappa_H(k_1k^{-1})=\ti(\kappa,\kappa')\) with \(\kappa\in K_1\), \(\kappa'\in K_1'\), and
\[\zeta\zeta_1^{-1}\,\ti(\delta s,\delta's')=\ti(s_1\kappa,\ s_1'\kappa').\]
The image of \(\ti\) meets \(\mu_8\) in \(\mu_4\), so \(\zeta_0=\zeta\zeta_1^{-1}\in\mu_4\), and \((\zeta_0\delta s,\delta's')\) differs from \((s_1\kappa,s_1'\kappa')\) by an element of the kernel of \(\ti\). By Lemma~\ref{lem:spin}(d) this kernel consists of the elements \((\zeta'a,\zeta'^{-1}a)\) with \(\zeta'\in\mu_4\) and \(a\) a product of elements \(\hh(-1)_w\) over a set of places. The function \((s,s')\mapsto\varphi(s)\varphi'(s')\) is invariant under these elements: it is genuine in both variables, and \(\varphi\), \(\varphi'\) are invariant under each \(\hh(-1)_w\) and under a compact open subgroup which contains \(\hh(-1)_w\) for almost all \(w\). Therefore \(\zeta_1\varphi(s_1)\varphi'(s_1')=\zeta_1\varphi(\zeta_0\delta s)\varphi'(\delta's')=\zeta\varphi(s)\varphi'(s')\).

(iii) Continuity and the invariance properties are clear from the definition, \(\tilde\Omega\) being open and closed. Put \(Y=\iota(S(\A)\times S(\A))K_H\). By (i), \(H(F)\backslash\Omega=\iota(S(F)\times S(F))\backslash Y\), and a Haar measure of the open subgroup \(Y\) is the image of the product of the Haar measures of \(S(\A)\times S(\A)\) and of \(K_H\). Hence, for a suitable constant \(c>0\) and every function \(\phi\ge0\) on \(H(F)\backslash H(\A)\),
\begin{equation}\label{eq:fubini}
\int_{H(F)\backslash\Omega}\phi(g)\,dg=c\int_{K_H}\int_{(S(F)\backslash S(\A))^2}\phi\bigl(\iota(s,s')k\bigr)\,ds\,ds'\,dk .
\end{equation}
For \(\phi=|e|^2\) the right side is \(c\,\vol(K_H)\,\|\varphi\|^2\|\varphi'\|^2\); so \(e\) is square-integrable. To prove that \(e\in\Ltor\) it suffices, by Lemma~\ref{lem:tor}, to show that \(\langle e,\eta\rangle=0\) for every \(\eta\in\mathcal L\) with \(L_\eta=0\) almost everywhere. By \eqref{eq:fubini}, for almost all \(k\) the function \(\eta_k(s,s')=\eta(\ti(s,s')\kappa_H(k))\) is square-integrable on \((S(F)\backslash S(\A))^2\), its constant term along \(N_S\times N_S\), which is \(L_\eta(\ti(s,s')\kappa_H(k))\), vanishes almost everywhere, and
\[\langle e,\eta\rangle=c\int_{K_H}\langle\varphi\otimes\varphi',\eta_k\rangle\,dk .\]
By the remark preceding the lemma, \(\varphi\otimes\varphi'\) lies in the closure of the span of the functions \(\theta^S_\beta\otimes\theta^S_{\beta'}\), and \(\langle\theta^S_\beta\otimes\theta^S_{\beta'},\eta_k\rangle\) is the integral of \(\beta\otimes\beta'\) against the conjugate of the constant term of \(\eta_k\), which is zero. Hence \(\langle e,\eta\rangle=0\).

(iv) Since \(N(\A)=\iota(N_S(\A)\times N_S(\A))\subset\Omega\), the function \(L_e\) vanishes outside \(\tilde\Omega\). The measure of \([N]\) is the product of those of \([N_S]\), so \(L_e(\ti(s,s')\kappa_H(k))=c_\varphi(s)c_{\varphi'}(s')\). By \eqref{eq:HTS} every element of \(H(F)\) is a product \(\tau\,\iota(\delta,\delta')\) with \(\tau\in T(F)\), and \(L_e(\tau g)=L_e(g)\) because \(e\) is left-invariant under \(\tau\), which normalizes \(N(\A)\) and preserves its measure.

(v) The archimedean elements commute with \(\kappa_H(K_H)\), and \(\rho(g)\varphi\), \(\rho(g')\varphi'\) satisfy the hypotheses with the same groups \(K_1\), \(K_1'\); this gives the first formula. The second follows by differentiation, the functions on the right being defined with the same pair \((K_H,\kappa_H)\).
\end{proof}

\subsection{Products of forms of the same type}\label{ss:same}
Let \(d\in F^\times\), and let \(\mathcal R^{(d)}\subset\Theta^{(d)}_S\) be the space of the residues \(\Res_{s=1/4}E_S(\,\cdot\,,s;P_s)\) of sections of \(I^{(d)}_S(s)\). If \(P_s\) is a section, then so are \(\rho(g)P_s\) for \(g\in\tS(\A_f)\) or \(g\in K_{S,\infty}\), and \(\rho(X)P_s\) for \(X\) in the Lie algebra of \(S(F\otimes\mathbb R)\); the residue of the Eisenstein series commutes with these operators. So \(\mathcal R^{(d)}\) is stable under them. Its elements are finite under \(K_{S,\infty}\). By Lemma~\ref{lem:rankone}(a),(d) they satisfy the hypotheses of Lemma~\ref{lem:product}, and every element of \(\Theta^{(d)}_S\) is a finite sum of functions \(\rho(g)\varphi\) with \(\varphi\in\mathcal R^{(d)}\) and \(g\in S(F\otimes\mathbb R)\).

\begin{proposition}\label{prop:gen}
Let \(\varphi,\varphi'\in\mathcal R^{(d)}\), let \(K_1\), \(K_1'\) be compact open subgroups of \(\tS(\A_f)\) fixing \(\varphi\) and \(\varphi'\), and let \(e=e_{\varphi,\varphi'}\) be the function of Lemma~\ref{lem:product}, formed with the pair \((K_H,\kappa_H)\) attached to \(K_1\), \(K_1'\). Then \(L_e\in\cI\), and there is \(B\in\cB\) with \(e=Be_0\).
\end{proposition}
\begin{proof}
\emph{The constant term.} By Lemma~\ref{lem:product}, \(L_e\) is smooth, genuine, right-invariant under \(\kappa_H(K_H)\), left-invariant under \(N(\A)\) and \(T(F)\), and it vanishes outside \(\tilde\Omega\), a set which is stable under left multiplication by \(B_*\). Let \(b=\hs(t(A^4,B^4))\) with \(A,B\in I\), and \(g=\tau\,\ti(s,s')\kappa_H(k)\in\tilde\Omega\) with \(\tau\in T(F)\). The element \(b\) is central in \(\tT(\A)\), and \(b=\ti(\hh((A/B)^2),\hh((AB)^2))\) by \eqref{eq:sixglobal}. By Lemma~\ref{lem:product}(iv) and Lemma~\ref{lem:rankone}(b),
\[L_e(bg)=c_\varphi\bigl(\hh((A/B)^2)s\bigr)\,c_{\varphi'}\bigl(\hh((AB)^2)s'\bigr)=\chi_d(A/B)\,\chi_d(AB)\,|A/B|_\A^{3/2}|AB|_\A^{3/2}\,L_e(g)=|A|_\A^3\,L_e(g),\]
because \(\chi_d(A/B)\chi_d(AB)=\chi_d(A^2)=1\). So \(L_e\in\cI\). For distinct square classes \(d,d'\), the same calculation introduces the nontrivial character \(\chi_{dd'}(AB)\). In that case \(L_e\in\cI\) implies \(L_e=0\).

\emph{The module generated by \(e\).} Let \(\mathcal V=\cB^\circ e\). By Lemma~\ref{lem:product}(v) and the stability of \(\mathcal R^{(d)}\), the space \(\mathcal V\) is contained in the span of the functions \(\rho(g)e_{\varphi_1,\varphi_1'}\), where \(g\in\tH(\A_f)\) and \(\varphi_1,\varphi_1'\in\mathcal R^{(d)}\) are fixed by \(K_1\), respectively \(K_1'\), so that all these functions are defined with the same group \(K_H\). So the elements of \(\mathcal V\) are smooth, they lie in \(\Ltor\), and so do their derivatives by elements of the enveloping algebra of \(\fh_\infty\). The map \(a\mapsto L_a\) is a homomorphism of \(\cB^\circ\)-modules from \(\mathcal V\) to \(\cI^\circ\), by the first part of the proof applied to the functions \(e_{\varphi_1,\varphi_1'}\), and it is injective by Lemma~\ref{lem:tor}. By Lemma~\ref{lem:struct}(a), \(\mathcal V\) is admissible: for every compact open subgroup \(K_f\) and every finite set of representations of \(K_{H,\infty}\), the space of the \(K_f\)-fixed vectors of these types in \(\mathcal V\) is finite-dimensional. The right translations are unitary. For \(X\in\fh_\infty\), the one-parameter group satisfies
\[
 \rho(\exp(tX))a-a=\int_0^t\rho(\exp(sX))\rho(X)a\,ds
\]
in \(L^2\), since \(a\) is smooth, \(\rho(X)a\in L^2\), and the right translations are strongly continuous there. Differentiating the invariant inner product at \(t=0\) gives \(\langle\rho(X)a,b\rangle=-\langle a,\rho(X)b\rangle\).

\emph{The module generated by \(e_0\).} The function \(L_{e_0}\in\cI\) is smooth and not zero (Proposition~\ref{prop:e0}(ii)). Expanding its right translates by \(K_{H,\infty}\) in a Fourier series on this compact group, we find an irreducible representation \(\tau\) of \(K_{H,\infty}\), with character \(\chi_\tau\), such that \(y_1=\rho(\alpha_\tau)L_{e_0}\ne0\), where \(\alpha_\tau=\dim(\tau)\,\bar\chi_\tau\). Then \(y_1\in\cI^\circ\), and \(W_0=\cB^\circ y_1\) is a nonzero submodule of \(\cI^\circ\).

\emph{Comparison.} Let \(\mathcal W=\{a\in\mathcal V:L_a\in W_0\}\), a submodule of \(\mathcal V\), and \(\mathcal W^\perp\) its orthogonal complement in \(\mathcal V\), which is a submodule because the scalar product is invariant. To obtain the algebraic splitting, take \(a\in\mathcal V\), choose a compact open \(K_f\) fixing it, and let \(\mathfrak t\) be the finite set of its \(K_{H,\infty}\)-types. By admissibility, \(\mathcal V_1=\mathcal V^{K_f}[\mathfrak t]\) is finite-dimensional. The orthogonal projection \(p_{\mathcal V_1}\) onto \(\mathcal V_1\) is the product of two commuting self-adjoint projections, the average over \(K_f\) and the sum of the isotypic projections for \(\mathfrak t\). Both preserve \(\mathcal W\). Indeed, each smooth vector has finite orbit under \(K_f\), and each \(K_{H,\infty}\)-finite vector has finite-dimensional orbit span under \(K_{H,\infty}\). Thus both averages of a vector in \(\mathcal W\) belong to its algebraic orbit span.

Project \(a\) onto \(\mathcal W\cap\mathcal V_1\) inside \(\mathcal V_1\), and write \(a=w+u\) with \(u\perp\mathcal W\cap\mathcal V_1\). For every \(b\in\mathcal W\), we have \(p_{\mathcal V_1}b\in\mathcal W\cap\mathcal V_1\), so \(\langle u,b\rangle=\langle u,p_{\mathcal V_1}b\rangle=0\). Hence \(u\in\mathcal W^\perp\), and positivity gives \(\mathcal V=\mathcal W\oplus\mathcal W^\perp\).

If \(\mathcal W^\perp\ne0\), its image under \(a\mapsto L_a\) is a nonzero submodule of \(\cI^\circ\), and by Lemma~\ref{lem:struct}(d) it meets \(W_0\): there is \(b\ne0\) in \(\mathcal W^\perp\) with \(L_b\in W_0\), that is, \(b\in\mathcal W\cap\mathcal W^\perp=0\). This is absurd. Hence \(\mathcal V=\mathcal W\), and in particular \(L_e=B'y_1\) for some \(B'\in\cB^\circ\). Put \(B=B'\rho(\alpha_\tau)\in\cB\). The operators of \(\cB\) commute with the constant term, so \(L_{Be_0}=B'\rho(\alpha_\tau)L_{e_0}=L_e\). Both \(e\) and \(Be_0\) are continuous functions in \(\Ltor\), by Lemma~\ref{lem:product}(iii) and Proposition~\ref{prop:e0}(i). By Lemma~\ref{lem:tor}, \(e=Be_0\).
\end{proof}

\subsection{Coefficients of the products}\label{ss:coeffprod}
\begin{lemma}\label{lem:coeffprod}
Let \(\varphi\), \(\varphi'\) be as in Lemma~\ref{lem:product}, let \(g,g'\in S(F\otimes\mathbb R)\), and \(\tilde e=\rho(\iota(g,g'))e_{\varphi,\varphi'}\). Then for every \(a\in F^\times\)
\[C_a(\tilde e)=\lambda_a(\rho(g)\varphi)\,\lambda_a(\rho(g')\varphi'),\]
where \(\lambda_a\) is defined by \eqref{eq:lambda}.
\end{lemma}
\begin{proof}
The function \(\tilde e\) is left-invariant under \(H(F)\) and satisfies \(\tilde e(\ti(s,s'))=\varphi(sg)\varphi'(s'g')\). Write \(m(a)_f=m(a)_F\,m(a)_\infty^{-1}\). Conjugation by \(m(a)\) multiplies the coordinates \(r_1,r_2\) of \(l(r_1,r_2)\) by \(a\). Using the left invariance under \(m(a)_F\) and the change of variable \(n\mapsto m(a)_F\,n\,m(a)_F^{-1}\), which preserves the measure of \([N]\) since \(|a|_\A=1\), we get
\[C_a(\tilde e)=|a|_f^{-1}\int_{[N]}\tilde e\bigl(n\,m(a)_\infty^{-1}\bigr)\,\psi_N\bigl(m(a)\,n\,m(a)^{-1}\bigr)\,dn .\]
For \(n=\iota(n(x),n(x'))\) we have \(\psi_N(m(a)nm(a)^{-1})=\psi(ax+ax')\), see \S\ref{sec:FG}. At each archimedean place, \(m(a)^{-1}=t(a^{-1},1)=\iota(h(a^{-1/2}),h(a^{-1/2}))\) with the same square root in both factors; so \(m(a)_\infty^{-1}=\iota(k_a,k_a)\) with the element \(k_a\) of \S\ref{ss:coeff}. Hence
\[C_a(\tilde e)=|a|_f^{-1}\int_{(F\backslash\A)^2}\varphi\bigl(n(x)k_ag\bigr)\,\varphi'\bigl(n(x')k_ag'\bigr)\,\psi(ax)\,\psi(ax')\,dx\,dx' ,\]
which is the product of \(\lambda_a(\rho(g)\varphi)\) and \(\lambda_a(\rho(g')\varphi')\).
\end{proof}

\begin{proposition}\label{prop:bilinear}
Let \(d\in F^\times\) and let \(\varphi,\varphi'\in\Theta^{(d)}_S\). There is a modulus \(\fm\) such that
\[\lambda_a(\varphi)\,\lambda_a(\varphi')=M(a)\,\lambda_1(\varphi)\,\lambda_1(\varphi')\qquad(a\in\cA(\fm)).\]
\end{proposition}
\begin{proof}
Write \(\varphi=\sum_j\rho(g_j)\varphi_j\) and \(\varphi'=\sum_k\rho(g_k')\varphi_k'\) with \(\varphi_j,\varphi_k'\in\mathcal R^{(d)}\) and \(g_j,g_k'\in S(F\otimes\mathbb R)\). By Proposition~\ref{prop:gen} there are \(B_{jk}\in\cB\) with \(e_{\varphi_j,\varphi_k'}=B_{jk}e_0\). Then \(\tilde e_{jk}=\rho(\iota(g_j,g_k'))B_{jk}e_0\) is of the form \(Be_0\) with \(B\in\cB\), and Proposition~\ref{prop:e0}(iii) gives a modulus \(\fm_{jk}\) with \(C_a(\tilde e_{jk})=M(a)C_1(\tilde e_{jk})\) for \(a\in\cA(\fm_{jk})\). By Lemma~\ref{lem:coeffprod}, \(C_a(\tilde e_{jk})=\lambda_a(\rho(g_j)\varphi_j)\lambda_a(\rho(g_k')\varphi_k')\). Let \(\fm\) be a modulus divisible by all \(\fm_{jk}\) and sum over \(j\) and \(k\).
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

\subsection{Proof of Theorem~\ref{thm:other}}
(i) Let \(\Psi_1,\dots,\Psi_m\) be a basis of \(V_0\). The restrictions \(\varphi_j=\Psi_j|_{\tS(\A)}\) lie in \(\Theta^{(d)}_S\), and \(\ell_a(\Psi_j)=\lambda_a(\varphi_j)\) for all \(a\in F^\times\) by Lemma~\ref{lem:coeffL}(i). For each pair \((j,k)\) Proposition~\ref{prop:bilinear} gives a modulus \(\fm_{jk}\) with \(\lambda_a(\varphi_j)\lambda_a(\varphi_k)=M(a)\lambda_1(\varphi_j)\lambda_1(\varphi_k)\) for \(a\in\cA(\fm_{jk})\). Let \(\fm\) be a modulus divisible by all \(\fm_{jk}\). Both sides of the asserted identity are bilinear in \((\Psi,\Xi)\), and they agree on the basis for \(a\in\cA(\fm)\).

(ii) Fix \(a\in\cA(\fm)\). If \(M(a)=0\), then (i) with \(\Xi=\Psi\) gives \(\ell_a(\Psi)^2=0\) for all \(\Psi\in V_0\), and \(\kappa(a)=0\) has the required property. Let \(M(a)\ne0\). If \(\ell_1\) vanishes on \(V_0\), then so does \(\ell_a\), again by (i) with \(\Xi=\Psi\), and either square root of \(M(a)\) will do. Otherwise choose \(\Xi_0\in V_0\) with \(\ell_1(\Xi_0)=1\) and put \(\kappa(a)=\ell_a(\Xi_0)\). By (i), \(\kappa(a)^2=M(a)\) and \(\ell_a(\Psi)\kappa(a)=M(a)\ell_1(\Psi)\), so \(\ell_a(\Psi)=\kappa(a)\ell_1(\Psi)\) for all \(\Psi\in V_0\).

(iii) The decomposition \(\Phi|_{\tS(\A)}=\sum_{d\in D}\varphi_d\) is Lemma~\ref{lem:types}(i), and by Lemma~\ref{lem:types}(iii) there are \(\Phi_d\in\Theta_L[d]\) with \(\Phi_d|_{\tS(\A)}=\varphi_d\). By Lemma~\ref{lem:coeffL}(i),
\[\ell_a(\Phi)=\sum_{d\in D}\lambda_a(\varphi_d)=\sum_{d\in D}\ell_a(\Phi_d),\qquad w_d=\lambda_1(\varphi_d)=\ell_1(\Phi_d).\]
Apply (ii) to the line \(V_0=\C\Phi_d\) for each \(d\in D\); this gives moduli \(\fm_d\) and numbers \(\kappa_d(a)\) with \(\kappa_d(a)^2=M(a)\) and \(\ell_a(\Phi_d)=\kappa_d(a)w_d\) for \(a\in\cA(\fm_d)\). Let \(\fm\) be a modulus divisible by all \(\fm_d\). The two last assertions are immediate: if \(M(a)=0\) all \(\kappa_d(a)\) vanish, and if \(w_d\ne0\) for exactly one \(d\) then \(\ell_a(\Phi)=\kappa_d(a)\ell_1(\Phi)\) with \(\ell_1(\Phi)=w_d\ne0\). \qed

\subsection{Proof of Theorem~\ref{thm:main}}
The equivalence of the two formulations of (T) is Lemma~\ref{lem:types}(ii). If \(\Phi\) satisfies (T) and (N), Theorem~\ref{thm:other}(i) for the line \(V_0=\C\Phi\) gives a modulus \(\fm_\Phi\) with \(\ell_a(\Phi)^2=M(a)\ell_1(\Phi)^2\) for \(a\in\cA(\fm_\Phi)\); dividing by \(\ell_1(\Phi)^2=W_\Phi(1)^2\) we obtain \eqref{eq:main}. The value at a ray generator is \eqref{eq:Mvalues}.

It remains to show that vectors with (T) and (N) exist. The space \(\Theta_L\) is not zero and is stable under right translations, so there is \(\Phi_0\in\Theta_L\) with \(\Phi_0(1)\ne0\). In the decomposition \(\Phi_0|_{\tS(\A)}=\sum_{d\in D}\varphi_d\) some \(\varphi_d\) is not zero, and by Lemma~\ref{lem:types}(iii) there is \(\Phi_d\in\Theta_L[d]\) with \(\Phi_d|_{\tS(\A)}=\varphi_d\). By Lemma~\ref{lem:coeffL}(ii) there are \(b\in F^\times\) and \(g\in\tS(\A)\) with \(\int_{F\backslash\A}\varphi_d(n(x)g)\psi(bx)\,dx\ne0\). Put \(\Phi'=\rho(g)\Phi_d\) and \(\Phi=\rho(r(b)_F)\Phi'\). By Lemma~\ref{lem:types}(iv), \(\Phi'\in\Theta_L[d]\) and \(\Phi\in\Theta_L[bd]\). Since \(\Phi'\) is left-invariant under \(r(b)_F\) and \(r(b)_F^{-1}n(x)r(b)_F=n(x/b)\),
\[W_\Phi(1)=\int_{F\backslash\A}\Phi'\bigl(n(x)r(b)_F\bigr)\psi(x)\,dx=\int_{F\backslash\A}\Phi'\bigl(n(x/b)\bigr)\psi(x)\,dx=\int_{F\backslash\A}\varphi_d\bigl(n(x)g\bigr)\psi(bx)\,dx\ne0 .\]
So \(\Phi\in\Theta_L[bd]\) and (N) holds. \qed

\subsection{Proof of Corollary~\ref{cor:ray}}
Recall that \(G_3(1,p)=\overline{G(1,p)}\) by \S\ref{ss:notation}. By Lemma~\ref{lem:types}(iv), \(\Phi^{(q)}\in\Theta_L[dq]\). By Lemma~\ref{lem:kubota}(a), \(\sigma_w(r(a),r(q))=(a,1)_{4,w}=1\) at every place, so \(r(a)_f\,r(q)_f=r(aq)_f\) and
\[\ell_a(\Phi^{(q)})=|a|_f^{-1/2}\,W_\Phi\bigl(r(aq)_f\bigr)=|q|_f^{1/2}\,\ell_{aq}(\Phi)\qquad(a\in F^\times).\]
For \(a=1\) this is \(|q|_f^{1/2}\ell_q(\Phi)\), and \(\ell_q(\Phi)^2=M(q)\ell_1(\Phi)^2=2G_3(1,q)\,\ell_1(\Phi)^2\ne0\) by Theorem~\ref{thm:main}. So \(\Phi^{(q)}\) satisfies (N), and \(\tau_{\Phi^{(q)}}(a)=\ell_{aq}(\Phi)/\ell_q(\Phi)=\tau_\Phi(aq)/\tau_\Phi(q)\). If \(p\) is a ray generator modulo \(\fm_\Phi\) of a prime ideal different from \((q)\), then \(pq\in\cA(\fm_\Phi)\), and by Theorem~\ref{thm:main} and \eqref{eq:Mvalues}
\[\tau_{\Phi^{(q)}}(p)^2=\frac{M(pq)}{M(q)}=\bigl(1+(p/q)_2\bigr)\,G_3(1,p).\]
This is \(2G_3(1,p)\) or \(0\) according as \((p/q)_2\) is \(1\) or \(-1\).

The symbol \((p/q)_2\) depends only on the ideal \((p)\) when \(p\equiv1\pmod{\fm_\Phi}\): a unit \(\varepsilon\equiv1\pmod{\fm_\Phi}\) satisfies \((\varepsilon,q)_{2,w}=1\) at all places \(w\ne(q)\), hence also at \((q)\) by the product formula. Choose \(x\in\OO\) with \(x\equiv1\pmod{\fm_\Phi}\) which is not a square modulo \(q\). The prime ideals in the ray class of \((x)\) modulo \(\fm_\Phi q\) have generators \(p\equiv x\pmod{\fm_\Phi q}\), and for them \((p/q)_2=-1\). So \(p\mapsto(p/q)_2\) is a nontrivial character of the group of ray classes modulo \(\fm_\Phi q\) which are trivial modulo \(\fm_\Phi\), and it takes the value \(-1\) on a set of primes of half the density of the primes with a ray generator modulo \(\fm_\Phi\). At these primes \(\tau_{\Phi^{(q)}}(p)^2=0\ne2G_3(1,p)\).

Suppose \(\mathfrak n\) is a modulus valid for \(\Phi^{(q)}\) and \((q)\nmid\mathfrak n\). Then \(\mathfrak l=\operatorname{lcm}(\mathfrak n,\fm_\Phi)\) is prime to \(q\). The preceding ray class argument gives a prime generator \(p\equiv1\bmod\mathfrak l\) with \((p/q)_2=-1\). At \(p\) the translated coefficient is zero, although \(2\,\overline{G(1,p)}\ne0\). This contradicts validity for \(\mathfrak n\). Since \(q\) can be chosen outside any prescribed finite set, no single modulus serves all such vectors. \qed

\subsection{Remarks and open questions}\label{ss:open}

\begin{remark}[The modulus]
The modulus \(\fm_\Phi\) of Theorem~\ref{thm:main} is not explicit. It is produced by Proposition~\ref{prop:e0}(iii) from the operator \(B\) of Proposition~\ref{prop:gen}, and the existence of \(B\) rests on Lemma~\ref{lem:struct}(d), which gives no control over the finite places at which the translations occurring in \(B\) are ramified. Corollary~\ref{cor:ray} shows that some dependence on \(\Phi\) is unavoidable: the modulus for \(\Phi^{(q)}\) must be divisible by \((q)\), although \(\Phi^{(q)}\) has the same level as \(\Phi\) outside \(q\).
\end{remark}

\begin{remark}[Signs for different types]
In Theorem~\ref{thm:other}(iii) the numbers \(\kappa_d(a)\), \(d\in D\), are square roots of the same number \(M(a)\), and we do not know whether they coincide. If they do, then \eqref{eq:main} holds for every \(\Phi\in\Theta_L\) with \(W_\Phi(1)\ne0\) and all \(a\in\cA(\fm_\Phi)\) for a suitable modulus \(\fm_\Phi\). The question can be reformulated in terms of a single vector. Let \(\Phi\) satisfy (T) and (N) and let \(q\) be a ray generator modulo \(\fm_\Phi\). By Corollary~\ref{cor:ray} the vector \(\Phi^{(q)}\) belongs to \(\Theta_L[dq]\) and \(\tau_{\Phi^{(q)}}(a)=\tau_\Phi(aq)/\tau_\Phi(q)\). For \(a\in\cA(\fm_\Phi)\) prime to \(q\) with \((p/q)_2=1\) for all primes \(p\) dividing \(a\) one has \(M(aq)=M(a)M(q)\), so that \(\tau_\Phi(aq)=\pm\tau_\Phi(a)\tau_\Phi(q)\); when \(M(a)\ne0\), the square roots attached to \(\Phi\) and to \(\Phi^{(q)}\) agree at \(a\) exactly when the sign is \(+\). If \(M(a)=0\), both roots vanish. Thus the coherence of the signs for the types \(d\) and \(dq\) is equivalent to the multiplicativity of \(\tau_\Phi\) on such pairs \((a,q)\). Our method determines \(\tau_\Phi(a)^2\) only.
\end{remark}

\begin{remark}[Types with a nonzero first coefficient]\label{rem:localtypes}
Let \(\mathcal N\) be the set of classes \(d\in F^\times/F^{\times2}\) for which \(\Theta_L[d]\) contains a vector satisfying (N). By Theorem~\ref{thm:main} it is not empty, and by Corollary~\ref{cor:ray} it contains \(dq\) whenever it contains \(d\) and \(q\) is a ray generator for a suitable modulus depending on \(d\). The proof of the existence statement shows more precisely that \(bd\in\mathcal N\) if and only if there is \(\Phi'\in\Theta_L[d]\) with \(\int_{F\backslash\A}\Phi'(n(x))\psi(bx)\,dx\ne0\): the vectors \(\Phi'\) and \(\Phi=\rho(r(b)_F)\Phi'\) correspond to each other. At every place of Proposition~\ref{app:types} precisely one class in \(F_v^\times/F_v^{\times2}\) has no Whittaker functional for the prescribed character. In the residue defining \(\Theta_S^{(d)}\), the local image of the rank-one intertwiner at \(v\) is the exceptional representation of type \(d_v\), by \eqref{eq:GK} and Lemma~\ref{lem:rankone}(b). A nonzero global Whittaker coefficient gives a nonzero local functional on that image by fixing the other tensor factors. Thus a class in \(\mathcal N\) avoids the excluded class at \(v\). Weak approximation realizes this excluded class by an element of \(F^\times\), so \(\mathcal N\subsetneq F^\times/F^{\times2}\). Whether all classes satisfying the local conditions occur globally remains open.

This obstruction accounts for the zero in Corollary~\ref{cor:ray} when \((q)\) is a comparison place and \(d\) is represented there by a unit. Indeed \(\Phi^{(q)}\) has nonzero first coefficient and local type \(dq\). Both unit types are generic by Proposition~\ref{app:types}, so the excluded type is \(dq\varepsilon\), where \(\varepsilon\) is any nonsquare unit at \((q)\). For a ray generator \(p\) of a different prime ideal, the translate by \(r(pq)_f\) has this excluded type precisely when \((p/q)_2=-1\).
\end{remark}

\begin{remark}[The descent]\label{rem:descent}
At each comparison place \(v\), Proposition~\ref{app:global} exhibits a nonzero global image of the supercuspidal summand of \(D_v\). The rational lift of \(-I_4\) imposes one restriction on this occurrence. If a source tensor has local eigenvalues \(\epsilon_w\) for \(c_w\), then \(\prod_w\epsilon_w=1\) is necessary for its descent to be nonzero. Thus an odd component at \(v\) requires an odd component elsewhere. The prepared vector of Proposition~\ref{prop:e0} is even at every place.
\end{remark}

\begin{remark}[Prime powers for a fixed modulus]\label{rem:restricted-series}
Let \(\Phi\) be as in Theorem~\ref{thm:main}. Choose a modulus imposing the conditions at the reference vector and the finitely many level conditions in Proposition~\ref{prop:e0}(iii) for the operators representing the product of the two copies of \(\Phi|_{\tS(\A)}\) in Propositions~\ref{prop:gen} and~\ref{prop:bilinear}. For each prime ideal in the identity ray class modulo the chosen modulus, fix one ray generator, and write \(\mathcal R\) for the free monoid on these generators. Put \(\gamma(d)=\overline{G(1,d)}\) for squarefree \(d\in\mathcal R\) and zero otherwise, with \(\gamma(1)=1\).

Normalize \(C_{\rm ref}(a)=C_a(f_{\rm ref})/C_1(f_{\rm ref})\). In the proof of Proposition~\ref{prop:sources}, take \(a=\prod_i p_i^{e_i}\) and expand the class of \(I_{v_i}\rho(s(t(p_i^{e_i},1,1)))\theta^\circ_{v_i}\) in the same four basis vectors of Lemma~\ref{lem:coinv}. The rational element that compares the resulting terms is still \(D(\prod_i p_i^{k_i})\), \(0\leq k_i\leq3\). All compensating units satisfy the same finite level conditions, independently of the \(e_i\). Thus \eqref{eq:kappa} holds with scalar \(C_{\rm ref}(a)\), by evaluation on the reference source. The transport in Proposition~\ref{prop:e0}(iii) uses one modulus for its finite data, and Lemma~\ref{lem:coeffprod} factors the product coefficient for every \(a\). For this choice of modulus the comparison gives \(\tau_\Phi(a)^2=C_{\rm ref}(a)\) throughout \(\mathcal R\).

In particular \cite[Theorem~2(i),(ii) and the calculation following its proof]{FG} yields the unconditional identities
\[
 \tau_\Phi(b^4a)^2=N(b)M(a)\quad (a\text{ squarefree}),\qquad
 \tau_\Phi(b^4p^2)^2=N(b)\gamma(p)^2 \quad(p\text{ prime}).
\]
The factor \(N(b)\) in both formulas is the square of the multiplier in
the Periodicity Theorem. Its representation-theoretic form is the Jacquet
module identity of Kazhdan and Patterson~\cite[Theorem~I.2.9(e)]{KP}.
Here \(b\in\mathcal R\) may share prime factors with \(a\) or \(p\).

For the full series the additional assertion required on \(\mathcal R\) is
\begin{equation}\label{eq:primepower-input}
 C_{\rm ref}(a)=\sum_{t^4de=a}N(t)\gamma(d)\gamma(e).
\end{equation}
A version of this assertion for a more restricted set of primes over \(\Q(\zeta_8)\) is proposed in \cite[Proposition~1]{Diag}. The right side of \eqref{eq:primepower-input} vanishes if some prime exponent is \(3\bmod4\). Otherwise write \(a=t^4u^2v\) with \(u,v\) coprime and squarefree. Substituting \(d=ud_1,\ e=ud_2,\ d_1d_2=v\) in the sum and applying \eqref{eq:gauss-product} gives \(N(t)\gamma(u)^2(u/v)_2M(v)\). Thus already the exponent pattern \(p^2q\) requires the mixed factor \((p/q)_2\). If \eqref{eq:primepower-input} holds on \(\mathcal R\), multiplication of absolutely convergent series gives
\[
    \sum_{a\in\mathcal R}\tau_\Phi(a)^2 N(a)^{-s}
       =Z_{\mathcal R}(4s-1)\,K_{\mathcal R}(s)^2,\qquad \Re(s)>1 ,
\]
where \(Z_{\mathcal R}(u)=\sum_{t\in\mathcal R}N(t)^{-u}\) and \(K_{\mathcal R}(s)=\sum_{d\in\mathcal R}\gamma(d)N(d)^{-s}\). Absolute convergence follows from \(|\gamma(d)|\leq1\) and \(Z_{\mathcal R}(\sigma)\leq\zeta_F(\sigma)\) for real \(\sigma>1\).
\end{remark}

\begin{remark}[The hypothesis on the field]
The assumption \(\mu_8\subset F\) enters the definition of the orthogonal cover in~\cite{FG}, the lift of the spin isogeny in \eqref{eq:six}, and invariance under \(\hh(-1)_w\). It gives \((-1/m)_4=1\), hence \(G_3(1,m)=\overline{G(1,m)}\), and it makes every quadratic character of \(F_w^\times\) trivial on \(\mu_4\), as used in \S\ref{sec:cusp}. All archimedean places of \(F\) are complex.
\end{remark}
\clearpage
\section{The Eckhardt--Patterson conjecture over \texorpdfstring{$\Q(\zeta_8)$}{Q(zeta8)}}\label{sec:refined}
We first prove the factorization of \(p(a)^2\) for admissible squarefree
integral indices \(a\), allowing prime divisors outside the ray in
Theorem~\ref{thm:main}. The proof evaluates a Whittaker coefficient of
the descent in two ways. Sections~\ref{ep:s1} and~\ref{ep:s2} identify
it with the square of a quartic theta coefficient and express it in
terms of \(p(a)^2\) in \eqref{ep:e3}. Unfolding the same coefficient
gives two terms at each odd prime dividing \(a\). Section~\ref{ep:s3} retains both terms and uses
rational translations to express their contributions at the place above
\(2\). Section~\ref{ep:s4} treats indices with no odd prime divisor.

In Section~\ref{ep:s5} we insert an auxiliary prime and average over its
quadratic residue symbols at the odd primes dividing \(a\). In this
average only the two terms that make the same choice at every odd
divisor survive. After division by the prescribed odd Gauss sums,
\(p(a)^2\) therefore depends only on the component of \(a\) at the place
above \(2\).
The resulting function gives the dyadic factor at valuations zero and
one. Nonvanishing in each admissible dyadic square class and the
transformation law under multiplication by squares then give the
factorization for every admissible \(r\).

Put $F=\Q(\zeta_8)$, $\pi=1-\zeta_8$, $\lambda=(\pi)$,
$K=F_\lambda$ and $\Sigma=\{\lambda\}\cup S_\infty$, where $S_\infty$ is the set of the two (complex) archimedean places of $F$. Use the trace
character $\psi$ and put $e_v=\psi_v^{-1}$. Write $G_v(b)$ for the Weil
index of the quadratic form $x\mapsto bx^2$ over $F_v$ with character
$e_v$. In the normalization of \cite[(7)]{EP} it is the oscillatory integral
\[
 G_v(b)=|2b|_v^{1/2}\int_{F_v} e_v(by^2)\,dy,
\]
where $dy$ is self-dual for $e_v$. For this field and character the
admissible sets are
\[
 X_v(e)=\{b\in F_v^\times:G_v(b)=1\},\qquad
 X(e)=\{r\in F^\times:r\in X_v(e)\text{ for all }v\}.
\]
This description follows at odd places from Eckhardt and Patterson
(EP)~\cite[Theorem~2.7]{EP} and at $\lambda$ from \S\ref{nv:s1}.
The two complex places impose no condition.

\paragraph{The coefficient \texorpdfstring{$p(r)$}{p(r)}.}
Let $S$ be a finite set of places containing $\Sigma$. Write
$\mathcal O_S$ for the ring of $S$-integers, $U_S=\mathcal O_S^\times$,
$D_S=\prod_{v\in S}F_v^\times$, $\|t\|_S=\prod_{v\in S}|t_v|_v$ and
$e_S=\prod_{v\in S}e_v$. In EP's convention the quartic Hilbert
symbol is $[x,y]_S=\prod_{v\in S}(x_v,y_v)_{4,v}^{-1}$.
For $0\ne r,c\in \mathcal O_S$ the arithmetic Gauss sum is
\[
 g_S(r,c)=\sum_{d\in(\mathcal O_S/c\mathcal O_S)^\times}
       \Bigl(\prod_{w\notin S,\,w\mid c}(d,c)_{4,w}\Bigr)e_S(rd/c).
\]
For $c\in U_S$ the sum is $1$. Let $\zeta_F^S$ be the Dedekind zeta
function with the finite Euler factors in $S$ omitted and put
$R_S=\Res_{z=1}\zeta_F^S(z)$. The Fourier coefficient with test
label $\xi\in D_S$ is the following normalized residue
\cite[p.~230]{EP}.
\[
 \rho_S(r,\xi)=\frac{1}{R_S}\Res_{s=1/4}
 \left(\zeta_F^S(1+4s)
   \sum_{c\in(\mathcal O_S\cap\xi D_S^4)/U_S^4}
          \frac{g_S(r,c)}{\|c\|_S^{1+s}}\right).
\]
Here $c$ is embedded diagonally and the series is continued from
$\Re(s)>1$. EP collect the coordinates with labels differing
by a square into the finite sum
\[
 p_S(r,1,\eta)=
    \sum_{\nu\in D_S^2/D_S^4}[\eta,\nu]_S^{-1}\rho_S(r,\eta\nu)
       \qquad(\eta\in D_S).
\]
For admissible $r$, the vector on the left, as $\eta$ varies, is a
multiple $P_S(r)\gamma_S(r,\cdot)$ of the phase vector determined by
the functional equation. The normalization of $\gamma_S$ is given
in \S\ref{ep:s1}. Now choose $S$ to contain every finite place at which
$r$ has nonzero valuation, so that $r\in U_S$. EP's Definition~2.10 is
\begin{equation}
 p(r)=2^{-|S|/2}P_S(r)
     =2^{-|S|/2}\frac{p_S(r,1,\eta)}{\gamma_S(r,\eta)}
       \qquad\bigl(\gamma_S(r,\eta)\ne0\bigr).              \label{ep:def-p}
\end{equation}
Here $|S|$ counts the complex places as well. The quotient is
independent of the test label by \cite[(37)]{EP}.
Adjoining a place where $r$ is a unit multiplies $P_S(r)$ by
$\sqrt2$ for the compatible phase choices, so \eqref{ep:def-p} is also
independent of $S$ \cite[Theorems~2.8--2.9]{EP}. For instance,
$S=\Sigma$ gives $p(1)=2^{-3/2}P_\Sigma(1)$, so the value at $1$
retains the normalization of the residues.
For $a\in F^\times$, choose a common $S$ with $a,r\in U_S$. Then
$P_S(a^4r)=P_S(r)$ by \cite[Theorem~2.9]{EP}, and \eqref{ep:def-p}
gives $p(a^4r)=p(r)$.

Two distinct primes in inverse nonidentity ray classes can have product $(r)$ with $r\equiv1\pmod{\fm_\Phi}$. Every $rx^2$ still has odd valuation at both primes. Thus the prime-generator hypothesis in Theorem~\ref{thm:main} excludes their entire global square class. The following assertion compares the coefficient across such classes.

\begin{theorem}\label{thm:ep-refined}
For these choices there are functions $A_v:X_v(e)\longrightarrow\C^\times$ satisfying \cite[Conjecture~2.11(i)--(ii)]{EP} such that
\[
                    p(r)^2=\prod_v A_v(r)\qquad(r\in X(e)).
\]
\end{theorem}
Part~(ii) prescribes $1$ at unit indices and the normalized quartic Gauss sum at admissible valuation-one indices at odd places. Part~(i) prescribes the ratios under multiplication by squares, including at $\lambda$. For each enlargement $S^{\prime}\supseteq\Sigma$ the required compatibility is
\[
 c_{S^{\prime}}(r,x)^2
 =\left(\prod_{v\in S^{\prime}}\frac{A_v(r)}{A_v(rx^2)}\right)
   \frac{G_{S^{\prime}}(rx)}{G_{S^{\prime}}(r)},
\]
where $G_{S'}(b)=\prod_{v\in S'}G_v(b_v)$ and $c_{S'}(r,x)$ records the
change of the phase vector under multiplication of $r$ by $x^2$. More
precisely, for $r\in\prod_{v\in S'}X_v(e)$ and $x,\eta\in D_{S'}$,
\[
 \gamma_{S'}(rx^2,\eta x)
     =c_{S'}(r,x)[\eta,x]_{S'}\,\gamma_{S'}(r,\eta).
\]
For rational $r\in X(e)$ and $x\in F^\times$, take $S'$ large enough
that $r,x\in U_{S'}$. Then the global multiplier is
$c(r,x)=c_{S'}(r,x)$, since $c_v(r,x)=1$ at every omitted place
\cite[(36), Definition~2.10]{EP}.

Proposition~\ref{prop:ep-source} realizes the product for each EP test label by a
descent with the same archimedean vector and the same spherical vectors at
all odd places. Only the source at $\lambda$ varies. Its proof uses the
Borel Jacquet calculation of \S\ref{odd:s1} at all odd places. The
spherical-line assertion in \eqref{odd:e1} is needed at just one of them.
The valuation-one formula
\eqref{odd:e3} is used at every odd divisor of the index.
The computation in \cite[\S\S3--5]{Loc41} checks its multiplier directly in the
degree-eight Siegel Levi. Appendix~\ref{app:ep-nonzero} proves the
nonvanishing required for the dyadic factor.
Write $\mathcal D\theta=f_\theta$ for the descent of Section~\ref{sec:FG}.

\subsection{The rank-one residue and the odd character}\label{ep:s1}
Write $R=\OO_\Sigma$, $U=R^\times$, $D=F_\Sigma^\times$,
$H_v(y,z)=(y,z)_{4,v}$ in the descent convention, and
$[y,z]=H_\Sigma(y,z)^{-1}$ in the EP convention. For $c\in D$
let $T_{\eta,s}(c)=\Phi_\Sigma(1,\eta)((c,1))$ be the test on
\cite[pp.~233--234]{EP}. Its product with $\|c\|_\Sigma^{1+s}$ is a
sum indexed by $\nu\in D^2/D^4$ such that $c=d\eta\nu$,
$d\in UD^4$. The summand is $[d,\eta\nu]^{-1}[\eta,\nu]^{-1}$.
Under $c\mapsto cb$, $b\in U$, change $d$ to $db$. Under the same
map with $b\in D^2$, change $\nu$ to $\nu b$. In the first case
isotropy of $UD^4$ gives the multiplier $[c,b]$. In the second
the multiplier is $[c,b]^{-1}=[c,b]$, since $b$ is a square
and two squares pair trivially.

For $0\ne r\in R$ and an EP test section $\Phi$ at $s$, write
\[
 \Psi_\Sigma(r,s,\Phi)=\zeta_F^\Sigma(1+4s)
   \sum_{c\in(R\setminus\{0\})/U} g_\Sigma(r,c)\,\Phi((c,1))
       \qquad(\Re(s)>1).
\]
Here $c$ runs over one generator of each nonzero ideal of $R$.
The series continues meromorphically in $s$ \cite[Theorem~1.3 and p.~230]{EP}. For
$\Phi=\Phi_\Sigma(1,\eta)$ the factor $\Phi((c,1))=T_{\eta,s}(c)$
already includes $\|c\|_\Sigma^{-1-s}$.

Put $h(y)=\diag(y,y^{-1})$ and
$w_c=\left(\begin{smallmatrix}0&-1/c\\c&0\end{smallmatrix}\right)$.
The left product of the Kubota sections at $h(b^{-1}),w_c$ has
multiplier $H_\Sigma(c,b)$. This cancels the preceding change and
gives the type-$1$ inducing law. Use the open-cell section
\[
 T_{\eta,s}(c)\,\mathbf1_{\mathfrak b}(t_\lambda)
       \prod_{v\mid\infty}(1+|t_v|_{\rm eucl}^2)^{-1-s}
       \qquad\text{at }s(w_c)n(t),
\]
with $\mathfrak b\subset\OO_K$ an ideal on which $\psi_\lambda$ is trivial.
Extend by zero at the complementary dyadic flag, use the spherical
section at infinity, and impose right compact invariance away from
$\Sigma$. For the gluing, remove the odd diagonal valuations by a
rational element using the principality of $R$. In an overlap
$h_F(d)\widetilde h(j^2)$ the valuations of $d$ at all odd places
are even. Thus $d=u\beta^2$, with $u\in U$, $\beta\in F^\times$,
and $\beta j$ is a unit at the odd places. Rational splitting and
the square--square law reduce the overlap to the two transformations
just checked. Denote the Eisenstein residue of this section at $1/4$
by $\varphi_\eta$.

Unfold its $a$th coefficient in absolute convergence, for
$0\ne a\in\OO_F$. Compact invariance and integrality of $a$ remove
the good compact additive coordinates, leaving $R\backslash F_\Sigma$.
Primitive bottom rows $(c,d)\in R^2$ modulo $U$ parametrize the
rational Borel cosets. The closed cell has zero nonconstant coefficient.
At an odd divisor of $c$, $d$ is a unit and the compact lift of the
matrix with this bottom row equals $(c,d)_{4,v}s(g)$, by the integral
lower-unipotent decomposition. If $c$ is a unit, an integral Bruhat
word has its section lift. At $\Sigma$, translation by $d/c$ in
the open-cell integral supplies $e_\Sigma(ad/c)$. Thus summing $d\bmod c$
gives $g_\Sigma(a,c)$ above, written $g_\Sigma(a,\varepsilon,c)$ in
\cite[Definition~1.1]{EP} for our fixed embedding
$\varepsilon:\mu_4(F)\hookrightarrow\C^\times$.
Indeed EP define their residue symbol by the local pairings in the
order $(c,d)_{v,\rm EP}$, which become $H_v(d,c)$. The translations
$d\mapsto d+c\xi$, $\xi\in R$, unfold to $F_\Sigma$.

On p.~237 of \cite{EP} the authors define their
local Gauss sum with $(\varpi,u)_{v,\rm EP}$. For a valuation-one
argument $a$ their prescribed factor, when $G_v(a)=1$, is therefore
\begin{equation}
 g_{3,v}(a)=q_v^{-1/2}\sum_{u\in k_v^\times}
                 H_v(u,a)^3\psi_v(u/a).
 \label{ep:e1}
\end{equation}
Here $k_v$ denotes the residue field and unit lifts are understood.
Reversing the additive character leaves the sum unchanged by
$u\mapsto-u$, since $-1$ is a fourth power. This check fixes which
of the two conjugate quartic sums occurs.

\paragraph{The phase vector in \eqref{ep:def-p}.}
Begin at $S=\Sigma$ with $D,U,[\ ,\ ]$ as above.
For $r,\eta,\eta'\in D$, put $a_h=\eta\eta'h$ and form the matrix
of the quartic functional equation at $s=1/4$, whose entries are
\[
 \begin{aligned}
 T_\Sigma(r;\eta,\eta')
  &=\left\|\frac{r}{\eta\eta'}\right\|_\Sigma^{1/4}
     [\eta,-\eta']\sum_{h\in U/U^2}[h,\eta'/\eta]\!
       \int_{D^2} e_\Sigma(-rt/a_h)[a_h,t]\,
                  \|t\|_\Sigma^{1/4}\,d^\times t .
 \end{aligned}
\]
The integral over the subgroup of squares is the oscillatory Mellin
integral with $d^\times t=\prod_{v\in\Sigma}dt_v/|t_v|_v$ and $dt_v$
self-dual for $e_v$. This is the matrix on p.~234 of \cite{EP}, using
the integral in their Definition~1.6. Its rows and columns are indexed by $D/D^4$. At an admissible $r$ it is Hermitian of rank one. Choose
$\gamma_\Sigma$ so that
\[
 T_\Sigma(r;\eta,\eta')
   =\delta_\Sigma(r)\gamma_\Sigma(r,\eta)
           \overline{\gamma_\Sigma(r,\eta')},\qquad
 \delta_\Sigma(r)\in\{1,-1\}.
\]
This fixes the magnitudes and relative phases of the coordinates.
For each admissible class of $r$ modulo $D^4$ there remains a common
factor of absolute value one. Rescaling $\gamma_\Sigma(r,\cdot)$ by
this factor rescales $P_\Sigma(r)$ by its inverse.

At each odd place $v$ fix a generator $\varpi$ of its prime ideal in
$\OO_F$, using the fact that $F$ has class number one. Write $r_v=u\varpi^j$ modulo
fourth powers, with $u$ a unit and $0\le j<4$.
Put $t=|\varpi|_v$ and
$g_i=\sum_{y\in k_v^\times}[\varpi,y]_v^i e_v(uy/\varpi)$
using unit lifts, where $[\ ,\ ]_v=(\ ,\ )_{4,v}^{-1}$. For admissible $r_v$ EP's odd-place normalization gives
\[
\begin{array}{c|cccc}
 j & 0 & 1 & 2 & 3 \\ \hline
 \gamma_v(r_v,1)       &1 &\sqrt2\,t^{1/8}&t^{1/4}&0\\
 \gamma_v(r_v,\varpi)  &t^{3/4}g_3&0&t^{1/2}g_1&\sqrt2\,t^{1/8}
\end{array}
\,.
\]
Other labels follow from
$\gamma_v(r_v,\beta b)=[\beta,b]_v^{-1}\gamma_v(r_v,\beta)$
for a unit $b$ or a square $b$, applied successively.
For $(r,r_v),(\eta,\beta)\in D_S\times F_v^\times$, the compatible
choice at $S'=S\cup\{v\}$ is
\[
 \begin{aligned}
 \gamma_{S'}((r,r_v),(\eta,\beta))=2^{-1/2}\bigl(
       &\gamma_S(r,\eta)\gamma_v(r_v,\beta)\\
       {}+{}&[(\eta,\beta),\varpi]_{S'}\,
       \gamma_S(r,\eta\varpi)\gamma_v(r_v,\beta\varpi)\bigr).
 \end{aligned}
\]
Thus the initial phases at $\Sigma$ specify the vectors used in
\eqref{ep:def-p} at every enlargement \cite[(31)--(33), Theorems~2.7--2.8]{EP}.
We give the odd-place descent integral in Appendix~\ref{app:ep-odd},
\S\ref{odd:s4}, and the computation of the dyadic ranks in
Appendix~\ref{app:ep-nonzero}, \S\ref{nv:s1}.

\subsection{The norm and the cardinality of the set of places}\label{ep:s2}
Set $A=|\Nm_{F/\Q}(a)|$. The coefficient $\lambda_a$ uses the
archimedean translate $k_a=h(a^{-1/2})$ and the multiplier
$|a|_f^{-1/2}=A^{1/2}$. In the archimedean integral
$n(t)k_a=k_a n(at)$ and $w_c k_a=h(a^{1/2})w_c$.
This contributes $A^{(1+s)/2}$ from the inducing character and
$A^{-1}$ from the additive change of variables. The dyadic integral
equals $\vol(\mathfrak b)$ since $a$ is integral. Consequently the normalized
coefficient, before residue, is
\[
   \vol(\mathfrak b)J_\infty(s)A^{s/2}\,
   \frac{\Psi_\Sigma(a,s,\Phi_\Sigma(1,\eta))}
        {\zeta_F^\Sigma(1+4s)} .
\]
Here $J_\infty(s)$ is the product of the two archimedean Fourier
transforms at index one, with the fixed Haar measures. Their values at
$1/4$ are positive by the Laplace integral of Gaussians for the spherical
section. The Euler factor is the one in \cite[Theorem 1.3 and p.~230]{EP}.
Taking residues commutes with the compact unipotent integral defining
$\lambda_a$. By the definition of $p_\Sigma(a,1,\eta)$ above and
linearity in the test section,
$\Res_{s=1/4}\Psi_\Sigma(a,s,\Phi_\Sigma(1,\eta))
 =R_\Sigma p_\Sigma(a,1,\eta)$. We obtain
\begin{equation}
 \lambda_a(\varphi_\eta)=C_0 A^{1/8}p_\Sigma(a,1,\eta),\qquad
 C_0=\frac{R_\Sigma\vol(\mathfrak b)J_\infty(1/4)}{\zeta_F^\Sigma(2)}\ne0 .
 \label{ep:e2}
\end{equation}
The exponent is $s/2$ at $s=1/4$, and $C_0$ is independent of both $a$
and $\eta$. The raw residue displayed on p.~234 of \cite{EP} incorporates
$R_\Sigma$ into the test coefficient. Keeping EP's Definition~2.1 fixes the
normalization used in EP's subsequent change-of-set formulas.

Let $a$ be squarefree and admissible, $j=v_\lambda(a)\in\{0,1\}$,
$k$ its number of odd prime divisors, and $Q$ the norm of its odd part.
Then $A=2^jQ$. By \cite[(37)]{EP},
$p_\Sigma(a,1,\eta)=\gamma_\Sigma(a,\eta)P_\Sigma(a)$.
On adjoining each odd divisor $v$ to $\Sigma$, the valuation-one line
of their Theorem 2.9 multiplies $P$ by $q_v^{1/8}$. At the enlarged
set $a$ is a unit of the ring of integers outside that set. Hence
Definition 2.10 gives
\[
      p(a)=2^{-(|\Sigma|+k)/2}Q^{1/8}P_\Sigma(a).
\]
Combining this with \eqref{ep:e2} and \eqref{src:e4} gives
\begin{equation}
 C_a(\mathcal D\theta_\eta)=\lambda_a(\varphi_\eta)^2
   =c_j^2\,2^k\gamma_\Sigma(a,\eta)^2p(a)^2,\qquad
 c_j=C_0\,2^{|\Sigma|/2+j/8}.                                  \label{ep:e3}
\end{equation}
This also covers $k=0$. For a squarefree index which is dyadically
admissible but has a negative odd sign, \eqref{ep:e2} with \cite[(37), (39)]{EP}
gives $C_a(\mathcal D\theta_\eta)=0$ directly.

\subsection{Rational transfer in the sum over the odd primes}\label{ep:s3}
Write $s_m(t)$ and $s_D(t)$ for the diagonal sections over
$m(t)=t(1,t,1)$ and $D(t)=t(t,t,t)$ in $\SO_7$ coordinates. Use
the corrected $w_*$ of \eqref{eq:corrected-w}. Let $I_v$ be the finite
local integral of Lemma~\ref{lem:stab}(a), with outer character $\psi_v$ of the first exchanged
variable, and $J_v$ the space of twisted coinvariants of \S\ref{sec:sources} in which its classes lie. Write
$H_v^*(a)=g_{2,v}(a)g_{3,v}(a)$, with $g_2$ defined by replacing
the exponent $3$ by $2$ in \eqref{ep:e1}. Both sums have absolute value one at a valuation-one argument, including
when $g_{2,v}(a)=-1$. Call $\theta\in\Theta_G$ an \emph{all-odd spherical source} if it is a finite sum of pure tensors whose component at every odd place $v$ is the spherical vector $\theta_v^\circ$ of $(\Theta1)$; below and in Appendices~\ref{app:ep-odd} and~\ref{app:ep-source} that vector is written $v_v^\circ$, or $v^\circ$ when the place is fixed. For such a source $\theta$, put
$K_a(\theta)= C_a(\mathcal D\theta)/\prod_{v\mid a,\,v\ne\lambda}H_v^*(a)$.
At squarefree admissible indices $g_{2,v}(a)=1$ at every odd divisor.

Write $a=\prod_{i=1}^k p_i$ for $k\ge1$, with one factor per odd
prime, and absorb the global unit and $\pi^j$ in one $p_i$. Denote
the unique odd prime of $p_i$ by $v_i$.
For a subset $E\subset\{1,\dots,k\}$, put $P=\prod_{i\in E}p_i$, $S=a/P$,
$c=S/P$, and let $b=a_\lambda$ be the image of $a$ in $K$. Use the section characters
$\alpha_v=e_v^{\rm root}\xi_v$, where $e_v^{\rm root}$
compares the upper-root torus lift with its diagonal section and $\xi_v$
compares conjugation by $w_*$ with the diagonal section. If $g_x=\ti(\hh(x),\hh(x))$ is
the product of the two spin lifts of $h(x)$, put
$d_v(x)=\alpha_v(x^2)g_xs_m(x^2)^{-1}$. The section characters
have rational product one and are trivial at complex places and on odd units.

We compute $d_w$ at every place $w$. In the pinned section $s_\#$ of
\S\ref{odd:s2}, the torus identities of \S\ref{odd:s4} give
\[
 e_w^{\rm root}(y)=(-1,y)_{8,w},\qquad
 \xi_w(y)=(y,-2)_{8,w},\qquad
 g_xs_\#(m(x^2))^{-1}=(2,x)_{4,w}(-1,x)_{8,w}.
\]
Indeed $h^S(y)=C_2(y)C_3(y)$, conjugation by $w_*$ scales the
coordinate root by $-2$, and $g_x=(2,x)_{4,w}C_2(x)^2$.
Thus $\alpha_w(y)=(y,2)_{8,w}$ in this section. At $y=x^2$
its value $(x,2)_{4,w}$ cancels $(2,x)_{4,w}$, giving
\[
                         d_w(x)=(-1,x)_{8,w}.
\]
This last identity holds also in the diagonal section. The coordinate
lifts agree on squares by (K2) of \S\ref{ss:orth}, and only lifts at
squares enter the change of section in $d_w(x)$.
Consequently $d_\lambda(\pi)=d_\lambda(u)=1$ for $u\in\OO_F^\times$,
and $d_\lambda(p)=(-1)^{(\Nm(p)-1)/8}$ for an odd prime generator
$p$, by reciprocity and the tame symbol at $(p)$.
At an odd divisor $v$ of $a$, take $x=a$ as uniformizer in \eqref{odd:e3}.
After extracting $q_v^3$ from the first coefficient and $q_v^{-3}$ from
the second, write $R_v$ for the sign of the second relative to the first.
In the pinned section $R_v=(-1,a)_{8,v}$ (\S\ref{odd:s4}).
Since $R_vd_v(a)=1$ at each odd divisor by \S\ref{odd:s4}, we get
$R(P)=\prod_{v\mid P,\,v\ne\lambda}R_v=d_\lambda(P)$, including
when $P$ contains $\pi$ or a global unit.

Start with the corrected unfolded integral
$|a|_f^{-1}\Lambda(\rho(w_*)\rho(m(a)_f)\theta)$.
By Lemma~\ref{lem:Lambda}, one can perform the finite integrations first and
then evaluate the remaining global linear functional through the $J_v$.
It suffices to treat one source tensor and then sum. At odd places
$w_*$ is integral; the scalar by which its lift acts on the spherical
vector is independent of $a$ and is incorporated in the common
functional. At an odd place away from $a$, the unit diagonal fixes the
vector and $[I_v v^\circ]=[v^\circ]$. At an odd divisor the two terms
of \eqref{odd:e3}, in the diagonal section of \S\ref{ss:orth} and after division by
$H_v^*(a)$, are
\[
 \alpha_v(a)\left(q_v^3[\rho(s_D(a))v^\circ]
               +R_v q_v^{-3}[\rho(s_D(a^{-1}))v^\circ]\right).
\]
Here the finite normalization is included and the uniformizer in
\eqref{odd:e3} is $x=a$. To check the choice of uniformizer, replace
$x$ by $xu$ with $u\in\OO_v^\times$. The translate by $T(x)=t(x,1,1)$ on the left of
\eqref{odd:e3} acquires $(x,u)_{8,v}$. On the right, $g_j(xu)=(u,x)_{4,v}^j g_j(x)$,
and each $D$-translate acquires $(x,u)_{8,v}^3$. Their combined
multiplier is $(u,x)_{4,v}(x,u)_{8,v}^3=(x,u)_{8,v}$.

For the term indexed by $E$ put $e_i=-1$ in $E$ and $e_i=+1$ otherwise.
At $v_i$ insert the unit $u_i=c/a^{e_i}$ on the right of
$s_D(a^{e_i})$. It fixes $v^\circ$. Multiplication of these sections
gives $(a^{e_i},u_i)_{8,v_i}^{-3}s_D(c)$. For $v_i\mid P$ we have
$u_i=S^2$ and gain $H_{v_i}(P,S)^3$. For $v_i\mid S$ we have
$u_i=P^{-2}$ and gain $H_{v_i}(S,P)^3$. Thus define
\[
 h(P,S)=\left(\prod_{v\mid P,\,v\ne\lambda}H_v(P,S)
              \prod_{v\mid S,\,v\ne\lambda}H_v(S,P)\right)^3 .
\]
Write $s_{D,{\rm o}}(c)=\prod_{v\nmid2,\ v<\infty}s_D(c)_v$. At
odd places away from $a$ these unit lifts fix the spherical class, so
the odd tensor of this term is the translate by $s_{D,{\rm o}}(c)$.
For fixed archimedean data let $\mathcal W(V,Z)$ denote the functional
of Lemma~\ref{lem:Lambda} on the odd and dyadic Jacquet classes, with
the archimedean exchange variables integrated. For rational $c$, with $|c|_\infty=\prod_{v\mid\infty}|c|_v$, one has
\[
 \mathcal W(\rho(s_{D,{\rm o}}(c))V,Z)
 =|c|_\infty^{-3}\mathcal W(V,\rho(s_D(c)_\lambda^{-1})Z).
\]
Indeed the diagonal section has rational product $D(c)_F$. At each
archimedean integration point $g_\infty$,
\[
 g_\infty s_{D,{\rm o}}(c)
    =D(c)_F D(c)_\infty^{-1}g_\infty s_D(c)_\lambda^{-1}.
\]
Rational conjugation preserves the unipotent quotient, its character
and its measure. Thus the inner Whittaker functional $\ell$ is invariant
under $D(c)_F$. By \cite[Proposition 2(i)]{FG} the Siegel constant term
on the complex scalar $cI_3$ gives
$\ell\circ\rho(D(c)_\infty^{-1})=|c|_\infty^{-3}\ell$; that is, $\omega(c)=|c|_\infty^{3}$ in Theorem~\ref{thm:FG}(e).
The group inverse at $\lambda$ acts on the dyadic class after its
local integration. The section law
$s_D(x)_\lambda s_D(y)_\lambda=(x,y)_{8,\lambda}^{-3}s_D(xy)_\lambda$
gives
\[
 s_D(c)_\lambda^{-1}=(-1,c)_{8,\lambda}\,s_D(c^{-1})_\lambda
                     =(-1,b)_{8,\lambda}\,s_D(c^{-1})_\lambda .
\]
The sign is the same for every $E$ because $c=a/P^2$.

Finally $\prod_i q_{v_i}^{3e_i}=|c|_\infty^3|c|_\lambda^3$ and
$\prod_i\alpha_{v_i}(a)=\alpha_\lambda(b)^{-1}$. This proves
\begin{equation}
 K_a(\theta)=\sum_E d_\lambda(P)h(P,S)L_{b,\theta}(S/P),             \label{ep:e4}
\end{equation}
\begin{equation}
 L_{b,\theta}(c)=|b|_\lambda^{-1}|c|_\lambda^3\alpha_\lambda(b)^{-1}
  \mathcal L\big(\rho(s_D(c)_\lambda^{-1})I_\lambda
       \rho(\wt w_{*,\lambda})\rho(s_m(b))\theta\big).             \label{ep:e5}
\end{equation}
In \eqref{ep:e5} $\mathcal L$ denotes the resulting linear functional on dyadic classes (not the Hilbert space $\mathcal L$ of \S\ref{ss:toral}); it includes the archimedean translate and integration
and the fixed odd spherical classes. For a finite sum read this tensor
by tensor. For the sources of Proposition~\ref{prop:ep-source},
both the odd classes and the archimedean functional are common to all
indices and all test labels. Smoothness gives
common local constancy in $b,c$ on these fixed valuation shells for
the finitely many source labels and their compact dyadic translates.

For example, let $a=\pi pq$ with $(p)$ and $(q)$ distinct odd primes.
Moving $\pi$ from $p$ to $q$ replaces $(P,S)=(\pi p,q)$ by
$(p,\pi q)$ in one mixed term of \eqref{ep:e4}, and replaces
$c=q/(\pi p)$ by $\pi^2 c$. For any $\Sigma$-unit $t$, the odd
components of $D(t^2)$ fix the spherical classes. Rational transfer
therefore gives
$\mathcal L\circ\rho(s_D(t^2)_\lambda^{-1})=|t|_\lambda^{-6}\mathcal L$.
The section law in the order $s_D(c)_\lambda s_D(t^2)_\lambda$
then gives
\[
 L_{b,\theta}(t^2c)=H_\lambda(t,c)^{-1}L_{b,\theta}(c),
 \qquad |t^2c|_\lambda^3|t|_\lambda^{-6}=|c|_\lambda^3 .
\]
For $t=\pi$, reciprocity gives
$\omega=H_{(p)}(p,\pi)H_{(q)}(\pi,q)=H_\lambda(\pi,c)^{-1}$.
The definition of $h$ gives $h(p,\pi q)=\omega^3 h(\pi p,q)$.
Since $\omega^4=1$ and $d_\lambda(\pi)=1$, the two expressions for the
mixed term agree. Interchanging the roles of $P$ and $S$ gives the
other mixed term, and the endpoint terms are unchanged. Redistributing
a global unit by $(P,S)\mapsto(Pu,S/u)$ gives the dyadic factor
$H_\lambda(u,c)$ by the same calculation with $t=u^{-1}$.
Reciprocity supplies its inverse in $h$, and $|u|_\lambda=1$.

\subsection{The case with no odd divisor}\label{ep:s4}
If $a=\pi^j u$ with $u\in\OO_F^\times$, all odd components of $m(a)$
fix the spherical source. Both $\alpha_\lambda(a)$ and $d_\lambda(a)$
are one by rational splitting. For $c=a$ or $a^{-1}$ all odd components
of $D(c)$ fix the same classes. On these inputs rational invariance
and the archimedean calculation of \S\ref{ep:s3} give
\[
 \mathcal L(\rho(s_D(c)_\lambda^{-1})\vartheta)
       = |c|_\infty^3\mathcal L(\vartheta)=|c|_\lambda^{-3}\mathcal L(\vartheta).
\]
Multiplication by the factor $|c|_\lambda^3$ in \eqref{ep:e5} thus gives
$L_{a,\theta}(a)=L_{a,\theta}(a^{-1})=C_a(\mathcal D\theta)$,
including $j=1$. Choose a fresh odd prime generator $Z$ as close as
needed to $u$ at $\lambda$ and set $z=\pi^jZ$. Such a generator
exists by the prime ideal theorem in ray classes. For admissible $a$,
$z$ is admissible by the quadratic Weil product formula, since
there is just one odd divisor. Also $d_\lambda(z)=1$.
The two terms of \eqref{ep:e4} at $z$ now give $K_z(\theta)=2C_a(\mathcal D\theta)$.
Choose a label with $\gamma_\Sigma(a,\eta)\ne0$. It is unchanged at
$z$ for sufficiently close arguments. Applying \eqref{ep:e3} with $k=1$ and
$k=0$ gives the exact comparison
\begin{equation}
                         \frac{p(z)^2}{g_{3,(Z)}(z)}=p(a)^2 .       \label{ep:e6}
\end{equation}
In particular the factor $2^{j/8}$ in $c_j$ is common to the two sides
at $a=\pi$, and the extra $2$ from the two terms is exhausted by
$2^k$. The empty set of prime divisors contributes one term to the
original integral.

\subsection{From squarefree indices to Conjecture 2.11}\label{ep:s5}
Write $B(a)=p(a)^2/\prod_{v\mid a,\,v\ne\lambda}g_{3,v}(a)$ for an
admissible squarefree index. In \eqref{ep:e4} insert a new prime generator $t$
with $t\equiv1\pmod{\lambda^N}$ for sufficiently large $N$ and prescribed signs
$\sigma_i=(t/v_i)_2$ of product one, where $(t/v_i)_2$ is the quadratic
residue symbol at the odd prime $v_i$ of $p_i$.
These prescriptions are achieved by the Chinese remainder theorem
and primes in ray classes. Ordered quartic reciprocity makes the two
possible assignments of $t$ give the same weight $\prod_{i\in E}\sigma_i$:
an old prime and $t$ on opposite sides contribute the cube of two
equal quartic symbols, hence their common square. Also $d_\lambda(t)=1$
and \eqref{ep:e5} is unchanged to the needed dyadic precision. Thus $K_{at}/2$
is the signed sum of the old terms. Here \eqref{ep:e4} applies to
every integral squarefree index with an odd divisor: its local
calculation uses both terms of \eqref{odd:e3} for any uniformizer.
For $\theta=\theta_\eta$, a nonidentity sign pattern has a negative
old sign at $at$, so \eqref{ep:e2} and \cite[(39)]{EP} give
$K_{at}(\theta_\eta)=0$. Use $K_a(\theta_\eta)$ itself for the
identity pattern. The character $\sigma\mapsto\prod_{i\in E}\sigma_i$ of
$\{\sigma\in\{\pm1\}^k:\prod_i\sigma_i=1\}$ is trivial exactly for
$E=\varnothing$ or the full set. Averaging therefore gives
$2^{1-k}K_a(\theta_\eta)$ for the sum of these two terms, also for $k=1$.
On an admissible index $g_{2,v}(a)=1$ at every odd divisor.
With $b=a_\lambda$ and $j=v_\lambda(a)$, \eqref{ep:e3} therefore gives
\[
  2c_j^2\gamma_\Sigma(b,\eta)^2 B(a)
   =L_{b,\theta_\eta}(b)+d_\lambda(b)L_{b,\theta_\eta}(b^{-1}).
\]
Here $b$ has identity complex components in $\gamma_\Sigma$, as permitted
by \cite[(33)]{EP}. The factor $2$ is $2^{1-k}2^k$.
For each admissible $b$ some test coordinate $\gamma_\Sigma(b,\eta)$
is nonzero. On the two compact valuation shells $j=0,1$, local constancy
in \eqref{ep:e5} and the finite family of tests give a common precision,
independent of $k$. Thus $B(a)$ depends only on $a_\lambda$ to that
precision. Equation~\eqref{ep:e6} includes $k=0$. Write $b=\pi^j b_0$. Every
admissible $b$ on these shells is represented to any prescribed
precision by $z=\pi^j Z$, with $Z$ an odd prime generator close to
$b_0$. Such generators exist by primes in ray classes. The dyadic Weil
index of $z$ is $+1$, and the quadratic Weil product formula gives
$+1$ at its sole odd divisor. We can thus write $B(b)$ on the entire
admissible part of the two shells.

Fix $x\in\OO_K^\times$. Choose distinct fresh odd prime generators
$P,Q,Z$ close to $x,b_0x,b_0$, respectively, and put
$S=\pi^j Q$, $r=PS$, $z=\pi^j Z$. After choosing $P$, impose
$(S/P)_2=g_{2,(P)}(P)$ when choosing $Q$, by the Chinese remainder
theorem and primes in ray classes. This gives the positive sign at
$(P)$ for $r$, and the Weil product formula gives the positive sign
at $(Q)$ since $r$ is dyadically in the square class of $b$.
All dyadic approximations below are made at the common precision
above, deepened for the translated source and the Hilbert symbols.

Let $\mathcal U$ be the sum of the two endpoint terms and $\mathcal M$ the sum of the
two mixed terms for $r$ in \eqref{ep:e4}, with source $\theta_\eta$.
For an auxiliary prime generator $t\equiv1\pmod{\lambda^N}$ with both old
signs $-1$, the preceding sign calculation gives
\[
 K_r(\theta_\eta)=\mathcal U+\mathcal M,\qquad
 \tfrac12 K_{rt}(\theta_\eta)=\mathcal U-\mathcal M=0 .
\]
In particular $K_r(\theta_\eta)=2\mathcal M$. Write
$A=H_{(P)}(P,S)$ and $A'=H_{(Q)}(S,P)$. The ordered product
formula gives $A'=A H_\lambda(x,bx)=A H_\lambda(b,x)^{-1}$, since $-1$ is a
fourth power. As $A^2=(S/P)_2$, the common cross factor is
$h=(AA')^3=g_{2,(P)}(P)H_\lambda(b,x)$.

The two mixed arguments $S/P,P/S$ have the prescribed dyadic values
$b,b^{-1}$ to the chosen precision. Write
$k_\lambda(x)=g_xs_m(x^2)^{-1}$. The section law gives
$s_m(b)g_x=k_\lambda(x)H_\lambda(b,x)^{-1}s_m(bx^2)$. Using
$d_\lambda(x)=\alpha_\lambda(x^2)k_\lambda(x)$ in \eqref{ep:e5}
therefore gives, for each of these two arguments $c$,
\[
 L_{bx^2,\theta_\eta}(c)
   =\frac{H_\lambda(b,x)}{d_\lambda(x)}L_{b,\rho(g_x)\theta_\eta}(c).
\]
The coefficient $d_\lambda(P)$ of the first mixed term is
$d_\lambda(x)$, and the coefficient $d_\lambda(S)$ of the second
is $d_\lambda(x)d_\lambda(z)$. Substituting and using the two
terms of \eqref{ep:e4} at the single odd divisor of $z$ gives
\[
 K_r(\theta_\eta)=2hH_\lambda(b,x)K_z(\rho(g_x)\theta_\eta).
\]
By the quadratic product formula for $P$,
$g_{2,(P)}(P)=G_\lambda(1)/G_\lambda(x)$. These Weil indices
are signs, so \cite[(8)]{EP} gives
$hH_\lambda(b,x)=G_\lambda(bx)/G_\lambda(b)$.

At this point the translated source occurs only through its global
descent. Indeed equivariance, \eqref{src:e1} and \eqref{src:e3} give
$\mathcal D(\rho(g_x)\theta_\eta)=[\eta,x]^2 E_{\eta/x}$
for any all-odd spherical preimage of $E_\eta$ to which
\eqref{ep:e4} applies. Choose $\eta$ with
$\gamma_\Sigma(bx^2,\eta)\ne0$. By \cite[Theorem~2.6(ii)]{EP},
\[
 \gamma_\Sigma(bx^2,\eta)
   =c_\lambda(b,x)[\eta,x]\gamma_\Sigma(b,\eta/x),
\]
since $[x,x]=1$. In \eqref{ep:e3} the two odd divisors of $r$
give $2^2$, while the one odd divisor of $z$ gives $2$ and the
mixed-term comparison gives the other $2$. The two sides contain
the same nonzero factor $[\eta,x]^2\gamma_\Sigma(b,\eta/x)^2$.
Canceling it yields
\begin{equation}
     B(bx^2)=c_\lambda(b,x)^{-2}
             \frac{G_\lambda(bx)}{G_\lambda(b)}\,B(b).            \label{ep:e7}
\end{equation}
Here $c_\lambda$ is EP's semilocal $c_\Sigma$ for a dyadic argument.
The complex Hilbert symbols are trivial and the complex arguments
are fourth powers. The cancellation uses no value of $p$.

There is a separate check for $x=u\in\OO_F^\times$. For squarefree
admissible $a$ with $a_\lambda=b$, \cite[(36), (38)]{EP} give
$p(au^2)^2=c_\lambda(b,u)^{-2}p(a)^2$. At each odd divisor of $a$,
substituting $y=u^2y'$ in \eqref{ep:e1} multiplies $g_{3,v}(a)$
by $(u,a)_{2,v}$. Their product is $(u,b)_{2,\lambda}$ by quadratic
reciprocity. The Weil product formula gives $G_\lambda(u)=G_\lambda(1)$,
since $u$ is a unit at all odd places and the complex factors are
constant. Thus \cite[(8)]{EP} identifies $(u,b)_{2,\lambda}$ with
$G_\lambda(bu)/G_\lambda(b)$, giving \eqref{ep:e7} directly for
these $u$.

\paragraph{The factors at valuations zero and one.}
At a finite place $v$, for $r\in X_v(e)$ and $x\in F_v^\times$ put
\[
 \Delta_v(r,x)=c_v(r,x)^{-2}\,\frac{G_v(rx)}{G_v(r)} .
\]
At $\lambda$ take the dyadic restriction of $c_\Sigma$ as in
\eqref{ep:e7}. By \cite[(33), Theorem~2.6(ii)]{EP}, complex
components do not affect $c_\Sigma$, since $\C^\times=\C^{\times4}$.
Take $A_v=\Delta_v=1$ at the complex places. The reciprocal of the
cocycle identity following \cite[Conjecture~2.11]{EP} gives
$\Delta_v(r,x)\Delta_v(rx^2,y)=\Delta_v(r,xy)$, since the Weil
quotients here are signs. For the stabilizer $x=-1$, choose $\eta$
with $\gamma_\Sigma(b,\eta)\ne0$. Since $-1=\zeta_8^4$, we have
$[\eta,-1]=1$, and \cite[(33)]{EP} gives
$\gamma_\Sigma(b,-\eta)=\gamma_\Sigma(b,\eta)$. Theorem~2.6(ii) of \cite{EP} then gives
$c_\lambda(b,-1)=1$. Also $G_\lambda(-b)=G_\lambda(b)$, so
$\Delta_\lambda(b,-1)=1$.

For an admissible integral squarefree $a$ write
$\mathcal G(a)=\prod_{v\mid a,\,v\ne\lambda}g_{3,v}(a)$, with empty
product one. The endpoint calculation above, including \eqref{ep:e6}
when $a$ has no odd divisor, gives $B(a_\lambda)=p(a)^2/\mathcal G(a)$.
In particular, if $a'$ is another such index in the same dyadic
square class, their valuations belong to $\{0,1\}$ and have the same
parity. Hence $a'_\lambda=a_\lambda x^2$ with $x\in\OO_K^\times$.
Equation~\eqref{ep:e7} gives
\[
 \frac{p(a')^2}{\mathcal G(a')}
   =\Delta_\lambda(a_\lambda,x)\frac{p(a)^2}{\mathcal G(a)} .
\]
This compares arbitrary odd divisors of $a$ and $a'$. Set
$A_\lambda(b)=B(b)$ for admissible $b$ with $v_\lambda(b)=0$ or $1$.
In each admissible square class Theorem~\ref{thm:ep-nonzero} supplies
a squarefree witness at which $B$ is nonzero. Every other $b$ in
that class of valuation zero or one differs from the witness by a unit
square, so \eqref{ep:e7} makes $A_\lambda(b)$ nonzero throughout.

At an odd $v$ set $A_v(b)=1$ in valuation zero and
$A_v(b)=g_{3,v}(b)$ in admissible valuation one, as required in (ii)
by \eqref{ep:e1}. For $u\in\OO_v^\times$, \cite[(36)]{EP} gives
$c_v(b,u)=1$. Since $G_v(u)=G_v(1)=1$ for the unramified character,
\cite[(8)]{EP} gives $G_v(bu)/G_v(b)=(b,u)_{2,v}$. This symbol is
one for $b$ a unit. In valuation one, substituting $y=u^2y'$ in
\eqref{ep:e1} gives $g_{3,v}(bu^2)=(b,u)_{2,v}g_{3,v}(b)$.
Thus at every finite place the prescribed values already satisfy
$A_v(bu^2)=\Delta_v(b,u)A_v(b)$ for all units $u$.

\paragraph{Extension by squares.}
Fix a uniformizer $\varpi_v$ at each finite place. Every $r\in X_v(e)$
has a unique expression $r=b\varpi_v^{2m}$ with $v(b)\in\{0,1\}$
and $m\in\mathbb Z$. The element $b$ is admissible by
\cite[Theorems~2.6(i), 2.7]{EP}. Set
\[
 A_v(r)=A_v(b)\Delta_v(b,\varpi_v^m).
\]
For $x=u\varpi_v^n$ the unit-square law and the cocycle identity give
\[
 A_v(rx^2)=A_v(b)\Delta_v(b,u\varpi_v^{m+n})
          =A_v(r)\Delta_v(r,x).
\]
This also proves independence of the uniformizer, by the uniqueness
of an extension satisfying this law. Theorem~2.8 of \cite{EP}
factors $c_{S'}$ for every enlargement $S'\supseteq\Sigma$ with the
chosen compatible phases. Multiplying the local laws over $S'$ gives
(i) with the specified Weil quotient.

For integral squarefree $a\in X(e)$, the definitions now give
$\prod_v A_v(a)=A_\lambda(a_\lambda)\mathcal G(a)=p(a)^2$.
For arbitrary $r\in X(e)$ choose $y\in F^\times$ generating the
fractional ideal $\prod_{v<\infty}\mathfrak p_v^{\lfloor v(r)/2\rfloor}$,
using class number one. Then $a=r/y^2$ is integral, squarefree
and admissible. The definition of $c(a,y)$ in \cite[Definition~2.10]{EP}
and the quadratic Weil product formula give
\[
 \prod_v A_v(r)
  =p(a)^2\,c(a,y)^{-2}\prod_v\frac{G_v(ay)}{G_v(a)}
  =c(a,y)^{-2}p(a)^2=p(r)^2 ,
\]
where the last equality is \cite[(38)]{EP}. This proves the product formula of Theorem~\ref{thm:ep-refined}.

\paragraph{The index $97$.} Theorem~\ref{thm:ep-refined} gives $p(97)^2=p(1)^2$. Since $97\equiv1\pmod{32}$, the $2$-adic logarithm on $1+4\Z_2$ gives $97=x^2$ for a fourth power $x$ in $\Q_2^\times$. By \cite[(33), Theorem~2.6(ii)]{EP}, $c_\lambda(1,x)=1$. At the four primes over $97$ the trace characters agree and the quadratic sums are $+1$. The roots $33,47,50,64$ of $X^4+1$ modulo $97$ yield two conjugate pairs of quartic characters. Since $\chi(-1)=1$, their four factors in \eqref{ep:e1} have product one. A direct evaluation of $p(97)$ would test the comparison across distinct global square classes.

\clearpage
\appendix
\section{The quartic orthogonal descent at split comparison places}\label{app:descent}
We study the universal local descent of \S\ref{ss:local-image} at auxiliary places of the number field $F\supseteq\Q(\zeta_8)$. At a finite place $v$ put $k=F_v$, $G=\SO_7(k)$ and $H=\SO_4(k)$, and use tildes for their inverse images in the eighth-Hilbert-symbol realization of Friedberg and Ginzburg \cite[\S2.1 and \S4.2, (24)--(28)]{FG}. The central kernel $C=\mu_8$ acts through the fixed faithful character $\epsilon$. In this appendix write $\psi=\psi_v^{-1}$ for the inverse of the local component of the global additive character. On the isotropic-line radical $U_R(k)$ put $\chi_R(u)=\psi(u_{14})=\psi_{R,v}(u)^{-1}$. We retain $U_R$ for the radical attached to the isotropic line. Write $\Pi=\Theta_v$ for the unramified local exceptional representation and set
\[
 D=J_{U_R(k),\chi_R}\Pi,\qquad K=\kappa^*(K_{H,v}),\qquad c=\kappa^*(-I_4).
\]
Here $J$ denotes unnormalized smooth coinvariants, so $D=D_v$ as defined in \S\ref{ss:local-image}. On the upper maximal unipotent $N=N_-N_+$ of $H$ put $\chi_{\spc}(l(r,s))=\psi(r-s/2)=\psi_{N,v}(l(r,s))^{-1}$. We take $v$ where $\psi$ has conductor $\OO_k$. By the compatibility of the splittings in Lemma~\ref{lem:spin}(d), \(c\) is the element \(c_v\) of \S\ref{ss:local-image}.

\begin{theorem}\label{app:main}
There is a finite Galois extension $E/F$ such that at all but finitely many places splitting completely in $E$ the universal local descent has a decomposition
\[
 D=D^+\oplus D^-=\theta\oplus\pi,\qquad D^\pm=\tfrac12(1\pm c)D .
\]
Here $\theta$ is the spherical exceptional representation of $\tH$ specified by the Friedberg--Ginzburg Borel constant term, and $\pi$ is irreducible supercuspidal. Both have multiplicity one. The dimensions of $J_{N,\chi_{\spc}}$ are respectively $3$ and $1$, and $\dim D^K=1$.
\end{theorem}

Here and below a \emph{comparison place} is a place splitting completely in the auxiliary extension \(E/F\) of \S\ref{app:places}, outside the finite set of dyadic places, places of bad integral data or ramified additive character, and places of small residue characteristic excluded in \S\ref{app:places} for the wave front calculation. The local theorem concerns the source of the descent maps. Their global images are treated in Proposition~\ref{app:global}.

\subsection{The actual cover and the choice of places}\label{app:places}
Use vectors $E_1,E_2,E_3,v_0,F_1,F_2,F_3$ with $(E_i,F_j)=\delta_{ij}$ and $(v_0,v_0)=1$. The character $e_i$ on the diagonal is the weight of $E_i$. The three coordinate cocharacters give $Y_G=\Z^3$. After the basis permutation in \cite[\S2.1]{FG}, the diagonal in $\SL_7$ is $(a,b,d,1,a^{-1},b^{-1},d^{-1})$. Restricting the standard torus cocycle $\prod_{i<j}(t_i,t'_j)_8$ gives a bisector $B$ with diagonal $-1$, strictly upper entries $1$ and strictly lower entries $-1$. Its quadratic form is $Q_G(y)=-\sum y_i^2$. Write $t(A,B)$ for the element scaling $E_2,E_3$ by $A,B$ and $F_2,F_3$ by their inverses. Thus the torus of $H$ uses the last two coordinates, with restricted bisector and section. Thus $Q_H(x,y)=-x^2-y^2$. We use $s$ for the resulting diagonal section. On either torus the commutator on coordinate cocharacters is the inverse quartic Hilbert pairing on each coordinate separately. The odd entries and the even coordinate sum of every coroot make both bisectors fair in the sense of \cite[\S2.7]{GG}.

\begin{lemma}\label{app:pinnings}
At all but finitely many places splitting completely in a finite Galois extension \(E/F\), the pinned cover of \(G\) has the unramified incarnation \((B,1)\). One can choose the identification so that for every \(y\in Y_G\) and a uniformizer \(\varpi\) the ordered valuation lift \(\mathbf s_y\) maps to \(s(y(\varpi))\) in the matrix realization. The same assertion holds for \(H\), with root parameters \(l(u,0)\) and \(l(0,-2u)\).
\end{lemma}
\begin{proof}
Work first with the algebraic extension by \(K_2\) pulled back from \(\SL_7\). In the ordered diagonal incarnation of its torus the multiplication factor is \(\prod_{i<j}\{t_i,t'_j\}\). Restriction gives the displayed bisector. Choose lifts of the coordinate basis in the second Brylinski--Deligne invariant. In the ambient torus a coordinate with entries \(a,a^{-1}\) is a product of adjacent coroots with parameter \(a\), inverting coroots if the entries occur in the opposite order. On multiplying their ordered lifts at \(a=\varpi\), each diagonal cocycle is a power of \((\varpi,\varpi)_8=(\varpi,-1)_8\). On an adjacent \(\SL_2\) the Steinberg lift differs from the diagonal lift only by a power of \((-1,\varpi)_8\), by the rank-one computation of Lemma~\ref{lem:kubota}(c) with the eighth Hilbert symbol. Both symbols are trivial when \(\mu_{16}\subset k\). Thus this choice of the ambient basis lifts gives the indicated matrix lifts. Changing any of the chosen algebraic basis lifts multiplies its evaluation at \(\varpi\) by \((b,\varpi)_8^{\pm1}\) for a fixed \(b\in F^\times\), since its possible lifts form an \(F^\times\)-torsor.

In these coordinates the pinned pullback is given by a pair \((B,\eta)\), where \(\eta:Y^{\rm sc}\to F^\times\) measures the discrepancy on the pinned coroot lifts~\cite[\S\S2.6--2.7]{GG}. For a fixed bisector the morphisms change this datum by the restriction of a homomorphism on \(Y\), acting on a basis lift by the symbol of its value with the argument of the cocharacter. For each of our two groups \(Y/Y^{\rm sc}\) has order two. In Smith normal form an extension of \(\eta^{-1}\) to \(Y\) therefore requires at most one square root. Choose such extensions and take \(E\) to be a Galois closure containing their basis values, eighth roots of those values and of the finitely many comparison constants \(b\), and \(\mu_{16}\). At a place splitting completely in \(E\) all the comparison symbols are trivial. Products and integral powers of the basis lifts at \(\varpi\) introduce only powers of \((\varpi,\varpi)_8\). This proves the asserted identity for every \(y\). Removing the finitely many places where the integral pinnings or the extension data have bad reduction gives the unramified comparison. The identifications respect the canonical unipotent splittings.
\end{proof}

For the source, $Y_{Q,8}=4\Z^3$. Its modified simple coroots are $4(e_1-e_2)$, $4(e_2-e_3)$ and $4e_3$, a basis of this lattice. The unramified exceptional character with exponent $\nu=(3/4,1/2,1/4)$ is therefore unique for the given genuine character. Indeed, the coroot values on $\varpi$ determine it on the valuation lattice and it is trivial on the split central units. After removing $|\cdot|^\nu$ this is the distinguished torus character in \cite{KOW}. Indeed in the fair $(B,1)$ model $J=8Y+Y^{\rm sc}_{Q,8}=Y_{Q,8}$, so all the integers $k_i$ in the distinguished-character formula \cite[\S2.3, (5)]{Ga} equal one. On basis lifts of the central lattice the character is one, and products introduce no phases on the lattice $4Y$. This verifies the torus input for the actual exceptional source in \cite{FG}. The cover is tame, has trivial \(\eta\) in this incarnation, and \(16\mid q_v-1\). 

For the wave front calculation in \S\ref{app:wh} we check the three hypotheses of \cite[\S\S2.6--2.8]{KOW}. Write \(p\) for the residue characteristic of \(v\) and \(e(v)=\ord_v(p)\). For Hypothesis~2.10, the defining representation of \(\SO_7\) has faithful differential and dimension seven. Thus \(p-1>7e(v)\) ensures convergence of the exponential on \(\mathfrak g_{0^+}\) by \cite[Lemma~3.2]{BM}. For Hypothesis~2.14, DeBacker's conditions hold in sufficiently large residue characteristic for the fixed absolute root datum of split \(\SO_7\) \cite[\S4.2]{DeB}. For Hypothesis~2.17, the form \((X,Y)\mapsto\operatorname{tr}(XY)\) on \(\mathfrak{so}_7(k)\) is symmetric, invariant and nondegenerate in characteristic zero. Since \(e(v)\leq[F:\Q]\), the first two conditions exclude only finitely many places. Chebotarev supplies infinitely many remaining places. In what follows \(v\) is one of them.

\subsection{A single Borel Jacquet module and the supercuspidal part}\label{app:ordinary}
Use $B_H=T_H N$ for the upper Borel of $H$, writing $r_B$ for its normalized Jacquet functor. Write $d=e_1$, $a=e_2$, $b=e_3$. Then $N_-=U_{a-b}$ and $N_+=U_{a+b}$. Let $V_2$ be the radical of the parabolic stabilizing $\langle E_2,E_3\rangle$. Its Levi in coordinate order $(a,b,d)$ is $M_2=\GL_2\times\SO_3$. The group $S$ generated by $U_{\pm(a-b)}$ is the derived $\SL_2$ of the first factor. Write $\psi_d$ for the nontrivial short-root character.

\begin{lemma}\label{app:one}
As representations of the inverse image of $S$,
\[
 J_{N_+}D\simeq J_{U_d,\psi_d}(J_{V_2}\Pi).
\]
Consequently $J_ND$ is the maximal-unipotent quotient upstairs for the character supported only on the short simple root, in the order $(a,b,d)$. For every subquotient $V$ of $D$,
\[
 J_NV=0\quad\Longrightarrow\quad J_{N_+}V=J_{N_-}V=0 .
\]
\end{lemma}
\begin{proof}
Use root labels for groups generated by the indicated roots. Put
\[
 Z_0=\langle d+a,d+b,a+b\rangle,\quad Z=\langle Z_0,d\rangle,\quad
 X=\langle d-a,d-b\rangle,\quad Y'=\langle a,b\rangle .
\]
The group $ZX=U_R(k)N_+$. Modulo $Z_0$ the group generated by $Z,X,Y'$ is Heisenberg. The two paired brackets land in $U_d$ with nonzero coefficients, the cross brackets vanish, and $[U_a,U_b]\subset Z_0$. The $S$-action preserves the polarizations and fixes the central character. On the two polarizations it is the standard two-dimensional action and its dual. This follows from the root strings, or from the action of the Levi on the coordinate plane. By the smooth Stone--von Neumann theorem \cite[Chap.~2]{MVW} the module with this central character is a Schrödinger representation tensored with a multiplicity space. In that model the extension to $S$ is by linear change of variables. Integration and evaluation at zero, which realize the two lines of trivial polarization coinvariants, are $S$-invariant since the determinant is one. The residual multiplicity space therefore has the same action of the actual cover of $S$ on both sides. Thus the quotient for $ZX$ is the one for $ZY'$ with character supported on $d$.

The abelian group $A=\langle a-d,b-d\rangle$ normalizes the latter datum. The action of $S$ is transitive on its nonzero characters. Use the representative with a single nonzero coefficient on $b-d$. In the order $(a,b,d)$ the resulting group $AZY'$ has all positive roots except $a-b$ and character supported on $b-d,d$. The torus scales these two coefficients independently. This is $u_{12}=0$ with character $\psi(u_{23}+u_{34})$, proved zero locally in \cite[p.~1929]{FG}. The abelian localization lemma \cite[Lemma~4.5]{GGS} shows that $A$ acts trivially on the quotient for $ZY'$. The group $AZY'$ is $V_2U_d$ and the character is trivial on $V_2$. This proves the first assertion. Taking $N_-$-coinvariants gives the second by transitivity.

By the geometric lemma $J_{V_2}\Pi$ is a subquotient of a finite filtration by principal series of $\widetilde M_2$ with finite-dimensional torus data. On restriction to the preimages of $S$ and $\SO_3$ these series pull back to principal series on their product, since the two lifted factors commute by uniqueness of the root splittings and $S$ acts transitively on the flags of $\GL_2$. A composition series of the restricted torus fiber gives products of the two principal series. Taking $U_d,\psi_d$ on the second factor leaves a finite-dimensional space by the two Bruhat cells in rank one. Hence $J_{N_+}D$ restricted to $\widetilde S$ has finite length and every simple subquotient has toral cuspidal support. Each has nonzero $N_-$-coinvariants by the cuspidal support theorem for covers \cite[\S3]{KS}, \cite[\S\S3.20--3.24]{BZ76}. Exactness now gives the claim for $N_+$. For the other radical interchange $E_3,F_3$ and change the signs of $E_1,F_1,v_0$. This isometry has determinant one and preserves $U_R(k),\chi_R$.
\end{proof}

\begin{proposition}\label{app:borel}
The normalized $r_BD$ is an irreducible genuine torus representation of dimension $16$. The Borel adjunction gives a quotient $p_\theta:D\twoheadrightarrow\theta$ with $J_N\ker p_\theta=0$. There is a canonical Bernstein decomposition $D=\theta\oplus D_{\rm cusp}$, with every irreducible subquotient of $D_{\rm cusp}$ supercuspidal, and $\dim D^K=1$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:jacquet}(a) identifies the normalized Borel Jacquet module of \(\Pi\) with a single irreducible torus representation of exponent \(w_{\rm long}\nu\), with \(w_{\rm long}\) the longest Weyl element; see also \cite{GaoKL}. For any standard Levi the geometric lemma puts the cuspidal support of every simple subquotient of the normalized Jacquet module on the torus. Each subquotient therefore survives the Levi Borel functor. Exactness and transitivity give length one, and adjunction identifies the Jacquet module with the simple submodule of the negative Levi principal series.

Apply this to the Levi with only the short root in Lemma~\ref{app:one}. Its two Gao lattices are $4\Z^3$ and $4\Z e_d$. The shifted reflection sends the short coordinate $j$ to $2-j$ and fixes the others. Its differences lie along $e_d$, so the two free-orbit bounds agree. For each of the $16$ values of the other two coordinates modulo four there is one free orbit $\{0,2\}$, with $1,3$ fixed. Thus $\dim J_ND=16$ by \cite[Thm.~3.14]{Ga}. For $\widetilde T_H$ the radical of the commutator consists of fourth powers in each coordinate. The tame Hilbert pairing is perfect and $|k^\times/k^{\times4}|=16$. The covering-torus Stone--von Neumann theorem gives dimension $16$ for every irreducible genuine representation. A simple submodule of the $16$-dimensional $r_BD$ therefore exhausts it.

Write $\lambda=r_BD$. The adjunction map $D\to i_B^H\lambda$ is nonzero. Its image has only torally supported constituents and its Jacquet module is a quotient of the simple $\lambda$, so its image is simple. The central character can be read off without transporting the torus through root exchange. Fix the data away from $v$ in a nonzero Borel constant term supplied by Theorem~\ref{thm:FG}(b), evaluating after a translate if needed. This gives a nonzero linear functional on $J_ND$. On $s(t(A^4,B^4))$ its unnormalized multiplier is $|A|^3$ and $\delta_B^{1/2}=|A|^4$ there. Thus the central character of $\lambda$ on these lifts is $|A|^{-1}$. The regular negative exceptional principal series with this datum has unique simple submodule $\theta$. Its Jacquet module is $\lambda$, hence $J_N\ker p_\theta=0$. Lemma~\ref{app:one} and exactness show that every simple subquotient of the kernel is supercuspidal. The decomposition of the entire smooth category \cite[Thm.~3.9]{KS} separates the kernel from $\theta$.

For the spherical assertion, any nonzero fixed vector in the kernel generates a cyclic module with an irreducible spherical quotient. Its Borel Jacquet module would vanish by exactness. Here \(K_{H,v}=H(\OO_k)\): the obstruction to lifting an integral point to \(\mathrm{Spin}_4\) is its integral spinor norm in \(H^1(\OO_k,\mu_2)=\OO_k^\times/\OO_k^{\times2}\), and the integral diagonal torus represents each such class. Also \(16\mid q_v-1\) by Lemma~\ref{app:pinnings}. On this unramified cover a spherical irreducible is a subquotient of an unramified principal series by the metaplectic Satake isomorphism \cite[Thm.~10.1]{Mc}, and therefore has toral support. This is a contradiction. The exceptional quotient has one spherical line.
\end{proof}

\subsection{The split Whittaker quotient and the involution}\label{app:wh}
Write $W=J_{N,\chi_{\spc}}D$. We first explain why $c$ acts nonscalarly on $D$. This part also works at an odd unramified place with $\mu_8\subset k$ and the fixed integral data, without the smallness theorem below.

The first root exchange in \cite[\S4.2.2]{FG} replaces $X_1=U_{d-a}$ by $Y_1=U_a$. The common subgroup consists of the other six roots of $U_R(k)N$. Its character has coefficients on $d,a-b,a+b$. The commutator $[X_1,Y_1]$ pairs nondegenerately through $U_d$, and its higher term in $U_{d+a}$ has zero coefficient. After the exchange the group has the seven positive roots for the grading $(2,2,0)$, namely all positive roots except $d-a,b$. This is the even neutral quotient for the split orbit $(3,3,1)$. To see that the exchange intertwines $c$, take its action on the Schrödinger variable to be $\phi(t)\mapsto\phi(-t)$ because $c$ negates both root parameters. Evaluation and integration are both invariant, so the same operator on the multiplicity space acts on the two quotients.

For the neutral datum, the primitive form $(x,f^2y)$ on the top vectors $E_1,E_2$ of the two length-three chains is $\diag(-1/4,1/4)$. For example, in the ordered basis above, with $E_{ij}$ the elementary matrix, one can take
\[
 f=(E_{54}-E_{41})/2+(E_{32}-E_{67})/2+(E_{63}-E_{72})/4 .
\]
Changing the sign of the first coefficient leaves the primitive form unchanged and gives the other choice of short-root sign. The Jordan ranks are $4,2,0$. The split $\SO_2$ of the primitive plane acts on its three chain levels and fixes the remaining line. This torus $T_0$ preserves the grading and the character. The element $c$ interchanges the two isotropic lines of the primitive plane, acting as $\diag(1,-1)$ on $E_1,E_2$. Thus conjugation by $c$ inverts $T_0$ downstairs. The cocharacter of $T_0$ has weights $1,-1$ each three times and $0$ once, and is conjugate over $k$ to $(1,1,1)$ up to signs. Consequently its lifts $T(x)$ on $W$ satisfy
\[
 [T(x),T(y)]=(x,y)_8^{-6}=(x,y)_4^{-3}
\]
with the genuine embedding understood. In particular $\dim W\ge4$ whenever $W\ne0$, as one sees in finite dimension by taking determinants of a pair with primitive fourth-root commutator. By \cite[Lemma~4]{FG} there is a nonzero global functional. Its restriction to one local tensor factor, fixing the others suitably, gives a nonzero functional on $W$. This uses no factorization of that functional. Choose $x,y$ with primitive fourth-root commutator. If $c$ acted by a scalar on $W$, then $T(x)^2$ would act by a scalar, since $cT(x)c^{-1}$ is a central multiple of $T(x)^{-1}$. Its commutator with $T(y)$ is $-1$, a contradiction. On the other hand $c$ is central in $\tH$ because $-1\in k^{\times4}$ makes the torus commutator trivial and $-I_4$ fixes the root lifts. Its hyperspecial lift squares to one. Thus both eigenspaces in $D$ are nonzero, and the spherical representation has sign $+$. This proves reducibility independently of the two numerical calculations that follow.

\begin{proposition}\label{app:four}
At the comparison places, $\dim W=4$.
\end{proposition}
\begin{proof}
For the Siegel Levi \(M\simeq\GL_3\), Lemma~\ref{lem:jacquet}(b),(c) gives dimension four for the maximal-unipotent quotient with character supported on the two long simple roots. This is precisely \(J_v\) of \S\ref{sec:sources} in the corresponding Weyl coordinates. The count there is \(\binom43\), the number of unordered triples of distinct residues modulo four.

The nilpotent of that degenerate character is regular in $\mathfrak{gl}_3$. Its two length-three chains are dual to one another in the seven-dimensional space, giving a hyperbolic primitive form (in top vectors $E_1,F_3$ the two diagonal entries vanish and the off-diagonal entry is nonzero). The weight-zero remaining line is determined by the ambient quadratic space. Identifying the two chains level by level using their primitive forms gives rational orthogonal conjugacy with the neutral datum above. One may multiply an isometry by $-I_7$ if needed to obtain determinant one.

To identify the two quotient dimensions requires maximality of this orbit. For the distinguished source checked in \S\ref{app:places}, the type-$B_3$ calculation of \cite[Thm.~4.2, Lemma~4.3, \S4.3]{KOW} bounds the stable wave front set above by $(3,3,1)$. Explicitly $Q$ has value $-2$ on the short coroots, so the effective degree in the type-$B_3$ partition formula is $8/\gcd(8,2)=4$ and the $B$-collapse of $(4,3)$ is $(3,3,1)$. By \cite[Thm.~2]{Patel} the maximal rational generalized Whittaker orbits agree with the maximal rational character-expansion orbits. Our neutral quotient is nonzero, and each rational orbit is open and closed inside the local points of its geometric orbit (the orbit maps are submersions). A strictly larger rational orbit in the closure order would therefore have larger geometric dimension, excluded by the wavefront bound. Hence this split rational orbit is maximal in the Whittaker support. The epimorphism from its neutral quotient to the degenerate quotient just computed is then an isomorphism by \cite[Thm.~D]{GGS}. This proves the claim.
\end{proof}

\begin{proposition}\label{app:types}
Let \(k=F_v\) be a comparison completion, and let \(\Psi\) be an additive character of conductor \(\OO_k\). For \(d\in k^\times/k^{\times2}\) write \(\vartheta_d\) for the local exceptional representation of \(\tS(k)\) whose normalized Borel exponent on \(\hh(x^2)\) is \(\chi_d(x)|x|^{-1/2}\), where \(\chi_d(x)=(d,x)_2\). Set \(w_d=\dim\Hom_{N_S(k)}(\vartheta_d,\Psi)\). Three of the \(w_d\) equal one and the fourth is zero. Both unramified types occur among the three.
\end{proposition}
\begin{proof}
Let \(\Pi_L\) be the local untwisted spherical exceptional representation of Kubota's cover of \(\GL_2(k)\). Its normalized Borel Jacquet module is the irreducible torus representation \(i_L\) at the negative exponent, by the rank-one intertwining calculation of \cite[\S I.2]{KP}. It has dimension \(16\): by Lemma~\ref{lem:kubota}(a) the torus modulo its center has order \(16^2\). On \(\hh(y^4)\) its central character is \(|y|^{-1}\).

We give the restriction argument for \(\tS(k)\) since the multiplicities enter the Whittaker count. For the general restriction theory see \cite{GSS}. After adjoining the central scalar fourth powers, this subgroup is normal of finite index, since the quotient is \(k^\times/k^{\times8}\). Restriction has finite length and is semisimple. Indeed it is finitely generated by finitely many coset translates of generators and is admissible (one can adjoin a compact open subgroup of the central scalars). Apply \cite[Theorem~3.5]{KS}; the conjugates of a simple submodule then span by irreducibility. Adjoining or removing the central scalars has no effect on the invariant subspaces. Every constituent has nonzero ordinary Jacquet module: all are conjugate by diagonal representatives, and the Jacquet module of the whole restriction is \(i_L|_{\widetilde T_S}\).

On the center of \(\widetilde T_S\) the characters extending the given value on \(\hh(y^4)\) have values \(\chi_d(x)|x|^{-1/2}\) on \(\hh(x^2)\). Conjugation by \(r(b)\) permutes these four characters transitively by Lemma~\ref{lem:kubota}(d). Each isotypic space in \(i_L\) therefore has dimension four and consists of two copies of its irreducible torus representation, of dimension two by Lemma~\ref{lem:kubota}(c). The central operators are diagonalizable here: after removal of the real exponent the action factors through a finite abelian group. Ordinary adjunction embeds each constituent into the corresponding negative principal series. Its Jacquet module there has only the negative exponent, since it is a summand of \(i_L|_{\widetilde T_S}\). The geometric lemma gives just one copy of that exponent in this principal series, the other exponent being positive. Any two simple submodules of the same negative principal series must consequently coincide, by exactness and adjunction. They are the exceptional submodules \(\vartheta_d\). We have proved
\[
                   \Pi_L|_{\tS(k)}\simeq\bigoplus_d 2\,\vartheta_d .
\]

For \(\Pi_L\), the two lattices in \cite[Theorem~3.14]{Ga} are \(4\Z^2\) and \(4\Z(1,-1)\). The shifted reflection on \((\Z/4)^2\) is \((i,j)\mapsto(j+1,i-1)\). Its difference lies along \((1,-1)\), so the two orbit bounds agree. There are four fixed points and six free orbits. Thus \(2\sum_d w_d=6\). For the two unramified types apply the same theorem on \(\tS(k)\). In coroot coordinates the two lattices are \(2\Z\) and \(4\Z\), and the shifted reflection is \(j\mapsto1-j\). Its difference is odd for every \(j\), and the two classes modulo \(2\) form one free orbit. Both bounds are one. The other two types have total dimension one, proving the assertion.
\end{proof}

\begin{proposition}\label{app:three}
For the exceptional quotient \(\theta\) of Proposition~\ref{app:borel}, \(\dim J_{N,\chi_{\spc}}\theta=3\).
\end{proposition}
\begin{proof}
Pull back \(\theta\) to the two root-generated quartic covers in the spin group. Its restriction is semisimple by the finite-index argument just given, now with quotient \(k^\times/k^{\times2}\) measured by spinor norm. More precisely, take the restriction to the full inverse image of the spin image in \(\tH\). This subgroup is generated by the image of \(\tilde\iota\) and the scalar \(\mu_8\), so pulling back along \(\tilde\iota\) preserves the invariant subspaces. The normalized Borel Jacquet module on restriction is the pullback of \(r_B\theta\), since \(N\) is the product of the two root groups and the moduli agree. This module has dimension \(16\). Its central character on the matrix lift \(s(t(A^4,B^4))\) is \(|A|^{-1}\) by Proposition~\ref{app:borel}.

The two spin torus centers have generators \((\hh(x^2),\hh(y^2))\). On fourth powers in either factor the character is fixed by the preceding matrix formula and \eqref{eq:six}. Thus their possible exponents are indexed by a pair \((d_1,d_2)\) as in Proposition~\ref{app:types}. On the element above \(t(A^4,B^4)\), where \(x=A/B,\ y=AB\), their product is
\[
   |A|^{-1}\chi_{d_1}(A/B)\chi_{d_2}(AB).
\]
It follows that \(d_1=d_2\). Conjugation by \(t(b,1)\) changes both types by \(b\): on the two square cocharacters their torus commutators are \((b,x)_2\) and \((b,y)_2\), by Lemma~\ref{lem:spin}(a),(c). The four diagonal pairs therefore all occur. For each pair the irreducible representation of the product torus has dimension \(2\cdot2=4\), so it occurs once in the Jacquet module. As above, all constituents have nonzero Jacquet module by conjugacy. Adjunction places each in the product of the two negative principal series. The negative-negative exponent occurs there once, and the simple submodule \(\vartheta_d\boxtimes\vartheta_d\) has that exponent. The other Weyl exponents cannot occur in the restricted Jacquet module. This identifies the restriction as
\[
                 \bigoplus_{d\in k^\times/k^{\times2}}
                       \vartheta_d\boxtimes\vartheta_d .
\]
The character \(\chi_{\spc}\) pulls back to the same additive character in both factors. Hence its Whittaker dimension is \(\sum_d w_d^2=3\) by Proposition~\ref{app:types}. In particular the calculation uses the central value of the actual quotient \(\theta\) in the matrix section.
\end{proof}

\subsection{Counting the supercuspidals}\label{app:count}
\begin{lemma}\label{app:detect}
Every irreducible supercuspidal subrepresentation of $D$ has a nonzero $\chi_{\spc}$-Whittaker functional.
\end{lemma}
\begin{proof}
Let $P$ be the Siegel parabolic subgroup of \S\ref{sec:FG}, over $k$. Since $r_P\Pi\ne0$, ordinary adjunction embeds the irreducible $\Pi$ into $i_P^G(r_P\Pi)$. Twisted coinvariants embed $D$ into the descent of this induced representation. We describe the necessary parts of its support filtration. Throughout, the fiber at a plane uses the inducing module transported by a lift in $\tG$, hence retains the genuine central action. Absolute-value twists of the stabilizer characters are trivial on the unipotent stabilizers.

The flag variety is the space of maximal isotropic three-planes $X$. Write $W_5=\langle E_2,E_3,v_0,F_2,F_3\rangle$ and identify $U_R(k)$ with $W_5$ by the usual orthogonal transvections $u(w)$ sending $F_1$ to $F_1+w-(w,w)E_1/2$. The planes containing $E_1$ give zero because for $X=kE_1\oplus Y$ the subgroup $u(Y^\perp)\subset U_R(k)$ acts trivially on the inducing fiber, whereas $\chi_R$ is nontrivial there because $v_0\notin Y$. Perpendiculars here are in $W_5$, and in this notation $v_0^\perp\subset W_5$ is the four-space of $H$. On the complement the planes are $u(w)(kF_1\oplus Y)$ with $Y$ a maximal isotropic two-plane in $W_5$ and $w\in W_5/Y$. The $U_R(k)$-stabilizer at $w=0$ is $u(Y)$.

There are two closed $H$-orbits of $Y$ in $v_0^\perp$, the two rulings, with maximal parabolic stabilizers. In the remaining orbit take $Y=\langle E_2,v_0+E_3-F_3/2\rangle$. Indeed $Y\cap v_0^\perp$ is an isotropic line, which can be moved to $kE_2$. The residual split $\SO_2$ is transitive on the vectors of norm $-1$ in its hyperbolic plane. The support filtration for $HU_R(k)$, followed by twisted $U_R(k)$-coinvariants, therefore has two closed quotient terms parabolically induced to $\tH$ and an open submodule. Writing \(\mathscr S\) for the twisted Jacquet module of the induced representation, the filtration has the form
\[
 0\subset\mathscr S_{\rm open}\subset\mathscr S_1\subset\mathscr S,\qquad
 \mathscr S_1/\mathscr S_{\rm open}\simeq i_{P_1}^H(\tau_1),\quad
 \mathscr S/\mathscr S_1\simeq i_{P_2}^H(\tau_2).
\]
Here \(P_i\) stabilizes a plane in ruling \(i\) and \(\tau_i\) is the corresponding transported Jacquet module, with the modulus twist absorbed into the induction datum. On the closed terms the parabolic radical fixes $Y$ pointwise and fixes $F_1$, hence acts trivially on the transported Jacquet fiber. The identification of each layer follows by compact induction on its orbit and integration against $\chi_R^{-1}$ over $U_R(k)/u(Y)$ after passing to the $u(Y)$-coinvariants of the fiber. This is the geometric lemma in this setting \cite[\S5]{BZ}.

In the open orbit the stabilizer is $A N$, where $A=\{t(a,1)\}$. Its action on the indicated ordered basis of $Y$ is
\[
 t(a,1)n(p,q')\longmapsto
 \begin{pmatrix}a&a(p/2-q')\\0&1\end{pmatrix}.
\]
Here $n(p,q')$ is the orthogonal transvection on the four-space with parameter $pE_3+q'F_3$. The open submodule is compact induction from the preimage of $AN$ of the corresponding mirabolic fiber, up to an absolute-value twist. More explicitly $u(Y)$ acts on $Y\oplus kF_1$ by entries $(1,3),(2,3)$ and the descent character on it is nontrivial only on the second. The resulting twisted Jacquet fiber is acted on by the displayed mirabolic. The kernel $p/2=q'$ acts trivially by the canonical unipotent splitting.

Fourier localization on its additive upper entry has two orbits under $A$, zero and $k^\times$. The quotient at zero inflates from $A$ and, on induction first to the Borel and then to $H$, gives a Borel-induced module. The open-character submodule gives copies of $\cInd_{CN}^{\tH}(\epsilon\chi_{\spc})$, with multiplicity the corresponding nonzero-character fiber. Indeed the stabilizer in the covering torus of $A$ of a nonzero character is exactly $C$, and induction in stages gives this formula. In Friedberg--Ginzburg coordinates $r=-q'$, $s=-p$, so $p/2-q'=r-s/2$. Scaling this character by any nonzero scalar stays in the same orbit under $A$. This identifies the rational Whittaker datum, including its relative sign.

A map from a supercuspidal to any of the higher, parabolically induced layers is zero by ordinary Jacquet adjunction, also for infinite-dimensional inducing data. Every supercuspidal submodule therefore embeds in the bottom generic term. Evaluation at the identity on that term, followed by a linear functional on its fiber, gives a nonzero split Whittaker functional on the submodule after choosing a vector with nonzero evaluation. Such a vector exists by right translation.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{app:main}]
Let $V=\ker p_\theta$. Every irreducible subquotient of $V$ is supercuspidal by Proposition~\ref{app:borel}. We explain why $V$ is semisimple even before proving finite length. Every irreducible supercuspidal $\sigma$ of $\tH$ is projective. The center of $\tH$ is compact, so the matrix coefficients of $\sigma$ are compactly supported \cite[\S\S3.20--3.24]{BZ76}, \cite[\S3]{KS}. To see projectivity explicitly, take a nonzero smooth vector $u$ in a unitary realization, fixed by a compact open subgroup $J_0$. The coefficient map $v\mapsto \langle\sigma(\,\cdot\,)v,u\rangle$ embeds $\sigma$ in $\cInd_{J_0}^{\tH}1$. The map back sending $f$ to $\int f(h)\sigma(h^{-1})u\,dh$ has nonzero composite by the integral of the squared coefficient of $u$. Schur's lemma splits off $\sigma$ from this projective compact induction. Unitarity here follows from supercuspidality and a unitary central character.

Take a maximal direct sum of simple submodules of $V$. If its quotient were nonzero, a cyclic submodule of the quotient would have a simple quotient. The latter is projective, hence embeds back into this cyclic submodule and lifts through $V$. This contradicts maximality. Thus $V$ is a direct sum of supercuspidals. By exactness, Propositions~\ref{app:four} and \ref{app:three} give $\dim J_{N,\chi_{\spc}}V=4-3=1$. Lemma~\ref{app:detect} makes every summand contribute at least one, so there is exactly one summand with multiplicity one. In particular finite length follows here from the split character alone once detection has been proved. The action of $c$ on $\theta$ is positive and its nonscalarity in \S\ref{app:wh} forces negative sign on $\pi=V$.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Pullback to the two spin factors}
\begin{corollary}\label{app:spin}
Under the hypothesis of Theorem~\ref{app:main}, the pullback of the supercuspidal summand along $\SL_2(k)\times\SL_2(k)\to H$ decomposes, on the two induced quartic covers with their compatible central characters, into four pairwise inequivalent products $\sigma_j\boxtimes\tau_j$. Every factor is supercuspidal and each product occurs once. The four products form one conjugacy orbit under the spinor-norm quotient of $H$.
\end{corollary}
\begin{proof}
Let $H^+=\ker\sn_H$ and $A=H/H^+=k^\times/k^{\times2}$, of order four. For $\gamma\in\widehat A$, the twist of $\Pi$ by $\gamma\circ\sn_G$ is isomorphic to $\Pi$. On the center of its covering torus all three coordinates are fourth powers, so the twisting character is trivial there. Stone--von Neumann identifies the twisted inducing module with the original one, and twisting commutes with the long intertwiner. Spinor norm restricts from $G$ to $H$ by its formula on products of reflections. Twisted coinvariants therefore give $D\simeq D\otimes(\gamma\circ\sn_H)$. The unique supercuspidal summand is fixed by every such twist.

Finite-index Frobenius reciprocity gives $\dim\operatorname{End}_{\widetilde{H^+}}(\pi)=4$ by the four self-twists. For finite length pull back to the cover of the spin product. The image has finite index, the kernel is finite, and the restricted representation is admissible and finitely generated. Now apply \cite[Thm.~3.5]{KS}. Clifford theory then gives $t$ conjugate distinct summands of common multiplicity $m$ with $tm^2=4$. Since $N\subset H^+$, $m$ divides $\dim J_{N,\chi_{\spc}}\pi=1$. Thus $m=1$ and $t=4$. The two root-generated covers commute by canonical unipotent splitting. The quartic symbols on the two factors follow by restriction of $Q$ to their coroots. The product maps onto the inverse image of the spin image up to its scalar center, so its irreducible admissible representations with the prescribed central actions are external tensor products by the tensor product theorem for smooth admissible representations \cite{Fl}. Vanishing of $J_{N_-}$ and $J_{N_+}$ on the restriction gives supercuspidality on each factor. This argument determines the orbit and multiplicities, leaving the individual isomorphism classes of the factors open.
\end{proof}

\subsection{The supercuspidal summand in the global descent}\label{app:globalimage}

\begin{proposition}\label{app:global}
For every comparison place \(v\) there are source data away from \(v\) for which the descent map is nonzero on \(D_v^-\). In fact there is a descent \(f\) with
\[
                 C_1\bigl(f-\rho(c_v)f\bigr)\ne0.
\]
Consequently the full global image of the orthogonal descent has a supercuspidal local constituent at \(v\).
\end{proposition}
\begin{proof}
We use the rational root groups of \S\ref{app:wh} and write \(\psi\) again for the global additive character. Set \(X=U_{d-a}\), \(Y=U_a\), and let \(C_0\) be generated by the six roots
\[
                 d-b,\quad d,\quad d+b,\quad d+a,\quad a-b,\quad a+b .
\]
Let \(\xi\) be the character of \([C_0]\) in \(C_1(f_\eta)\). It has support on \(d,a-b,a+b\) and extends trivially over \(X\) or \(Y\). For \(\eta\in\Theta_G\) define
\[
 P_X(\eta)=\int_{[C_0X]}\eta(u)\xi(u)\,du,\qquad
 P_Y(\eta)=\int_{[C_0Y]}\eta(u)\xi(u)\,du .
\]
Since \(C_0X=U_RN\), we have \(P_X(\eta)=C_1(f_\eta)\). This functional is nonzero by \cite[Lemma~4]{FG}. The other coefficient is the neutral coefficient of the split orbit \((3,3,1)\). With compatible measures the first root exchange gives
\begin{equation}\label{eq:global-exchange}
 P_Y(\eta)=\int_{Y(\A)} P_X(\rho(y)\eta)\,dy,\qquad
 P_X(\eta)=\int_{X(\A)} P_Y(\rho(x)\eta)\,dx .
\end{equation}
Indeed, expand the \(C_0\)-coefficient at the identity in Fourier characters of \([X]\), and integrate over \([Y]\). The commutator pairs the parameters by \(\psi(\beta xy)\) for some \(\beta\in F^\times\). Its higher term in \(U_{d+a}\) is in the kernel of \(\xi\). Translation by \(Y(F)\) thus parametrizes all characters of \([X]\) once and unfolds the integral over \([Y]\) to \(Y(\A)\). Interchanging \(X,Y\) proves the reverse identity. The expansions converge absolutely on compact representatives by smoothness at infinity and finite level. In particular \(P_Y\ne0\).

Suppose \(P_X\circ\rho(c_v)=\epsilon P_X\) on \(\Theta_G\), with \(\epsilon=1\) or \(-1\). Conjugation by \(c_v\) negates the \(Y\)-parameter at \(v\), preserves \(Y(\A)\) and preserves its measure. Passing \(\rho(c_v)\) through the first integral of \eqref{eq:global-exchange} gives \(P_Y\circ\rho(c_v)=\epsilon P_Y\). It is essential here that the outer integral runs over \(Y(\A)\).

The matrix \(f\) and the primitive form in \S\ref{app:wh} are defined over \(F\). The two isotropic lines of the primitive plane are \(F(E_1+E_2)\) and \(F(E_1-E_2)\). Let \(t(u)\) act by \(u,u^{-1}\) on these lines, extend its action down both chains, and let it fix the remaining line. This split torus preserves the grading and \(\xi\), and the image of \(c_v\) in \(G(F_v)\) inverts it. For \(u\in F^\times\) let \(t(u)_F\) denote the rational lift. Automorphy and conjugation on \([C_0Y]\) give \(P_Y\circ\rho(t(u)_F)=P_Y\), since the modulus of rational conjugation has adelic norm one.

It follows that \(c_v\) and all \(t(u)_F\) stabilize the line \(\C P_Y\). For \(x\in F^\times\), the commutator \(b_x=[c_v,t(x)_F]\) is represented by a lift supported at \(v\) above \(t(x_v^{-2})\), since lifts at distinct places commute. Its possible central scalar drops out of the next commutator. The form on this cocharacter has value \(-3\), as in \S\ref{app:wh}. Thus for \(y\in F^\times\),
\[
               [b_x,t(y)_F]=(x_v^{-2},y_v)_{4,v}^{-3}
                            =(x_v,y_v)_{4,v}^{6}.
\]
Choose \(x,y\) by weak approximation so that \((x_v,y_v)_{4,v}\) is primitive of order four. Such local parameters exist among pairs consisting of a uniformizer and a unit, and the symbol is locally constant. The double commutator equals \(-1\), which acts on \(P_Y\) by \(-1\) by genuineness. A commutator of two operators stabilizing a line acts trivially on the line. This contradiction excludes both signs.

In particular \(P_X\circ(1-\rho(c_v))\ne0\). By \((\Theta1)\) we can choose a source tensor on which it is nonzero. Fixing its components away from \(v\) gives a descent map nonzero on \(D_v^-\). Theorem~\ref{app:main} identifies this summand with the irreducible supercuspidal representation \(\pi_v\).

Finally \(c_F=\prod_wc_w\) is the rational lift of \(t(-1,-1)\) by (K3) and Lemma~\ref{lem:spin}(d). It is central in \(\tH(\A)\) and acts trivially on automorphic functions there. On a source tensor of local signs \(\epsilon_w\), almost all signs are \(+1\) and equivariance gives \(f_\eta=(\prod_w\epsilon_w)f_\eta\). Thus an odd sign at \(v\) in a nonzero descent is accompanied by another odd sign.
\end{proof}

\clearpage
\section{The local comparison at every odd place}\label{app:ep-odd}
Let $k=\mathbb Q(\zeta_8)_v$ at an odd place, $x$ any uniformizer,
$q$ the residue cardinality, and $\psi$ of conductor $\OO$.
All compact splittings are inherited from the split integral model.
Let $\Pi$ be the spherical exceptional representation of the
Friedberg--Ginzburg cover of $G=\SO_7(k)$, and $v^\circ$ a nonzero
spherical vector. We use their construction of $\Pi$ as a long-intertwiner
image and their local vanishing on pp.~1928--29. The sections and root coordinates are specified in \S\S\ref{odd:s2} and~\ref{odd:s4}.

\begin{proposition}\label{prop:ep-odd}
Let $D=J_{U_R,\psi_R^{-1}}\Pi$ be the orthogonal descent,
$H=\SO_4(k)$ its connected stabilizer, and $N_H$ an upper maximal
unipotent of $H$. Write $j_R$ and $j_N$ for the quotient maps. Then
\begin{equation}
 \dim D_{N_H}=16,\qquad D^{H(\OO)}=\C j_R(v^\circ),\qquad
 j_Nj_R(v^\circ)\ne0.                                             \label{odd:e1}
\end{equation}
Let $V$ be the radical of the Siegel parabolic, $N_3$ the standard
maximal unipotent of its $\GL_3$ Levi, and
$J=J_{N_3,\psi_U^{-1}}J_V(\Pi)$, where $J_V$ is unnormalized and
$\psi_U(n)=\psi(n_{12}+n_{23})$. Use brackets for classes in $J$.
Write $T(x)=t(x,1,1)$ and $D(x)=t(x,x,x)$ for the two torus
elements (distinguished by their argument from the module $D$).
In the pinned coordinate section $s_\#$ of \S\ref{odd:s2} one has
\begin{equation}
 [v^\circ]\ne0,\qquad
 [\Pi(s_\#(t(x^2,x,x)))v^\circ]
           = q^{-5}g_2(x)g_3(x)[v^\circ].                         \label{odd:e2}
\end{equation}
Here $g_j(x)=q^{-1/2}\sum_{u\in\mathbb F_q^\times}
(u,x)_4^j\psi(u/x)$, using unit lifts. Put
$j_\pm=[\Pi(s_\#(D(x^{\pm1})))v^\circ]$ and
$\epsilon=(-1,x)_8$. For the corrected integral $I_v$ of \S\ref{ep:s3}, written out in \S\ref{odd:s4}, with outer
character $\psi(a)$, \eqref{odd:e2} yields
\begin{equation}
 |x|^{-1}[I_v\Pi(s_\#(T(x)))v^\circ]
     =g_2(x)g_3(x)\big(q^3\epsilon j_+ + q^{-3}j_-\big).          \label{odd:e3}
\end{equation}
\end{proposition}
Both \eqref{odd:e1} and \eqref{odd:e2} are local statements. In particular the proof that
$[v^\circ]\ne0$ in \eqref{odd:e2} uses no global coefficient. Equation \eqref{odd:e3}
specifies the sign before changing section or using reciprocity.

\subsection{The spherical line of the orthogonal descent}\label{odd:s1}

Use the order $(a,b,d)=(e_2,e_3,e_1)$ for the roots of a Borel of $G$.
The parabolic retaining just the short simple root $d$ has Levi $M$
and radical $V_M$. Set $\tau=r_{V_M}\Pi$ (normalized) and let
$v_M$ be the image of $v^\circ$ in $\tau$. We construct a vector-space
isomorphism
\begin{equation}
 D_{N_H}\simeq J_{U_d,\psi_t}\tau,\qquad t\in\OO^\times,         \label{odd:e4}
\end{equation}
that takes $j_Nj_R(v^\circ)$ to the class of $v_M$. Here
$\psi_t(u_d(s))=\psi(ts)$ is the restriction of $\psi_R^{-1}$ in the
chosen short-root coordinate.

Set $Z_0=\langle d+a,d+b,a+b\rangle$, $Z=Z_0U_d$,
$X=\langle d-a,d-b\rangle$, $Y=\langle a,b\rangle$.
Here a root in brackets denotes its root group. Put
$W=J_{Z,\psi_t}\Pi$, extending $\psi_t$ trivially on $Z_0$.
Since $ZX=U_RU_{a+b}$, the $X$-coinvariants $W_X$ identify with
$J_{U_{a+b}}D$. Modulo $Z_0$, both $X$ and $Y$ are additive planes.
In the basis of \S\ref{app:places} write $0$ for the middle index and
$-i$ for the index opposite $i$. For $i,j\in\{a,b\}$ use
\[
 x_i(r)=1+r(E_{di}-E_{-i,-d}),\qquad
 u_j(s)=1+s(E_{j0}-E_{0,-j})-\tfrac12s^2E_{j,-j}.
\]
Matrix multiplication gives $[x_i(r),u_j(s)]=1$ for $i\ne j$.
For $i=j$ the commutator is $u_d(rs)$ times an element of $U_{d+i}$,
and $[U_a,U_b]\subset U_{a+b}$. Thus on $W$ the commutator
pairing is $\psi(t\,x\cdot y)$ in these coordinates. The two integral
lattices are dual because $t$ is a unit and $\psi$ has conductor $\OO$.

Write $[\,\cdot\,]_X,[\,\cdot\,]_Y$ for the quotient maps on $W$.
Give both integral lattices volume one. The exchange map is
\[
 \mathcal E:W_X\longrightarrow W_Y,\qquad
 [w]_X\longmapsto\int_X [xw]_Y\,dx .
\]
If a lattice $L\subset Y$ fixes $w$, the commutator forces the
integrand to vanish outside $L^\perp$. Translation invariance of $dx$
gives the indicated factorization through $W_X$. The reverse map
integrates over $Y$. Indeed $w'=\int_{L^\perp}xw\,dx$ is fixed by
$L^\perp$ and by $L$. Its reverse integral is supported in $L$ and
equals $\vol(L)[w']_X=[w]_X$, since $\vol(L)\vol(L^\perp)=1$.
Interchanging $X,Y$ gives the other composite. Conjugation by
$U_{a-b}$ acts on the two planes by dual linear shears of determinant
one, so $\mathcal E$ intertwines its action. For the image $w$ of
$v^\circ$ one can take $L=Y(\OO)$, and $L^\perp=X(\OO)$ also fixes
$w$. Hence $\mathcal E([w]_X)=[w]_Y$.

On the $ZY$ quotient consider
$A=\langle a-d,b-d\rangle$. The $\SL_2$ of $\pm(a-b)$ is transitive
on its nonzero characters. At a representative supported on $b-d$ the
resulting group has all positive roots except $a-b$, with nonzero
character on $b-d,d$. In matrix coordinates this is the group
$u_{12}=0$ of \cite[p.~1929]{FG}. On adjoining $u_{12}$ a nonzero
extension gives a generic quotient on $\SO_7$, and the zero extension
gives one on the $\SO_5$ theta Jacquet module. Both vanish at
$|4|_v=1$ by \cite[Lemma~2 and pp.~1928--29]{FG}, after rescaling
the two nonzero coefficients by the diagonal torus. Thus
\cite[Lemma~4.5]{GGS} implies that $A$ acts trivially on $W_Y$.
Adjoining $A$ and then $U_{a-b}$ gives the full upper unipotent
$V_M U_d$ in the order $(a,b,d)$, with character supported on $d$.
This proves \eqref{odd:e4} with the asserted image of $v^\circ$,
since the normalizing modulus is trivial on $U_d$.

By Lemma~\ref{lem:jacquet}(a), transported by an integral Weyl
representative, $r_{B_G}\Pi=\sigma$ is a single irreducible torus
module of exponent $(-3/4,-1/2,-1/4)$ in the order $(a,b,d)$.
Transitivity gives $r_{U_d}\tau=\sigma$. As in the proof of
Lemma~\ref{lem:jacquet}(b), every constituent of $\tau$ has toral
cuspidal support and survives $r_{U_d}$. Exactness gives
irreducibility of $\tau$, and adjunction embeds it in $i_{B_M}^M\sigma$.

The torus commutator in these three coordinates is the product of the
three inverse quartic Hilbert pairings. Thus $\dim\sigma=4^3=64$
by the torus Stone--von Neumann theorem. Pull the last induction back
to the short-root $\SL_2$. Its coroot is $2e_d$, on which
$Q_G(2e_d)=-4$; its genuine cover is the pushout of $\Mp(k)$.
The pullback realizes a sum of genuine rank-one principal series
since $\SL_2(k)$ is transitive on $M/B_M$. The coroot torus is
abelian. Each of its matrices has a scalar square, since squaring the
coroot parameter gives a fourth power in the $d$-coordinate. The
commuting matrices are therefore simultaneously diagonalizable. Its normalized
exponent on $h(y)$ is $-1/2$ since the $d$-coordinate is $y^2$.
Consequently all summands of the ambient induction are
$I(\chi,-1/2)$ for unitary $\chi$ in the Weil-index convention.

By \cite[Lemma 5.1]{Zorn} at this exponent the reducible cases have the
even Weil representation $\omega_c^+$ as submodule and a special
quotient. The normalized ordinary Jacquet exponent of $\omega_c^+$
is $-1/2$, by evaluation at zero in the Schr\"odinger model. The
special quotient has the positive exponent, and an irreducible
principal series also has a positive exponent in its Jacquet module.
A nonzero projection of $\tau$ onto either irreducible target
would be onto and would give a positive exponent in $r_{U_d}\tau$.
Thus $\tau|_{\Mp(k)}$ embeds in the direct sum of the even Weil
submodules and is semisimple there. Each such summand contributes
one ordinary Jacquet dimension; there are 64 with multiplicities.
For $t\ne0$, its $\psi_t$ quotient is restriction to $cz^2=t$:
if a function vanishes on that fiber, compactness of its support and
local constancy show that its $\psi_t$-average over a sufficiently
large compact subgroup of $U_d$ is zero. The quotient of the even
functions has dimension one for $t\in c k^{\times2}$ and zero otherwise.
Conjugation by the coordinate torus $t_d(y)$ of $M$ sends
$u_d(s)$ to $u_d(ys)$ for every $y\in k^\times$.
Thus the four square classes have equal multiplicities. Each is
$64/4=16$, which gives the dimension in \eqref{odd:e4}.

Since $G=P_M G(\OO)$ and $v^\circ$ generates $\Pi$, the translates
of $v_M$ by $\widetilde M$ span the nonzero module $\tau$.
Choose each $c$ with $\ord(c)=0$ or $1$. A component $f$ of $v_M$
in $\omega_c^+$ is fixed by both integral root subgroups. The upper
one acts by $\psi(csz^2)$ for $s\in\OO$, forcing
$\operatorname{supp}f\subset\OO$. The opposite one gives the same
support condition for the Fourier transform with kernel $\psi(2czz')$.
Consequently $f$ is translation-invariant under $(2c)^{-1}\OO$.
For $\ord(c)=1$ this forces $f=0$, and for $\ord(c)=0$ it gives
$f=f(1)\one_\OO$. Since $v_M\ne0$, some unit component has
$f(1)\ne0$. Evaluation at $1$ there detects $[v_M]_{\psi_c}$.
The integral lifts of $t_d(\OO^\times)$ fix $v_M$ and conjugate
$\psi_c$ to every unit character $\psi_t$. Thus $[v_M]_{\psi_t}\ne0$
for the unit in \eqref{odd:e4}, proving $j_Nj_R(v^\circ)\ne0$.

Finally let $I_1$ be the product of the pro-$p$ Iwahoris on the two
commuting quartic spin factors. Its image lies in the split $H(\OO)$,
and the two positive root groups map onto $N_H$. Put
$N_0=N_H\cap I_1$ in spin coordinates and choose a torus translation $h$
that contracts both positive roots. If a vector $v\in D^{H(\OO)}$ has $j_N(v)=0$, it
is a finite sum of differences $nu-u$. For $j$ large enough
$h^{-j}N_0h^j$ contains all the corresponding elements $n$, so its
normalized average kills $v$. Writing $e_C$ for the normalized average over a compact group $C$ and $\Pi_D$ for the action on $D$, we get $e_{N_0}\Pi_D(h^j)v=0$, and
applying $e_{I_1}$ gives $e_{I_1}\Pi_D(h^j)v=0$. On
$I_1$-invariants this last operator is a nonzero multiple of the
product of the two translation double-coset operators. These elements are
invertible on each quartic factor by \cite[Cor.~3.5]{GGK}. Hence $v=0$.

Put $L_T=(D_{N_H})^{T_H(\OO)}$. Its translates by the $16$ valuation
pairs modulo four lie in distinct unit-character spaces, by the two
inverse quartic commutators. Hence $16\dim L_T\le\dim D_{N_H}=16$.
The injection just proved takes $j_R(v^\circ)$ to a nonzero element
of $L_T$. This proves \eqref{odd:e1}.

\subsection{The Siegel Levi and its spherical Whittaker class}\label{odd:s2}

From here $M_3=\GL_3(k)$ denotes the Siegel Levi and
$\tau_3=r_V\Pi$ is normalized. The same transitivity and adjunction
argument as for $\tau$ identifies $\tau_3$ with the exceptional
long-image submodule of the anti-exceptional principal series
(Lemma~\ref{lem:jacquet}(b)). More explicitly its ordinary Borel Jacquet module is
$\sigma$; in $i_{B_3}^{M_3}\sigma$ the only possible irreducible
submodule has this ordinary Jacquet exponent by adjunction and the
regularity of the central character. The Levi long image has this
exponent and is irreducible. The image $v_3$ of $v^\circ$ is nonzero
and spans the spherical line, by Iwasawa generation and uniqueness of
the compact-fixed line in this induction.

Gao’s theorem \cite[Theorem~3.14]{Ga} applies directly to the actual degree-eight Levi:
it requires $\mu_8\subset k$, and allows $(x,x)_8=-1$. Its quadratic
form is $-\sum y_i^2$ and the central valuation lattice is $4\Z^3$.
A Weyl difference for the shifted action has coordinate sum zero.
It lies in $4\Z^3$ exactly when it lies in the modified coroot lattice
$4\{z:\sum z_i=0\}$. Both dimension bounds count the free orbits of
triples of distinct residues in $\Z/4$, after shifting by $\rho$.
There are $4\cdot3\cdot2/6=4$; hence $\dim J=4$. This dimension
alone does not detect $[v^\circ]$.

In the basis permuted by $\diag(I_4,J_3)$ let $C_i(z)=h_{i,i+4}(z)$ be the ambient Steinberg lift on the $i$th coordinate torus, where $h_{jk}$ is the Steinberg element $\hh_{jk}$ of the proof of Lemma~\ref{lem:spin}(c). We use the section
\[
 s_\#(t(a,b,c))=
 (a,b)_8^{-1}(a,c)_8^{-1}(b,c)_8^{-1}\,C_1(a)C_2(b)C_3(c).
\]
At $(a,b,c)=(x^2,x,x)$ the three Hilbert symbols contribute $(x,x)_8^{-5}=\epsilon$. Thus using the plain product of the three lifts reverses the sign of the translated class in \eqref{odd:e2} when $q\equiv9\pmod {16}$. The bisector of $s_\#$ has
diagonal $-1$, strict upper entries $1$, and strict lower entries $-1$.
It equals $2D_0-\det\otimes\det$, where $D_0$ has only strict
upper entries $1$ and $\det(y)=\sum y_i$. The covered Levi is the sum
of the quartic cover $(D_0,1)$ and the pullback of the determinant
cover with symbol $(z,z')_8^{-1}$. Indeed their torus law is the
one displayed, with $s_\#(t)$ corresponding to
$s_0(t)\otimes s_{\det}(\det t)$. To check the pinning, let $\alpha_i=e_i-e_{i+1}$, $i=1,2$. For every $z\in k^\times$ the representative $w_i=\widetilde w_{\alpha_i}(1)$ for the root vector $e'_{i,i+1}$ gives
\[
 \widetilde h_{\alpha_i}(z)
   =w_i^{-1}C_i(z^{-1})w_i\, C_i(z^{-1})^{-1}
   = C_i(z) C_{i+1}(z)^{-1}=s_\#(\alpha_i^\vee(z)).
\]
Indeed $w_i^{-1}C_i(z^{-1})w_i=C_{i+1}(z^{-1})$ for the chosen root vectors. Inverting the two coordinate lifts introduces two equal signs $(z,z)_8$, whose product is one. On the quartic side the pinned lift is $s_0(\alpha_i^\vee(z))$, and the determinant coordinate is $1$ \cite[Lemma~2.2 and Proposition~6.1]{Loc41}. The derived
extensions agree by the Steinberg presentation of $\SL_3$. The
first coordinate torus and $\SL_3$ generate $\GL_3$, and conjugation
on lifted root groups is fixed by uniqueness of the unipotent lifts.
This also matches the compact splittings on unit tori and integral
root groups.

Choose an unramified genuine torus module $U_0$ for the quartic
factor with anti-exceptional values $q^3,q^2,q$ on $4e_i(x)$.
To check the exponent at the short root of $G$, take the root groups $I+u e'_{34}-u^2 e_{35}/2$ and $I+2u e'_{43}-2u^2 e_{53}$ before the basis permutation. In these coordinates $w_{e_3}(1)^{-1} e_{35} w_{e_3}(1)=4e_{53}$. The Steinberg relation then gives $\widetilde h_{e_3}(z)=(-4,z)_8 C_3(z^2)$ for this pinning \cite[Lemma~2.2(iii)]{Loc41}. At $z=x^2$ the factor is $(-4,x)_4=(2,x)_2=1$, since $-1$ is a fourth power and $2$ is a square. Thus $\widetilde h_{e_3}(x^2)=C_3(x^4)$. A change of pinning by $d$ contributes $(d,x^2)_2=1$. The negative exponent takes value $q$ there, and the two long simple coroots give successive ratios $q$. This recovers $q^3,q^2,q$ in the section $s_\#$. The central lattice of the quartic factor is $L_0=4\Z^3+\Z(2,2,2)$, so one can extend the character
by a square root on the additional generator. In the determinant
cover choose an unramified module $U_1$ with $s_{\det}(x^4)$ acting
as $1$. The dimensions are $[\Z^3:L_0]=32$ and $4$. On restriction
to the paired torus, $U_0\otimes U_1$ has the actual central character
of $\sigma$, on units and on each $4e_i(x)$. By the finite
Heisenberg representation with fixed central character it is
$\sigma^{\oplus2}$, since $32\cdot4=2\cdot64$.

Consequently the paired principal series identifies with two copies
of $i_{B_3}^{M_3}\sigma$. In functions the identification with the
quartic induction tensored by $U_1$ is given on paired lifts by
$f(g_0)\otimes u\mapsto f(g_0)\otimes U_1(\widehat{\det g})u$.
A tensor of spherical vectors gives a nonzero compact-fixed vector,
and hence in the two-copy realization has the form
$(a_1v_3,a_2v_3)$, with some $a_i\ne0$. The quartic Whittaker
functional with row zero evaluated on the quartic spherical vector
is one at the identity (\S\ref{odd:s3}). Tensor it with any linear form
nonzero on the chosen spherical vector in $U_1$. The unipotent
determinant is one, so this is a Whittaker functional on the paired
induction and is nonzero on the displayed pair. Restrict to the
submodule containing that pair. If $[v^\circ]=0$, both components
would die in its Whittaker quotient, a contradiction. Normalization
of $r_V$ has no effect on this assertion at the identity.

The four translates $[\Pi(s_\#(D(x^j)))v^\circ]$,
$0\le j<4$, are now nonzero. Scalar units act on them by four
distinct characters, since the scalar commutator is
$(u,x)_4^{-3j}$. They exhaust $J$. The class at $(2,1,1)$ has
the same scalar-unit character as the class at zero, since the sum
of the coordinates is four. Both therefore lie on the same line.
The functional on the spherical pair computes their ratio, because
the pair is $(a_1v_3,a_2v_3)$ and its value at the identity is nonzero.
At $(2,1,1)$ its determinant component acts by $s_{\det}(x^4)=1$
in $U_1$. This proves the reduction to Cai's formula \cite{Cai} in degree four. Cai's
hypothesis $\mu_{2n}\subset k$ holds for this degree.

\subsection{Reading the Whittaker matrix}\label{odd:s3}

Use $\rho=(1,0,-1)$, $w[z]=w(z-\rho)+\rho$, and
$y=(2,1,1)$. In \cite[Theorem~3.11]{Cai} only the longest element $w_{\rm long}$ of $S_3$ survives for the
anti-exceptional $\chi$. The coefficient to compute has row zero,
column $w_{\rm long}y$, and character $\kappa={}^{w_{\rm long}}\chi$.
Here $w_{\rm long}y=(1,1,-2)+4e_3$; the column translation contributes
$\kappa(4e_3)=q^3$ by \cite[Lemma~3.3]{Cai}. There is no product sign on the
quartic valuation lattice since $(x,x)_4=1$. Modulo $L_0$ the six
permutations of $-\rho$ are distinct: their differences have sum
zero, whereas an element of $L_0\setminus4\Z^3$ has sum two modulo
four. This makes the short path computation unambiguous.

For the word $s_1s_2s_1$ the unique path to column $(1,1,-2)$ has
successive columns $(1,-1,0)$, $(1,1,-2)$, $(1,1,-2)$.
The pairings of the first two columns minus $\rho$ with their simple
roots are $1,2$. Multiplication by $Q_0(\alpha^\vee)=-1$ gives
the exponents $3,2$ modulo four in \cite[Theorem~3.4]{Cai}. The two entries
are $q^{-1/2}g_3$ and $q^{-1/2}g_2$; reversing the additive
character leaves them unchanged because $-1$ is a fourth power.
The final diagonal entry is one since its simple pairing is zero
and $\kappa(4\alpha_1^\vee)=q^{-1}$. The other word $s_2s_1s_2$
gives the same answer, with a diagonal entry first and the two
reflections after it.

At the identity there are two paths for $s_1s_2s_1$. The path staying
throughout gives $1/(1+q^{-1})$. The path reflecting at the first and
last steps gives $q^{-1}/(1+q^{-1})$: the Gauss indices are opposite,
$g_1g_3=1$, and the middle diagonal exponent is
$\lceil-1/4\rceil=0$ with character value $q^{-2}$. The sum is one,
also \cite[Proposition~7.3]{Cai}. Thus the ratio before restoring moduli
is $q^3 q^{-1}g_3g_2$. Cai \cite[\S3.5]{Cai} removes
$\delta_{B_3}^{1/2}$ from the Whittaker function; at $y$ its value
is $q^{-1}$. Returning from $r_V$ to $J_V$ also multiplies by
$\delta_P^{1/2}=|\det|^{3/2}=q^{-6}$. This gives \eqref{odd:e2}.
As a check for a unit change $x\mapsto ux$, $g_2g_3$ changes by
$(u,x)_4^5=(u,x)_4$. Applying the section law to $s_\#(y(ux))$
on the spherical vector gives $(x,u)_8^6=(u,x)_4$ as well.

There is also a direct calculation in the degree-eight Levi. In the normalization of $r_V$, the rank-one intertwiners for the word $s_1s_2s_1$ give a Whittaker functional with value $1$ on the spherical vector and value $q\,g_2(x)g_3(x)$ on its translate by $s_\#(t(x^2,x,x))$ \cite[Corollary~4.3]{Loc41}. The two classes lie on the same scalar-unit eigenline by \S\ref{odd:s2}. Multiplication by $\delta_P^{1/2}=q^{-6}$ therefore gives \eqref{odd:e2} directly for every odd place.

\subsection{The coordinate signs and the valuation-one integral}\label{odd:s4}

Write $S(z)=t(1,z,z)$, $m(z)=t(1,z,1)$ and
$b=(2,x)_4\in\{\pm1\}$, since $2$ is a square in $k$. Use $h^S$
for the upper-root pinning $e'_{25}$ and $h_-$ for $e'_{23}$.
At the fixed parameter $x$ the ambient Steinberg relations give
$h_{ji}=h_{ij}^{-1}$ and $h_{ij}h_{jl}=\epsilon h_{il}$. Indeed
conjugating to the reversed root gives $h(-x^{-1})h(-1)^{-1}$;
the two signs from inversion and $-1$ cancel. Conjugating through a
third index gives $h(-x)h(-1)^{-1}=\epsilon h(x)$, as in the proof
of Lemma~\ref{lem:spin}(c). The raw orthogonal root has a negative
parameter on one of its two commuting ambient factors; scaling by
$-1$ contributes $\epsilon$. With $C=C_2(x)$, $E=C_3(x)$ this gives
\[
 h_-=\epsilon h_{23}h_{76}=CE^{-1},\qquad
 h^S=\epsilon h_{27}h_{36}=CE .
\]
For example $h_{23}E=Ch_{67}$ and $[h_{67},E]=\epsilon$ give the
first equality. The same difference-root calculation works for
either simple coroot of the Siegel Levi.

Let $g_x$ be the product of the two spin torus lifts. The spin
plus-root coordinate is $-2e'_{25}$, so $g_x=bC^2$. For the
corrected rational conjugation $w_*$ use \eqref{eq:corrected-w}. On the two lines of $m$ it sends $E_2$ to $dE_1$ and $E_6$ to
$d^{-1}E_7$, $d=-i\sqrt2$. Its conjugation of the ambient coordinate
root scales the parameter by $d^2=-2$. These are the coordinates in
which the exchanged outer character is exactly $\psi(a)$; in the
alternative $d=1$ coordinates it is $\psi(-a/2)$.
The section law now gives the following factors, in the notation of \S\ref{ep:s3},
\[
 \begin{gathered}
 e(x)=h^S(x)/s_\#(S(x))=\epsilon,\qquad e(x^2)=1,\\
 k(x)=g_x/s_\#(m(x^2))=\epsilon b,\qquad
 \xi(x^2)=\wt w_*s_\#(m(x^2))\wt w_*^{-1}/s_\#(T(x^2))=b .
 \end{gathered}
\]
In particular $e(x^2)\xi(x^2)k(x)/e(x)=1$, allowing either value
of $\epsilon$.

For completeness, in the notation of \S\ref{sec:FG}, with $z(a,b')=z_2(b')x_-(a)$, $z_2(b')=z(0,b')$ and $x_-(a)=z(a,0)$,
the integral $I_v$ takes the class of
$\int\psi(a)\Pi(z(a,b')y(c))\,da\,db'\,dc$, with
$y(c)=1+ce'_{51}$ and unit lattice volumes. One uses this operator
on a source vector and integrates its compactly supported image in $J$.
The integral tests with the roots $e'_{16}$ and $e'_{15}$ confine
$c,a$ to $x^{-1}\OO$ for input $\Pi(s_\#(T(x)))v^\circ$.
Indeed conjugation by $T(x)$ scales the two test parameters by $x$;
the upper character from the first test is $\psi(-ct)$ and from
the second $\psi(-at)$. On this support $y(c)$ can be removed on
the right, giving volume $q$.

On $a\in\OO$ the negative root is compact and the $e'_{24}$ test
(including its quadratic matrix entry) confines $b'$ to $\OO$.
This gives $q^2[\Pi(s_\#(T(x)))v^\circ]$ after the exterior
factor $|x|^{-1}$. Multiply in $J$ by $s_\#(D(x))$. The cocycles
for the products with $s_\#(T(x))$ and $s_\#(D(x^{-1}))$ are
$(x,x)_8^{-3}$ and $(x,x^{-1})_8^{-3}$, respectively; they agree.
Thus \eqref{odd:e2} makes the integral term $q^{-3}g_2g_3j_-$.

On $a=u/x$, $u\in\OO^\times$, use the exact rank-one identity
$x_-(a)=x_+(1/a)h^S(-1/a)w(1)x_+(1/a)$. The right compact factors
fix the vector. Conjugating the leftmost root by $z_2(b')$ gives
$(2,3)$ entry $-(b')^2/(2a)$ and $(1,2)$ entry zero, hence
$\psi((b')^2/(2a))$ in the inverse Jacquet character.
Moving $z_2$ right changes the variable to $z=-b'/a$; the integral
test there gives $z\in\OO$. Removing the compact torus unit from
$h^S(-1/a)$ leaves $(u,x)_4 h^S(x)$. The product with $s_\#(T(x))$
has cross factor $(x,x)_8^{\pm2}=1$ and leaves $\epsilon s_\#(D(x))$.
Writing $\chi(u)=(u,x)_4$, the two remaining integrals are
\[
 \int_{\OO^\times}\chi(u)\psi(u/x)
    \int_\OO\psi(uz^2/(2x))\,dz\,du
     =q^{-1}g_2g_3 .
\]
Indeed the inner integral is $q^{-1/2}\chi(u)^2g_2$ by counting
squares and using that $2$ is a square. The exterior normalization,
the $c$-volume and the changes $a=u/x$, $b'=-az$ each supply $q$.
This proves the other term in \eqref{odd:e3}.

In the pinned section the relative sign $R_v$ of \S\ref{ep:s3} is
$\epsilon$, and $d_v(x)=e(x^2)\xi(x^2)k(x)=\epsilon$. Their product
is one. Under a change of section by $\prod_i\theta_i(t_i)$, the
factor in \eqref{odd:e2} changes by $\theta_1(x)^2\theta_2(x)\theta_3(x)$;
the factor $e(x^2)\xi(x^2)k(x)/e(x)$ changes by the reciprocal.
Thus $R_vd_v(x)=1$ in the diagonal section used in Section~\ref{sec:sources} as well.

At $v=(41,\zeta_8-3)$ take $x=41$ and the trace character. Here $\epsilon=(-1)^{(41-1)/8}=-1$ and $g_2(41)=1$. The direct calculation gives $g_3(41)(-41^3 j_+ + 41^{-3}j_-)$ for the left side of \eqref{odd:e3}, with $g_3(41)^2=(-5+4i)/\sqrt{41}$ for $i=\zeta_8^2\equiv9\pmod v$ \cite[\S\S1, 5]{Loc41}.

\Needspace{12\baselineskip}
\section{A simultaneous descent source for the residual products}\label{app:ep-source}
Let $F=\mathbb Q(\zeta_8)$, $\lambda=(1-\zeta_8)$, $K=F_\lambda$,
and $\Sigma=\{\lambda\}\cup S_\infty$. We use the trace character,
the covers of $G=\SO_7$ and $H=\SO_4$ defined in \S\ref{ss:orth}, and the map
$\widetilde\iota$ from the two quartic spin factors. Write
$\mathcal D\theta(h)=\int_{[U_R]}\theta(uh)\psi_R(u)\,du$.
Let $\varphi_\eta$ be the type-$1$ Eisenstein residue for the EP test
label $\eta$ in \S\ref{ep:s1}. Let $E_\eta$ be the product extension of
$\varphi_\eta\otimes\varphi_\eta$ in Lemma~\ref{lem:product}, that is, the function $e_{\varphi_\eta,\varphi_\eta}$ there, with the support specified in \S\ref{src:s3}. Fix a maximal compact subgroup $K_{G,\infty}$ of $G(F\otimes\mathbb R)$ containing $K_{H,\infty}$.

\begin{proposition}\label{prop:ep-source}
Put $v_{\rm o}^\circ=\bigotimes_{v\nmid2,\ v<\infty}v_v^\circ$ for the
chosen odd spherical source vectors $v_v^\circ=\theta_v^\circ$ of $(\Theta1)$. There is a $K_{G,\infty}$-finite,
$K_{H,\infty}$-fixed vector $u_\infty\in\Theta_\infty$ and there are
vectors $z_\eta\in\Theta_\lambda$ such that, with
$\theta_\eta=u_\infty\otimes z_\eta\otimes v_{\rm o}^\circ$,
\begin{equation}
                 \mathcal D\theta_\eta=E_\eta .                  \label{src:e1}
\end{equation}
This is an equality of smooth automorphic functions for each label,
so all nonzero integral indices use the same source for that label.
The dyadic vectors can be chosen simultaneously so that for
$x\in\OO_K^\times$,
\begin{equation}
 \rho_\lambda(g_x)z_\eta=[\eta,x]^2z_{\eta/x},\qquad
 g_x=\widetilde\iota\big(\widetilde h(x),\widetilde h(x)\big).    \label{src:e2}
\end{equation}
In particular $\rho(g_x)\theta_\eta=[\eta,x]^2\theta_{\eta/x}$.
Here $\widetilde h(x)$ is the dyadic Steinberg lift and the label is
the actual EP test, including its phase. The archimedean factor is the
one in $(\Theta1)$, including any multiplicity.
\end{proposition}

We use Theorem~\ref{thm:FG}(a),(b) for square-integrability and the
nonzero global Borel constant term, and Proposition~\ref{prop:nocusp}
for the toral spectrum. At odd places we use the dimension and
nonvanishing statements for the Borel coinvariants in \S\ref{odd:s1}.
We use the spherical line of the full local descent at a single odd place.

\subsection{An actual descent in the toral subspace}\label{src:s1}

Write $Lf=L_f$ for the constant term of \S\ref{sec:FG} along the Borel subgroup $B$ of $H$ and
$\mathcal T=\Ltor$ for the closed span of its pseudo-Eisenstein series in genuine
$L^2$. Unfolding gives $\langle f,\theta_\beta\rangle
=\langle Lf,\beta\rangle$ for compactly supported test data.
Consequently $L$ is injective on the continuous vectors in $\mathcal T$ (Lemma~\ref{lem:tor}).
To use this fact we first need an actual descent in $\mathcal T$.

Set $\ell_0(\theta)=(L\mathcal D\theta)(1)$. By
Theorem~\ref{thm:FG}(b) and right translation this is a nonzero
functional. Recall that $K_{G,\infty}\supset K_{H,\infty}$. For a source
with nonzero evaluation the function $k\mapsto\ell_0(\rho(k)\theta)$
on $K_{G,\infty}$ has a nonzero isotypic projection. Applying that
projection and a compact translation gives a compact-finite source
with nonzero evaluation. The projection belongs to the algebraic
residual space: apply it to the translated inducing section before taking
the residue, using the finite-dimensional compact isotypic space at
its finite level. By $(\Theta1)$ we can now choose a single tensor with
$\ell_0(\theta)\ne0$.

At an odd place put $Q_v=(D_v)_{N_H}$, with unnormalized coinvariants.
Section~\ref{odd:s1} gives $\dim Q_v=16$ and
$w_v=j_Nj_R(v_v^\circ)\ne0$. The split unit torus fixes $w_v$. Its
translates by lifts of $t(\varpi^i,\varpi^j)$, $0\le i,j<4$, have the
sixteen distinct unit-torus characters
$(u_1,\varpi)_{4,v}^{-i}(u_2,\varpi)_{4,v}^{-j}$ by
Lemma~\ref{lem:spin}(a). Thus these translates form a basis of $Q_v$.

With the other factors fixed, $\ell_0$ factors through $Q_v$.
Indeed $H$ stabilizes $\psi_R$, and right translation by $N_H(F_v)$
preserves the full constant-term integral at the identity. Let
$\theta^\circ$ have the same archimedean and dyadic factors as $\theta$
and the prescribed odd tensor $v_{\rm o}^\circ$. Expand each of the
finitely many nonspherical odd classes in the basis just obtained.
By multilinearity and equivariance this gives a finite sum
\[
  0\ne\ell_0(\theta)=\sum_t a_t\ell_0(\rho(t)\theta^\circ)
     =\sum_t a_t (L\mathcal D\theta^\circ)(t),
\]
where $t$ ranges over products of the odd torus lifts used in these
expansions. Thus the descent of the single tensor $\theta^\circ$ has
nonzero constant term at some argument. The projections $(1+\rho(c_w))/2$
at $\lambda$ and at infinity preserve the constant term as a function,
since $c_w$ is central in $\tH(F_w)$ and $\xi_0(c_w)=1$. At the odd
places the spherical factors already have positive parity.

Let $Y$ be the resulting constant term. At an odd place evaluation at
$1$ identifies $\cI_v^{H(\OO_v)}$ with the unit-torus fixed line in
Lemma~\ref{lem:heis}(a), by Iwasawa decomposition and the splitting on
the integral Borel. After fixing generators of these lines,
Lemma~\ref{lem:struct}(a) puts $Y$ in $\cI_\lambda\otimes\cI_\infty$.
The complex-place modules in Lemma~\ref{lem:struct}(c) give an
irreducible compact-finite archimedean module with a spherical line.
Choose a linear functional on $\cI_\lambda$ contracting $Y$ to a
nonzero $y\in\cI_\infty$. Some element of the algebra of archimedean
Lie derivatives and compact translations takes $y$ to a nonzero
spherical vector. Apply this element to the archimedean source and
average over $K_{H,\infty}$. Contraction of the new constant term still
gives that spherical vector. The average is algebraic: derivatives
of bounded degree preserve $K_{G,\infty}$-finiteness by the adjoint
action. We obtain
\[
 \theta_*=u_\infty\otimes z_*\otimes v_{\rm o}^\circ,\qquad
 f_*=\mathcal D\theta_*,\qquad Lf_*\ne0 .
\]

Fix one odd place $v$. By \eqref{odd:e1} the space $D_v^{H(\OO_v)}$
is a line. Here $K_{H,v}=H(\OO_v)$ in \eqref{eq:Kw}, since integral
diagonals represent the unit spinor-norm classes and integral elements
of trivial spinor norm lift to integral spin factors
(\S\ref{src:s3}). Fix the factors of $\theta_*$ away from $v$. The equivariant map of
\S\ref{ss:local-image} sends $j_R(v_v^\circ)\in D_v^{H(\OO_v)}$
to $f_*$. Its image on this line is nonzero since $Lf_*\ne0$.
Let $t_\pm$ be the scalars by which $T_\pm$ act on the line.
Equivariance gives $T_\pm f_*=t_\pm f_*$. Since $Lf_*\in\cI$ is
spherical at $v$, Lemma~\ref{lem:Ieigen} gives
\[
  t_\pm Lf_* = L(T_\pm f_*)=T_\pm(Lf_*)=q_v^{-3}Lf_* .
\]
Thus $t_+=t_-=q_v^{-3}$. The descent $f_*$ is square-integrable by
Theorem~\ref{thm:FG}(a), is fixed by $H(\OO_v)$, and has positive
parity at every place. It therefore belongs to $\cH_c$ itself, and
Proposition~\ref{prop:nocusp} gives $f_*\in\mathcal T$.

Proposition~\ref{prop:nocusp} passes a
hypothetical vector perpendicular to $\mathcal T$ to a cuspidal rank-one
slice and extends it to the covered $\GL_2$ with trivial character
on scalar fourth powers (Lemmas~\ref{lem:slice} and~\ref{lem:extend}). The $q^{-3}$ Hecke
eigenvalue makes the linear spherical transfer one-dimensional. In
Flicker's exceptional family the linear central character is $\chi^2$,
so here $\chi^2=1$. Each $\chi_w$ is then trivial on $\mu_4$, since
$\mu_4\subset F_w^{\times2}$. The set of odd parameters in
\cite[\S5.3(ii)]{F} is empty, and the covering representation is
residual. This contradicts cuspidality. This is the step that permits
constant-term comparison on actual automorphic functions.

\subsection{Algebraic realization of the product}\label{src:s2}

On the support of \S\ref{src:s3} each $E_\eta$ is fixed by the
odd hyperspecials and by $K_{H,\infty}$, since the rank-one sections
in \S\ref{ep:s1} are spherical at the complex places.
Lemma~\ref{lem:product}(iii),(iv) gives $E_\eta\in\mathcal T$ and
identifies its full constant term on the spin image with the product
of the two rank-one constant terms. On $t(A^4,B^4)$ their joint
multiplier is $|A/B|_\A^{3/2}|AB|_\A^{3/2}=|A|_\A^3$.
The support is stable under this diagonal and rational torus invariance
extends the calculation. Thus $LE_\eta$ and $Lf_*$ lie in $\cI^\circ$.

Put $K^\lambda=K_{H,\infty}\prod_{v\nmid2,\,v<\infty}\kappa^*(H(\OO_v))$
and let $V$ be the algebraic $\tH(K)$-module generated by $f_*$ and
the $E_\eta$. Dyadic translation commutes with $K^\lambda$ and
preserves $\mathcal T$. If $f\in V$ has $Lf=0$, the unfolding in
Lemma~\ref{lem:tor} makes $f$ orthogonal to every Borel pseudo-Eisenstein
series, hence to $\mathcal T$ and to itself. Thus $L$ embeds $V$ into
$(\cI^\circ)^{K^\lambda}$.

To identify this target, Lemma~\ref{lem:heis}(b) gives one copy of
the restricted tensor product of the local inducing torus modules.
In its proof the image of $T(F)$ is its own annihilator for the
adelic commutator pairing on $\tT(\A)/Z$. Twisting by the character
$t(a,b)\mapsto |a|_\A^{-3/4}$ gives a unitary central character,
as in the split-torus multiplicity-one theorem of \cite[\S4]{Weissman}. Applying
Lemma~\ref{lem:struct}(a) and taking compact invariants gives
\[
 (\cI^\circ)^{K^\lambda}\simeq \cI_\lambda\otimes
   \bigotimes_{v\nmid2,\,v<\infty}'\cI_v^{\kappa^*(H(\OO_v))}
   \otimes\bigotimes_{v\mid\infty}\cI_v^{K_{H,v}} .
\]
At each odd place evaluation at $1$ identifies the fixed space with
the unit-torus line of Lemma~\ref{lem:heis}(a). At each complex place
Iwasawa decomposition gives the spherical line since the inducing
character is trivial on the compact torus. Fixing generators of these
lines, equal to the spherical reference vectors at almost all places,
identifies the target with a single $\cI_\lambda$ for every $E_\eta$
and $f_*$. By Lemma~\ref{lem:struct}(b), any two nonzero submodules
of $\cI_\lambda$ intersect. Its normalized inducing torus representation
occurs only once in its Jacquet module by regularity, and is a Jacquet
quotient of every nonzero submodule by adjunction.

The embedding gives admissibility, and $V$ inherits a positive invariant
inner product from global $L^2$. Every submodule $W\subset V$ has an
algebraic orthogonal complement. For $v\in V$ choose a compact open
$U\subset\tH(K)$ fixing $v$, and project $v$ onto $W^U$ inside the
finite-dimensional $V^U$. The remainder is orthogonal to all $W$ since
averaging over $U$ is self-adjoint and preserves $W$. Two nonzero
summands would have disjoint nonzero images in $\cI_\lambda$. Hence
$V$ is irreducible, and $f_*\ne0$ generates it. Each $E_\eta$ is
therefore a finite linear combination of dyadic translates of $f_*$.
The same combination applied to $z_*$ gives a dyadic vector realizing
\eqref{src:e1} with the fixed $u_\infty$ and $v_{\rm o}^\circ$.

\subsection{The common support and compatible dyadic lifts}\label{src:s3}

The product extensions may all use the same support
\[
 \Omega=H(F)\,\iota(\SL_2(\A)\times\SL_2(\A))\,
                     \prod_{v\nmid2,\ v<\infty}H(\OO_v).
\]
A sufficiently small dyadic compact subgroup in the spin image can
be absorbed in the middle factor. At odd $v$ a point of $H(\OO_v)$
of trivial spinor norm comes from integral spin factors, either by
the integral spin isogeny or by the unit diagonal description in
Lemma~\ref{lem:product}. A rational point in the product of the last two
groups has spinor norm represented by $d\in F^\times$ that is a
square at $\lambda$ and has even valuation at every odd place.
Then $F(\sqrt d)/F$ is everywhere unramified: at odd places a unit
defines an unramified or split quadratic algebra, and the infinite
places are complex. The field $F$ has class number one (its
Minkowski bound is less than three and the prime of norm two is
principal), so $d$ is a square. These facts give the two intersection
conditions in Lemma~\ref{lem:product} with all odd hyperspecials. On $\Omega$
the product is specified by left rational invariance, its spin
restriction and right odd sphericality; off $\Omega$ it is zero.

With this choice of support define the $\tH(K)$-equivariant map
$\Delta(z)=\mathcal D(u_\infty\otimes z\otimes v_{\rm o}^\circ)$.
Section~\ref{src:s2} gives $E_\eta\in\operatorname{im}\Delta$ for all
the labels.

Use $x\in\OO_K^\times$ at $\lambda$ and identity elsewhere. On the
open rank-one cell $w_c n(t)$ right multiplication by
$\widetilde h(x)$ changes $(c,t)$ to $(cx,x^{-2}t)$ and contributes
the Kubota multiplier $[c,x]$. The dyadic test lattice is stable under
$x^{-2}$. In the EP weight write $c=d(\eta/x)\nu$, with $\nu$ a
square modulo fourth powers. The ratio of the summands at $(cx,\eta)$
and $(c,\eta/x)$ is $[d,x]^{-1}[x,\nu]^{-1}$. Including $[c,x]$
leaves $[\eta,x]$, since $[x,x]=1$ and $[x,\nu]^2=1$.
This gives $\rho(\widetilde h(x))\varphi_\eta
=[\eta,x]\varphi_{\eta/x}$ before or after taking residues (before
residue the formula is for the inducing sections). On the common
support, $g_x$ commutes with all odd compact factors and can be
absorbed in the two spin factors. The same support is preserved on
right translation by $g_x$. Hence as functions on $\wt H(\A)$,
\begin{equation}
                    \rho(g_x)E_\eta=[\eta,x]^2 E_{\eta/x}.        \label{src:e3}
\end{equation}

To lift \eqref{src:e3}, let $J$ be the inverse image in $\wt H(K)$ of the compact
subgroup $\{\iota(h(x),h(x)):x\in\OO_K^\times\}$. Let $P$ be the
span of the $E_\eta$ and their $J$-translates, using representatives
of the finite semilocal fourth-power quotient for the labels. It is
finite-dimensional since the vectors are smooth and $J$ is compact.
By lifting a basis choose a linear section $s_0:P\to\Theta_\lambda$
of $\Delta$. With probability Haar measure set
\[
          s(e)=\int_J\rho_\lambda(j)s_0(\rho(j^{-1})e)\,dj .
\]
The integrand is locally constant with finite image. Equivariance
gives $\Delta s(e)=e$, and Haar invariance makes $s$ equivariant.
Setting $z_\eta=s(E_\eta)$ in \eqref{src:e3} gives \eqref{src:e2}
with all linear relations respected. Indeed
$g_xg_y=(x,y)_{4,\lambda}^{-2}g_{xy}$, and the successive label
phases in \eqref{src:e2} differ from the one for $xy$ by precisely
$[x,y]^2$. Averaging over the actual compact cover retains this
central factor. The finite-dimensional image of $s$ has a common
open stabilizer at $\lambda$.

\subsection{Consequence for the arithmetic comparison}\label{src:s4}

The coefficient identity of Lemma~\ref{lem:coeffprod} now gives, for the
normalizations of \eqref{ep:e2},
\begin{equation}
 \begin{aligned}
 C_a(\mathcal D\theta_\eta)
     &=\lambda_a(\varphi_\eta)^2,\\
 C_a(\mathcal D\rho(g_x)\theta_\eta)
     &=[\eta,x]^2\lambda_a(\varphi_{\eta/x})^2
       \qquad(0\ne a\in\OO_F).
 \end{aligned}                                                     \label{src:e4}
\end{equation}
These hold even when the coefficient vanishes. Moving the rational
$m(a)$ left leaves the two identical archimedean factors
$h(a^{-1/2})$ on the spin product, and the two integrations have
characters $\psi(au)$ and $\psi(au')$. This is why the same
rank-one coefficient occurs twice. Under \eqref{ep:e2} its value in the
first line, before squaring, is
$C_0|\mathrm N_{F/\mathbb Q}(a)|^{1/8}p_\Sigma(a,1,\eta)$.

\clearpage
\section{Nonvanishing in the admissible dyadic square classes}\label{app:ep-nonzero}
\begin{theorem}[Computer-assisted]\label{thm:ep-nonzero} Put $F=\Q(z)$, $z=\zeta_8$,
$\vs=1-z$, $\lambda=(\vs)$, $K=F_\lambda$, and
$\Sigma=\{\lambda\}\cup S_\infty$. Use the trace character and the
quartic symbol specified below. For each dyadic square class in
$X_\lambda(e)/K^{\times2}$ there exists a squarefree integral
$r\in X(e)$ in that class with $p(r)\ne0$, for the coefficient of
Eckhardt and Patterson \cite[Definition 2.10]{EP}. There are 36 such
classes. One can use conjugates of the eighteen indices in Table~\ref{tab:ep-witness}.
\end{theorem}

In this appendix $z$ denotes $\zeta_8$, the element $\vs=1-z$ is the one called $\pi$ in Section~\ref{sec:refined}, and $\pi$ is the real number. We bound residues of the Dirichlet series defined by Eckhardt and Patterson. This gives the nonvanishing used after \eqref{ep:e7} independently of the orthogonal descent.

By the \emph{certificate} we mean the finite data and the verification
code accompanying this appendix. For each of the eighteen indices \(r\)
in Table~\ref{tab:ep-witness}, the code checks a strictly positive lower
bound for \(\Re(\beta J_r)\), including the errors from truncation and
rounding. Here \(\beta\) is the phase listed in the table and \(J_r\)
is the integral in \eqref{nv:e4}. Such a bound proves \(J_r\ne0\), which
implies \(p(r)\ne0\) by \S\ref{nv:s3}. The Galois orbits of these
eighteen representatives account for all 36 admissible dyadic square
classes. Section~\ref{nv:s5} explains the bounds and how to reproduce
the checks.

\subsection{The representatives and the character}\label{nv:s1}

Write $u=1+z-z^3=1+\sqrt2$. Number the square classes by binary
products of
\[
 (z,u,\vs,2-z,2-z^3,-2-2z-2z^2-z^3)
\]
in this order, with $z$ the low bit. For $0\le h<8$ write $U_h$ for
the product in the first three slots. At an odd prime $P$ our quartic
symbol sends $y$ to the image in $\{1,i,-1,-i\}$ of
$y^{(\Nm P-1)/4}$ in its residue field, with $i=z^2$. In a Gauss sum
the additive factor on an integral representative $y$ is
$\exp(2\pi i\Tr_{F/\Q}(ry/c))$ for an odd integral denominator $c$.
The opposite additive sign gives the same sum by $y\mapsto-y$.
Write $[\ ,\ ]$ for the dyadic quartic symbol oriented so that
$[U_h,P]=(U_h/P)_4$ for odd prime generators, by reciprocity.
These are the conventions of \cite{EPdyad,EPfirst}.

The script \texttt{verify.py} also verifies the dyadic rank computation
of \cite{EPdyad}. It checks the local matrix in \cite[(31)]{EP} on all 64 representatives.
Its rank is one precisely when the local quadratic Weil index is
$+1$. Galois acts on these 36 classes with eighteen orbits.
For a candidate $r$ in Table~\ref{tab:ep-witness}, admissibility holds at every odd
place where $r$ is a unit, and at the complex places. If $r$ has
an odd prime divisor, it has only one, of exponent one. The product
formula for the quadratic Weil index gives sign $+1$ there too, since
the dyadic sign is $+1$. These are exactly the odd-place conditions
in \cite[pp.~236--239]{EP}.

The four odd prime generators used below are
\[
\begin{array}{ll}
 P_9=2z-2z^2+z^3, & P_{17}=2z-z^2,\\
 P_{25}=-2z-z^3,   & P_{49}=-4z-5z^2-4z^3 .
\end{array}
\]
The subscript gives the absolute norm. Reduction at the indicated
residue-field factor and the norm check identify each prime ideal.
An entry $Q=1$ means $P_1=1$. The witness is $r=U_hP_Q$.
The fourth column is the integer in the scalar equation \eqref{nv:e2}. The last
column is a strict lower bound on $\Re(\beta J_r)$ from the certificate;
$J_r$ is defined in \eqref{nv:e4}. The phases $\beta$ fix the sign and the
choice of real or imaginary part before interval comparison.

\begin{table}[htbp]
\centering\small
\caption{Global witnesses and residue bounds}\label{tab:ep-witness}
\smallskip
\begin{tabular}{@{}lr rr cr@{}}\toprule
Dyadic Galois orbit (witness first)&$Q$&$h$&$k$&$\beta$&lower bound\\
\midrule
$0$&1&0&0&1&1.70\\
$1$&1&1&2&1&2.09\\
$2$&1&2&0&1&1.00\\
$3$&1&3&2&1&1.17\\
$4,5,6,7$&1&4&$-1$&1&1.24\\
\midrule
$49,41$&9&0&2&$-1$&3.43\\
$50,42$&9&3&0&1&1.82\\
$53,44,47,54$&9&4&$-1$&1&2.32\\
$8,16$&17&1&2&1&3.06\\
$9,17$&17&0&0&1&0.53\\
$13,12,22,23$&17&4&$-1$&$-1$&0.45\\
$32,56$&25&0&2&1&0.21\\
$34,58$&25&2&2&1&1.40\\
$37,39,60,62$&25&5&$-1$&1&1.29\\
$24$&49&0&0&$i$&1.32\\
$25$&49&1&2&$i$&2.43\\
$26$&49&2&0&$i$&0.34\\
$27$&49&3&2&$-1$&1.25\\
\bottomrule\end{tabular}
\end{table}

The residue transforms under $z\mapsto z^j$ by transporting the test
label and conjugating its value if $i$ is sent to $-i$. Indeed the
trace is invariant. In the conjugating case the change of variable
$y\mapsto-y$ in the Gauss sum conjugates the additive factor, and
$-1$ is a fourth power. The quartic test multipliers transform by
the same conjugation. This proves covariance first in absolute
convergence at real $s$, then at the real residue by continuation.
Thus nonvanishing for the first class in each row implies nonvanishing
at an explicit conjugate index in each listed class. The orbit
calculation strips off one $\vs$ when the valuation is odd, then
compares units modulo $\vs^9$ up to squares. Hensel's lemma gives
$1+\vs^9\OO_K\subset K^{\times2}$.

\subsection{A scalar functional equation for each index}\label{nv:s2}

Use the eight tests of \cite[p.~234]{EP}, $\Phi_\Sigma(1,\eta_j)$, where
$\eta_j$ runs over the binary products of the last three dyadic
generators and has complex components $1$. With $\Psi_\Sigma$ as in
\S\ref{ep:s1}, put
\[
 \boldsymbol D_r(s)_j=\tfrac18\Psi_\Sigma(r,s,\Phi_\Sigma(1,\eta_j)),
 \quad t=2^s,\quad G(s)=\prod_{l=1}^3\Gamma(s+l/4)^2,\quad
 C=(2\pi)^{12}/4^{16}.
\]
In the normalization of \cite{EPfirst}, EP's vector functional equation is
\begin{equation}
 G(s)\boldsymbol D_r(s)=
 \frac{(C/Q)^s P_r(t)}{2(1-t^4/2)}G(-s)\boldsymbol D_r(-s).
 \label{nv:e1}
\end{equation}
To derive \eqref{nv:e1}, take $x=\eta_i$ as the input test for
$\tau(e)$ in \cite[p.~234]{EP}. The coefficient of the test
$y=\eta_j$ in its expansion multiplies $D_{r,j}(-s)$ in row $i$,
by \cite[Theorem~1.7]{EP}. Each $y$ has $\|y\|_\Sigma=1$.
The product formula gives $\|r\|_\Sigma=Q$, the norm of the odd
part of $r$, and $\|h\|_\Sigma=1$ for every $\Sigma$-unit $h$.
With $A=xyh$, the norm in $T_\Sigma$ and the changes of additive
character at the two complex places therefore satisfy
\[
 \left\|\frac{r}{xy}\right\|_\Sigma^s
       \prod_{v\mid\infty}\left|\frac rA\right|_v^{-s}
       =\left|\frac rA\right|_\lambda^s.
\]
The exterior factor $Q^{-s}$ in $\tau(e)$ remains.

For $x=\eta_i$, $y=\eta_j$, take $P_r(t)=t^{-32}(1-t^{-4})M_r(s)$ with
\[
 (M_r)_{ij}=[x,y]\sum_{h\in\{U_0,\ldots,U_7\}}[h,y/x]\,
 |r/A|_\lambda^s\int_K e_\lambda(-rY^2/A)(A,Y)_2|Y|^{2s-1}\,dY .
\]
The Haar normalization cancels in the local gamma quotient, so take
$\vol(\OO_K)=1$. The character average in \cite[Definition~1.6]{EP}
restricts the numerator to squares. Under $Y\mapsto Y^2$ its two
preimages and its Jacobian give the factor $|2|_\lambda/2=1/32$,
and $[A,Y^2]=(A,Y)_2$. For the denominator, the different is
$(4)=\vs^8\OO_K$ by the derivative of $X^4+1$. The trace character
thus has average $1$ on every shell of valuation $n\ge-8$,
average $-1$ at $n=-9$, and average zero below. Consequently, for
$\Re s>0$ and then by continuation, the denominator is
\[
 \tfrac12\sum_{n\ge-8}t^{-4n}-\tfrac12t^{36}
       = t^{32}\frac{1-t^4/2}{1-t^{-4}}.
\]
At each complex place the gamma quotient is
$(2\pi)^{6s}4^{1-8s}\prod_{l=1}^3\Gamma(l/4-s)/\Gamma(l/4+s)$
by the gamma multiplication formula and \cite[pp.~241--242]{EP}.
The product of the two quotients is $16C^sG(-s)/G(s)$, giving
the factor $16/32=1/2$ in \eqref{nv:e1}.

\textbf{Finite identity.} For every row of Table~\ref{tab:ep-witness} there is a row
vector $w_r(t)=w_0+w_1t^{-1}$, both coefficient rows in
$\Q(\zeta_{16})^8$, for which
\begin{equation}
 w_r(t)t^{16-k}P_r(t)
   =\bigl(1+\sqrt2(t^2-t^{-2})\bigr) w_r(t^{-1}). \label{nv:e2}
\end{equation}
The certificate lists and checks the rows by equality of Laurent
coefficients in all eight columns. For instance at $r=z$, put
$\mathsf c=\cos(\pi/8)$ and $\mathsf s=\sin(\pi/8)$. Then
\[
 w_0=(1,0,0,-1,-i,0,0,i),\qquad
 w_1=(\mathsf c,i\mathsf s,-i\mathsf s,\mathsf c,-\mathsf s,\mathsf c,\mathsf c,-\mathsf s).
\]
This degree-one choice allows the test to vary with $s$. The test
entries can be zero. Every component of each coefficient row has
modulus at most one, also checked in the certificate.

For details of the finite identity, reduce $A=A_0d^2$ to the binary
representative and substitute $Y=dY'$, introducing $(A_0,d)_2$.
Write $a=v_\lambda(A_0)$, $l=v_\lambda(r)$, and $b=(A_0,\vs)_2$.
Between $k_1=\lceil(a-l-21)/2\rceil$ and
$k_0=\lceil(a-l-8)/2\rceil$ (upper endpoint excluded), each shell
of valuation $n$ has coefficient
\[
 \frac{(1-t^{-4})t^{-32-l+a-2n}b^n}{512}
 \sum_{y\in(\OO_K/\vs^9)^\times}(A_0,y)_2 e_\lambda(-r\vs^{2n}y^2/A_0).
\]
For the lower cutoff, squaring maps $1+\vs^9\OO_K$ bijectively
onto $1+\vs^{13}\OO_K$, with constant absolute Jacobian.
Indeed $(1+\vs^9 y)^2=1+2\vs^9(y+(\vs^9/2)y^2)$ and the map
in parentheses is bijective on $\OO_K$ by Hensel's lemma.
The quadratic character is constant on each coset of $1+\vs^9\OO_K$.
On such a coset the additive integral therefore vanishes when
$l-a+2n+13<-8$. At $n\ge k_0$ the additive phase is trivial.
The geometric tail has ratio $bt^{-2}$ and
$(1-t^{-4})/(1-bt^{-2})=1+bt^{-2}$. The index used in the
phase is the actual global $r$. The class of $r$ alone is used for
the Weil sign and the orbit enumeration.

\subsection{From the scalar equation to a residue}\label{nv:s3}

Put $X_0=(2\pi)^6/2^{24}$, $X_r=X_0\,2^{k/2}/\sqrt Q$. Equations
\eqref{nv:e1}--\eqref{nv:e2} give the symmetric completion
\begin{equation}
 H_r(s)=X_r^{-s}G(s)\,
 \frac{w_r(2^s)\boldsymbol D_r(s)}{1-2^{-1/2-2s}}
       = H_r(-s).                                                  \label{nv:e3}
\end{equation}
Indeed $C/X_0^2=2^{16}$ and
$1+\sqrt2(t^2-t^{-2})=(2+\sqrt2 t^2)(1-t^{-2}/\sqrt2)$.
By \cite[Theorem 1.3]{EP} the completed function has at most a simple
pole at $1/4$ in the right half-plane; the extra denominator is
nonzero there. Symmetry gives the left half-plane. Write
\begin{equation}
 K(x)=\frac{1}{2\pi i}\int_{(c)}sG(s)x^{-s}\,ds,\qquad
 J_r=\frac{1}{2\pi i}\int_{(c)} sH_r(s)\,ds,\qquad c>1.
 \label{nv:e4}
\end{equation}
Write $R_r=\Res_{s=1/4}H_r(s)$, allowing $R_r=0$. By symmetry the
residue of $H_r$ at $-1/4$ is $-R_r$, so each residue of $sH_r(s)$
is $R_r/4$. The upward integrals on $c$ and $-c$, divided by $2\pi i$,
are $J_r$ and $-J_r$. Shifting the contour gives $2J_r=R_r/2$,
hence $R_r=4J_r$. Horizontal decay follows by applying the strip maximum
principle to $(s^2-1/16)s^N H_r(s)$ for each $N$; finite order
follows from \cite[Theorem 1.3]{EP}, and absolute convergence, Stirling's
formula and symmetry give rapid decay at the two edges.

A nonzero $J_r$ forces a nonzero residue of at least one $D_{r,j}$,
since the multiplying factors in \eqref{nv:e3} are holomorphic at $1/4$.
For the admissible squarefree $r$ of Table~\ref{tab:ep-witness}, \cite[(37), (40)]{EP} give
\[
 8\Res_{s=1/4}D_{r,j}(s)
 =R_\Sigma\,\gamma_\Sigma(r,\eta_j)\,p(r)\,Q^{-1/8}
       2^{\omega_{\rm odd}(r)/2}2^{|\Sigma|/2}.
\]
Here $\omega_{\rm odd}(r)$ is the number of odd primes dividing $r$. Indeed $8D_{r,j}$ is the raw series. On p.~230 of \cite{EP} the
residue in the variable $s$ is divided by
$R_\Sigma=\Res_{z=1}\zeta_F^\Sigma(z)$ to define $\rho_\Sigma$.
Definition~2.1 of \cite{EP} takes the same linear combination of these normalized
residues as the test $\Phi_\Sigma(1,\eta_j)$ takes of the basis
sections. This accounts for the single $R_\Sigma$ in the display,
as in \S\ref{ep:s2}. Thus any nonzero residue gives $p(r)\ne0$.

\subsection{The odd prime dividing the index}\label{nv:s4}

For the integral odd modulus $c$ (one generator per ideal), write
$c=h\eta_j d^2$ modulo fourth powers at $\lambda$, with $h$ a
$\Sigma$-unit of valuation zero. After the common norm factor
$(\Nm c)^{-1-s}$ is extracted from the tests of \S\ref{ep:s1},
the vector of weights is concentrated at $j$, with weight
$[h,\eta_j]^{-1}(h\eta_j,d)_2$; the divisor eight in $D_{r,j}$
accounts for the eight equal terms \cite[pp.~230, 233--234]{EP} and \cite[\S4]{EPfirst}.
Weights are tabulated modulo $\vs^{13}$ since
$1+\vs^{13}\OO_K\subset K^{\times4}$. The other factors in that
series are $g_\Sigma(r,\varepsilon,c)/(\Nm c)^{1+s}$ and the common
$\zeta_F^\Sigma(1+4s)$.

At an odd prime $T\nmid r$, a power $T^j$ with $j\ge2$ contributes
zero by additive orthogonality. At $T$ itself use the primitive
quartic Gauss sum multiplied by $(r/T)_4^{-1}$. For the unique
odd $P\mid r$, write $r=u'P$ and $Q=\Nm P$. Moduli of $P$-valuation
one give zero because the additive character is trivial and the
quartic character is nontrivial. For valuation two,
\begin{equation}
 g_\Sigma(r,\varepsilon,P^2)=Q(u'/P)_4^{-2}
                                  g_\Sigma(1,\varepsilon^2,P).
 \label{nv:e5}
\end{equation}
Lift each unit residue mod $P$ to its $Q$ lifts mod $P^2$. The
additive character and the quadratic multiplicative character are
constant over those lifts. Higher powers again give zero by
orthogonality. The verifier also checks \eqref{nv:e5} by direct signed
counts on residues modulo $P^2$ for every $r$ in the table.

Thus there are two terms, indexed by $c=c_0$ and $c=P^2c_0$ with
$c_0$ squarefree and prime to $P$. For the second use the dyadic
weight of $P^2c_0$. Indeed the substitutions
$y=c_0y_1+P^2y_2$, with $y_1\bmod P^2$ and $y_2\bmod c_0$,
split the additive character and give the extra quartic factors
$(c_0/P)_4^2$ and $(P/c_0)_4^2$, respectively.
After dividing by the modulus norm the
additional Gauss factor has absolute value $Q^{-1/2}$. The index $Q=1$
has only the first term. In each term insert the zeta factor by
convolution and the dyadic geometric series
$(1-2^{-1/2-2s})^{-1}$. Let $m$ denote the remaining norm. For each nonzero term
$w_{-d}t^d$ of $w_r(t)$, with $d=0,-1$, the contribution from $c_0$
is paired with $K(X_r2^{-d}m)$. When the $P^2c_0$ term is present,
its contribution is paired with $K(X_r2^{-d}Q^2m)$.
The finite and tail ranges below refer to $m$, so the $P^2$ factor
is fully included at both ranges.

\subsection{Certified errors and reproduction}\label{nv:s5}

The computation uses directed real intervals on the grid $2^{-192}$.
It sums through $L=2000$ if $Q=1$, and $L=12000$ otherwise.
A kernel at $0.0002<x<32$ uses \cite[(2)]{EPfirst}, the residue expansion
of the six gamma factors in \eqref{nv:e4}, with $0\le n<24$. For
$a_j=j/4$, $j=1,2,3$, its terms are
\[
 x^{n+a_j}B_{jn}\big(1-(n+a_j)(H_{jn}-\log x)\big).
\]
Here $B_{j0}=\prod_{k\ne j}\Gamma(a_k-a_j)^2$ and
$H_{j0}=2\psi(1)+2\sum_{k\ne j}\psi(a_k-a_j)$, with $\psi$
the digamma function. Gamma recurrence gives
$B_{jn}\le2000\,16^n/(n!)^6$ and $|H_{jn}|\le100+12n$ \cite[\S3]{EPfirst}.
For each series the omitted absolute sum is at most the sum from
$n=24$ of $64000\,512^n[1+(n+1)(109+12n)]/(n!)^6$. Its initial
term is below $10^{-68}$ and its successive ratios below $1/2$.
The certificate adds radius $10^{-40}$ to each kernel. For $x\ge32$
it uses an interval centered at zero of radius at most the smallest
of ten Mellin bounds. This uncertainty is included in the finite sum.

For those bounds, $|K(x)|\le L_c x^{-c}$, where
\[
 L_c=\Gamma(c+1/2)^2\Gamma(c+3/4)^2
       \frac{\sqrt{\Gamma(2c+1/2)\Gamma(2c+5/2)}}{2^{2c+3/2}},
 \qquad c=1/2,1,\ldots,5 .
\]
This follows from Mellin Plancherel and Cauchy--Schwarz on the first
pair of gamma factors, using $|s|\le|s+1/4|$, as in \cite[\S5]{EPfirst}.
The coefficient majorant $a_m$ permits every squarefree odd ideal
for $c_0$ and replaces its Gauss sum by $\sqrt{\Nm c_0}$. This
also bounds the subsum prime to $P$. The second term costs the
additional multiplier $Q^{-1/2}$. Each of the two rows $w_0$, $w_1$ contributes
at most once at a particular ideal since a modulus supports just one
test label.

For $L<m\le M=2^{23}$ we sieve $\sqrt m\,a_m$ via the rational
prime factors. At an odd prime of residue degree $f$ the factor is
$(1+Y)^{4/f}(1-qY^4)^{-4/f}$ with $q=p^f$ and $Y$ marking a
factor $q$ of the norm. The dyadic factor at $m=4^j$ is $2^{j/2}$.
On each block from $l$ to $\lfloor21l/20\rfloor$ (truncated at
$M$), bound $K(Xm)$ by $\min_c L_c(Xl)^{-c}$.

For $m>M$, the tail for a scale $X=X_r2^{-d}Q^b$ is at most
\[
 L_4X^{-4}M^{-13/4}\sum_m a_m m^{-3/4}.
\]
The absolute moment is bounded by $3.36$. Its dyadic factor is $4/3$
and the finite product through $B=257$ uses
$((1+q^{-5/4})/(1-q^{-4}))^{4/f}$. For the remaining logarithm use
\[
 2B^{-1/4}+\tfrac43 B^{-3/2}+\tfrac83 B^{-3}.
\]
Indeed the split primes lie in $1\pmod 8$. Sum $4n^{-5/4}$ in this
progression beyond $257\equiv1\pmod8$ by integral comparison.
For the nonsplit primes sum $2n^{-5/2}$ over all integers above $B$,
and use $-\log(1-q^{-4})\le2q^{-4}$ for the remaining zeta factors.
The resulting outward upper bound is less than $3.36$.

For the split prime Gauss sums the verifier computes a canonical
quartic character table in $\mathbb F_p$ using a primitive root.
One traversal of the $p$th roots of unity gives the canonical Gauss
sum. The two embeddings of $i$ select this sum or its conjugate,
and scaling the trace character supplies its inverse quartic twist.
In the traversal each Cartesian coordinate of the initial root is
enclosed within $2\cdot2^{-96}$ of its fixed-point approximation.
Truncating a complex multiplication costs less than $2\cdot2^{-96}$
in Euclidean norm. Induction against the exact unit rotation gives
error at most $8k\cdot2^{-96}$ at step $k$: the approximate vector
has norm at most two and its multiplier differs by at most
$2\sqrt2\cdot2^{-96}$. The sum uses radius $8p^2\cdot2^{-96}$.
For nonsplit primes and quadratic Gauss sums the certificate counts
residues directly. The character of the additive trace is computed
in the power basis $1,z,z^2,z^3$.

\textbf{Reproduction.} The verification code and supplementary derivations are available at
\url{https://github.com/dwbump/patterson-appendix-d}.
From the \texttt{certificate} directory, run \texttt{python3 verify.py}
with Python 3.9 or later and assertions enabled. Only the standard library is required. The script checks
the dyadic ranks, the orbit list and the polynomial rows, the
exceptional prime-square counts, and the strict margins in Table~\ref{tab:ep-witness}.
The interval comparisons use integers. No approximate eigenvector
or numerical quadrature is an input to the certificate.

\end{document}